\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[textwidth=160mm,top=25mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,array,longtable,tabularx,enumitem}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=space,justification=raggedright,singlelinecheck=false]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{RGB}{23,58,85}
\hypersetup{bookmarksnumbered=true,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={An exact law of the iterated logarithm for Steinhaus random multiplicative functions},
  pdfsubject={Probability theory and analytic number theory}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newcommand{\Rf}{\mathcal R_f}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\Pp}{\mathbb P}\newcommand{\E}{\mathbb E}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathcal F}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}\newcommand{\as}{\text{a.s.}}\newcommand{\ip}{\xrightarrow{\mathbb P}}
\newcommand{\dd}{\,\mathrm d}\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\eps}{\varepsilon}\newcommand{\V}{V_\infty}\newcommand{\EE}{\mathcal E_K}
\newcommand{\logtwo}{\log_2}\newcommand{\Cov}{\operatorname{Cov}}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{https://doi.org/#1}}}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\hypersetup{pdfauthor={Sen Zhang}}
\newcommand{\authorBlock}{%
 \medskip\par {\large\bfseries Sen Zhang}\par\smallskip
 {\small Department of Public Basic Courses, Nanjing University of Industry Technology\\
 Nanjing 210023, Jiangsu, China\par
 Corresponding author\enspace\href{mailto:szhang@niit.edu.cn}{\texttt{szhang@niit.edu.cn}}
 \qquad ORCID\enspace\href{https://orcid.org/0009-0009-4331-3465}{0009-0009-4331-3465}\par}}
\newcommand{\ackBlock}{%
 \smallskip\par{\small\noindent\textbf{Acknowledgements}\quad
 The author thanks Professor Tien-Chung Hu of National Tsing Hua University.
 Support was provided by the Jiangsu Provincial Department of Education (grant no.\ 25KJD110002).\par}}
\newcommand{\declarationBlock}{%
 \paragraph{Funding.} This work was supported by the Jiangsu Provincial Department of Education
 (grant no.\ 25KJD110002).
 \paragraph{Competing interests.} The author declares no competing interests.
 \paragraph{Author contributions.} Sen Zhang is the sole author and takes responsibility for the mathematical results and the manuscript.
 \paragraph{Use of generative AI.} The author used OpenAI’s ChatGPT 6.3 and Codex to assist with writing and testing Lean proofs, and revising the manuscript. The author takes responsibility for the final text, proofs and code.
}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries An exact law of the iterated logarithm for\\[3pt] Steinhaus random multiplicative functions\par}
\authorBlock
\end{center}
\begin{abstract}
Let \(f\) be a Steinhaus random multiplicative function and put
\(M(x)=\sum_{n\le x}f(n)\). We prove that almost surely
\[
 \limsup_{x\to\infty}\Rf(x)=\sqrt{\V},
 \qquad \Rf(x)=\frac{|M(x)|}{\sqrt{x}(\log\log x)^{1/4}}.
\]
Here \(\V\) is the critical mass obtained as the limit in probability
of a weighted integral of normalized Euler products in the same prime
variables. We also determine the size of the high sets. On a single
event of probability one, for every \(0<a<b\) and \(0<c<1\), the set
of \(x\in[X^a,X^b]\) with \(\Rf(x)>c\sqrt{\V}\) has logarithmic measure
\((\log X)^{1-c^2+o(1)}\) as real \(X\to\infty\).
The largest number of such points with any fixed positive minimum separation
in \(\log x\) has the same exponent. In particular, the supremum on
each power window converges to \(\sqrt{\V}\).
We prove the sharp truncation law
\(\E(\V\wedge u)\sim(\log u)/\sqrt\pi\).
Consequently the \(p\)-th moment of the limsup is asymptotic to
\(2/(\sqrt\pi\,(2-p))\) as \(p\uparrow2\).
The proof uses barriers on Euler products to obtain almost sure
variance profiles. We count high values by revealing primes in stages.
For the truncation law we control the loss of derivative mass on
events that may depend on future primes.
The limit laws have also been proved in Lean~4 from the independent prime model.
\end{abstract}
\smallskip
{\small\noindent\textbf{Keywords}\quad Random multiplicative functions \(\cdot\)
Law of the iterated logarithm \(\cdot\) Critical multiplicative chaos \(\cdot\)
High points \(\cdot\) Dickman function\par
\par}
\ackBlock
\section{Introduction and main results}\label{sec:intro}

Choose a point \(f(p)\) uniformly on the complex unit circle for each prime \(p\),
independently over the primes. Put \(f(1)=1\) and extend \(f\) by complete
multiplicativity. How large can the partial sums
\[
 M(x)=\sum_{n\le x}f(n)
\]
be along a single realization of the prime values? How much logarithmic time do the sums spend above a fixed fraction
of their upper envelope?

The variables \(f(n)\) are orthogonal in \(L^2\), so that
\(\E|M(x)|^2=\lfloor x\rfloor\). But a single prime value occurs in
every multiple of that prime. One manifestation of the resulting dependence
is the gap between the first and second moments. Harper~\cite{HarperI}
proved that \(\E|M(x)|\asymp \sqrt{x}(\log\log x)^{-1/4}\).
The largest fluctuations exceed the first-moment
scale by a factor of order \(\sqrt{\log\log x}\). Our object is the
amplitude left after dividing out that factor.

\subsection{The upper envelope and the critical mass}

Write \(\log_1 x=\log x\) and \(\log_{j+1}x=\log(\log_j x)\) when defined.
We use natural logarithms and set
\[
 \Rf(x)=\frac{|M(x)|}{\sqrt{x}(\log\log x)^{1/4}},\qquad x>e .
\]
For any prescribed positive function \(h(x)\to\infty\),
Harper~\cite[Theorem~1]{HarperAS} proved that almost surely
\(\Rf(x)\ge 1/h(x)\) for arbitrarily large \(x\).
Durkan and Pearce-Crump (\preprint{2607.29429v3}, Theorem~1)
proved the almost sure bound \(\Rf(x)\ll_{\eps,f}(\log_2 x)^\eps\)
for every \(\eps>0\). Verreault (\preprint{2608.21354v2}, Corollary~1.2) obtained, in particular,
\[
 \Rf(x)\ll_{\eps,f}(\log_3 x)(\log_4 x)(\log_5 x)^{1/2+\eps}
 \qquad\text{almost surely}.
\]
After their equation~(1.7), Durkan and Pearce-Crump report that their
method permits \((\log_4 x)^{1/2}\) in place of \(\log_4 x\) here. They
do not give the proof of this refinement. These bounds locate the
exponent \(1/4\), but leave open finiteness and strict positivity of
the normalized limsup, its value on a given path and the frequency
of excursions near it.

The candidate for this limsup comes from a limit theorem at a single time.
For \(B>e\) define
\begin{align}
 F_B(s)&=\prod_{p\le B}(1-f(p)p^{-s})^{-1},
 & C(B)&=\prod_{p\le B}(1-1/p)^{-1},\label{eq:euler}\\
 m_B(t)&=\frac{|F_B(1/2+it)|^2}{C(B)},
 &\omega(t)&=\frac{1}{2\pi(1/4+t^2)} .\label{eq:density}
\end{align}
Independence gives \(\E m_B(t)=1\). Gorodetsky and Wong (\preprint{2508.12956v3}, Corollary~1.2 and Theorem~1.3)
constructed a strictly positive, almost surely finite random variable
\(\V\) in the same prime environment, characterized up to null sets by
\begin{equation}\label{eq:massdef}
 U_B:=\sqrt{\log\log B}\int_\R\omega(t)m_B(t)\dd t
       \ \ip\ \V\qquad (B\to\infty).
\end{equation}
They also proved the stable limit theorem
\[
 \frac{(\log\log x)^{1/4}}{\sqrt x}\,M(x)
     \ \xrightarrow{\ \mathrm{law}\ }\ \sqrt{\V}\,G ,
\]
where \(G\) is an independent standard circular complex Gaussian,
with \(\E|G|^2=1\) and \(\E G^2=0\).

To see the prediction for extremes, consider a grid of \(N\asymp\log X\)
points, equally spaced in \(\log x\) between \(\log X\) and \(2\log X\).
For independent copies of \(G\), the tail
\(\Pp(|G|>z)=e^{-z^2}\) gives a maximum of order \(\sqrt{\log N}\)
with leading constant one. If the sums on the grid shared the same
variance factor and behaved independently at high levels, one would
therefore predict an upper envelope of \(\sqrt{\V}\) for \(\Rf\).
This calculation requires information at growing heights and on a
growing set of times. Neither the one-time limit law nor convergence in
probability in \eqref{eq:massdef} provides that information.

\begin{thm}[Exact law of the iterated logarithm]\label{thm:main}
For a Steinhaus random multiplicative function,
\begin{equation}\label{eq:main}
 \mathcal L(f):=\limsup_{x\to\infty}
     \frac{|M(x)|}{\sqrt{x}(\log\log x)^{1/4}}
       =\sqrt{\V}\qquad\text{almost surely}.
\end{equation}
\end{thm}

This proves Conjecture~1.4 of Verreault (\preprint{2608.21354v2}).
Equality holds for the specified limit on the original probability space.

\subsection{High points in logarithmic time}
For \(0<a<b\), \(0<c<1\) and sufficiently large \(X\), write
\begin{align*}
 E_c(X;a,b)&=\{u\in[a\log X,b\log X]:\Rf(e^u)>c\sqrt{\V}\},\\
 H_c(X;a,b)&=|E_c(X;a,b)|
 =\int_{X^a}^{X^b}\ind_{\{\Rf(x)>c\sqrt{\V}\}}\,\frac{\dd x}{x}.
\end{align*}
For \(g>0\), let \(N_c(X;a,b;g)\) be the largest cardinality of a
subset of \(E_c(X;a,b)\) whose distinct points are at distance at
least \(g\). The empty set is allowed. The maximum exists since these
cardinalities are integers bounded by \(1+(b-a)\log X/g\).
The two notions of size can differ greatly for a set of isolated peaks.

\begin{thm}[High points on power windows]\label{thm:high}
Almost surely, simultaneously for all real \(0<a<b\), \(0<c<1\) and
\(g>0\), as \(X\to\infty\) through real values,
\begin{equation}\label{eq:high}
 \lim_{X\to\infty}\frac{\log(1+H_c(X;a,b))}{\log\log X}
 =\lim_{X\to\infty}\frac{\log(1+N_c(X;a,b;g))}{\log\log X}
 =1-c^2 .
\end{equation}
\end{thm}

For example, at half the limiting amplitude the logarithmic measure is
\((\log X)^{3/4+o(1)}\). In the Gaussian calculation above, the price of
a high value is \(N^{-c^2}\) per point. The exponent in
\eqref{eq:high} is what remains of \(N\) opportunities after paying
this price. The proof must account both for the dependence among
endpoints and for the random threshold. We do not count integers or
assert uniformity as \(c\) approaches one.

\begin{cor}[Maxima on power windows]\label{thm:power}
There exists an event \(\Omega_0\) of probability one such that for every
sample point in \(\Omega_0\) and every pair of real numbers \(0<a<b\),
\begin{equation*}\tag{W}\label{eq:power}
 \lim_{X\to\infty}\ \sup_{X^a\le x\le X^b}\Rf(x)=\sqrt{\V}.
\end{equation*}
Both \(X\) and \(x\) range over real values.
\end{cor}

For instance, if \(0<c<1\), every sufficiently large interval
\([X,X^2]\) contains an \(x\) for which \(\Rf(x)>c\sqrt{\V}\).
In the coordinate \(\log\log x\), the interval in \eqref{eq:power}
has length \(\log(b/a)\). Thus every fixed positive length suffices.
The initial scale may depend on the sample point, the exponents and
the desired accuracy. We give no rate uniform in the exponents and make
no assertion about shrinking windows.

The quantifier over all sufficiently large windows is important.
Even success probabilities tending to one for a sequence of disjoint
windows allow infinitely many failures. We obtain an almost sure
statement for every sufficiently large block by making the failure
probabilities summable after localization. A deterministic covering
argument then suffices to treat all real exponents at once.

\subsection{Moments of the random amplitude}

The first two results describe a typical path relative to its own
amplitude. How large can that amplitude be across realizations?
The answer involves the same critical mass as in \eqref{eq:massdef}.
Although \(\E U_B=\sqrt{\log\log B}\), this identity by itself
says little about the upper tail of the probability limit.

\begin{thm}[Truncated and near-critical moments]\label{thm:moments}
With the normalization in \eqref{eq:density}--\eqref{eq:massdef},
\begin{equation}\label{eq:truncated}
 \lim_{u\to\infty}\frac{\E(\V\wedge u)}{\log u}
 =\frac1{\sqrt\pi}.
\end{equation}
The positive moments of \(\V\) are finite exactly for orders below
one, and those of \(\mathcal L(f)\) exactly for orders below two.
Moreover,
\begin{equation}\label{eq:nearcritical}
 \lim_{q\uparrow1}(1-q)\E\V^q=\frac1{\sqrt\pi},
 \qquad
 \lim_{p\uparrow2}(2-p)\E\mathcal L(f)^p=\frac2{\sqrt\pi}.
\end{equation}
\end{thm}

Since \(\E(\V\wedge u)=\int_0^u\Pp(\V>v)\dd v\),
\eqref{eq:truncated} gives a logarithmic average of
\(v\Pp(\V>v)\). We leave the pointwise tail asymptotic open.
For comparison, Wong (\preprint{1912.02755v1}, Theorem~1.2)
obtains a pointwise tail law for critical Gaussian multiplicative
chaos under hypotheses on the covariance kernel. In dimension one
with a weight of integral one, his coefficient is \(1/\sqrt\pi\).
Here the prime factors are non-Gaussian. We derive the coefficient
directly from the tilted Euler paths in Appendix~\ref{app:moments}.
The argument keeps the barrier height variable and estimates how
much mass can be lost by cutting off the final value.

\subsection{Related work}

Conditioning on small primes has been particularly effective for upper
bounds. For the sum over integers with a prime factor exceeding
\(\sqrt{x}\), Mastrostefano~\cite{Mas} obtained an almost sure upper bound
of order \(\sqrt{x}(\log_2 x)^{1/4+\eps}\). The sum in this range is
linear in the large prime variables once the smaller primes are fixed.
For the full sum, Caich~\cite{Caich} obtained the earlier bound
\(\Rf(x)\ll_{\eps,f}(\log_2 x)^{1/2+\eps}\) almost surely. Our proof
uses a sequence of prime bands. At each stage we exploit the linear
part and estimate the cumulative effect of the higher degrees.

For the squarefree Rademacher model, Buraczewski and Iksanov established
laws of the iterated logarithm for the contribution of integers having a
prime factor greater than \(\sqrt x\) (\preprint{2610.40707v2}) and for the full sum
with normalization by its predictable quadratic variation (\preprint{2610.40605v1}).
The results here concern the complex Steinhaus model. The normalization
in \(\Rf\) is deterministic, and one critical mass governs the extremes and the levels
in \eqref{eq:high}.

There is a related high-point problem for Euler products.
Arguin, Hartung and Kistler~\cite{AHK} study the measure of high
points of a random prime Fourier series as the number of primes
increases. Their spatial variable is the frequency on a fixed
interval. In \eqref{eq:high} it is the logarithm of the summation
endpoint in an expanding interval. The Euler product enters through
the conditional variances of these sums.

\subsection{Three steps in the pathwise argument}

\paragraph{From a probability limit to pathwise variances.}
Reveal the primes up to \(B\), then expose a band of larger primes.
For the contribution containing exactly one prime from that band, the
coefficient of \(f(p)\) is a sum over \(B\)-smooth integers up to \(x/p\).
Consequently the conditional variance samples the squared modulus of
a single function at the points \(\log x-\log p\). Inverting the Euler
product expresses that function in terms of the complex amplitude
\(F_B(1/2+it)/(1/2+it)\). The squared modulus of the amplitude, integrated
over \(t\), controls the total energy. Its phase determines where that
energy occurs in logarithmic time.

We first keep only frequencies for which the successive Euler products
stay below a barrier, with an additional margin at late stages.
Under the change of measure with density \(m_B(t)\) the logarithm of
the modulus has an explicitly centered version. An absorbed version of
this process yields a convergent derivative mass. Conditional variance
estimates give the pathwise limit of the retained mass along prescribed
scales. We use \eqref{eq:massdef} only at the identification step, where
uniqueness of a limit in probability suffices. Finally, correlations at
frequency shifts of order \(1/\log B\) recover a limiting energy density
\(\V\rho(v)\), where \(\rho\) is the Dickman function. This gives a
variance profile for the individual bands with its exact constant.

\paragraph{Discarded mass and the size of a maximum.}
There is a reason to keep track of the positions of the discarded
frequencies. Suppose that most of a discarded measure is in an interval
of radius \(r\) about \(t_0\). On multiplying by \(e^{-it_0u}\), the
phase of each term in that interval changes by at most \(r|\Delta u|\)
over an increment \(\Delta u\). A time interval of length \(W\) thus
requires only \(O(1+Wr)\) points at the first stage of a chaining
argument. We use two-point estimates away from the diagonal to locate
such intervals measurably. The reduction in the number of points
compensates for occasional large masses. The resulting bound is on the
actual contribution to the sum, at the scale of its maximum.

\paragraph{Matching the lower and upper bounds.}
We expose successive bands and keep a set of times where the linear
terms have made enough progress in a chosen direction. A graph joins
times with large conditional covariance. A bound on its maximum degree
applies to all candidate sets chosen before the next band, including
those chosen using earlier successes. Gaussian comparison and replacement
of the individual prime variables give a conditional count of new
successes. The threshold uses a mass already known at the start of the
construction. Allocating gains in proportion to the available variances
leaves an exponential number of successful points after the last band.

For the upper bound, a predictable stopping rule keeps the total
conditional variance below a deterministic budget. A coarse grid pays
the cost of counting large values. Estimates for increments on a
finer grid allow the count to control all real endpoints. They also
show that sufficiently high separated points contribute intervals of
logarithmic time, which gives the lower bound for \(H_c\).
Removing the initial prime cutoff requires a separate estimate. The
number of prime factors in a term can grow as the cutoff recedes, so we
bound complete Euler products over bands, including all powers of
their primes. A small shift to the left of the critical line gives the
decay needed to sum these estimates with one random constant.

\paragraph{Organization and formal proofs.}
Section~\ref{sec:sampling} gives the reduction and the analytic inputs.
Sections~\ref{sec:barrier}--\ref{sec:energy} establish the variance
profile and estimate what the truncation discards.
Sections~\ref{sec:graph} and~\ref{sec:lower} treat high points, and
Sections~\ref{sec:upper}--\ref{sec:telescope} prove the upper bound
and complete the proofs of \eqref{eq:main}, \eqref{eq:high} and \eqref{eq:power}.
Section~\ref{sec:audit} describes the Lean~4 proofs. They begin with the
prime model and use a different construction of high points.
Appendix~\ref{app:arithmetic} proves the arithmetic estimates, and
Appendix~\ref{app:parameters} records the order of parameter choices
and the probability bounds used in passing to almost sure statements.
Appendix~\ref{app:moments} proves Theorem~\ref{thm:moments}
using only the barrier and scalar mass results for the first two
limits, and \eqref{eq:main} for the amplitude.
\section{Framework, inputs and proof reduction}\label{sec:sampling}

\subsection{Prime cutoffs and three pathwise statements}
Let \(P(r)\) denote the largest prime factor of \(r\), with \(P(1)=1\).
Write
\[
 \Psi(x,B)=\sum_{\substack{1\le r\le x\\P(r)\le B}} f(r),
 \qquad \F_B=\sigma(f(p):p\le B),\qquad
 a_B(t)=\frac{F_B(1/2+it)}{1/2+it}.
\]
The sum is zero for \(x<1\). Use \(\E_B,\Pp_B\) for conditional
expectation and probability given \(\F_B\). Throughout, conditional
estimates are under the original measure unless a tilt is specified.
The identity
\[
 \int_{\R} e^{-u}|\Psi(e^u,B)|^2\dd u
 =\frac{1}{2\pi}\int_\R |a_B(t)|^2\dd t
 =\frac{C(B)}{\sqrt{\log\log B}}U_B
\]
explains the weight in \eqref{eq:massdef}. Indeed the Fourier transform
\(\widehat g(t)=\int_\R g(u)e^{-itu}\dd u\) of
\(g(u)=e^{-u/2}\Psi(e^u,B)\) is \(a_B(t)\), by absolute convergence
of the Dirichlet series for a finite Euler product. Plancherel gives
the identity. In particular \(\E U_B=\sqrt{\log\log B}\), so passage to the
limit in the first moment cannot identify the almost sure amplitude.
For a prime band \((B,B^d]\), the contribution of terms
with exactly one prime factor from the band, counted with multiplicity,
and all other prime factors at most \(B\), divided by \(\sqrt x\), is
\[
 \sum_{B<p\le B^d}\frac{f(p)}{\sqrt p}\,g(\log x-\log p).
\]
This is the conditional linear form behind the variance calculation.

Put \(y_j=\exp(e^j)\), \(A_m=y_m\), with \(m\) a positive integer.
We call \([A_m^a,A_m^b]\) a macroblock for fixed \(0<a<b\).
Uniformly on this interval, \(\log_2 x=m+O_{a,b}(1)\).
Let \(\rho\) be the Dickman function, zero on the negative half-line,
one on \([0,1]\), and determined on \(v>1\) by
\(v\rho'(v)=-\rho(v-1)\) and continuity. Integrating the delay equation gives
\(v\rho(v)=\int_{v-1}^v\rho(w)\dd w\) for \(v\ge1\).
A first zero is therefore impossible. The equation now gives monotonicity
on \([0,\infty)\), and iteration of
\(\rho(v)\le\rho(v-1)/v\) gives \(\rho(v)\to0\).
We will prove the following three assertions almost surely, for each
fixed choice of the indicated parameters.

\paragraph{Lower bound in every block.}
For fixed \(0<p<q\), \(0<c<1\) and \(0<\xi<1-c^2\), eventually
\begin{equation*}\tag{L}\label{eq:lowergoal}
 N_c(A_m;p,q;2\pi)\ \ge\ e^{\xi m}.
\end{equation*}
The distance \(2\pi\) comes from a geometric sum in the covariance
estimate. We transfer the count to any fixed gap at the end.

\paragraph{Upper bound above a fixed cutoff.}
For \(0<\gamma<a<b\),
\begin{equation*}\tag{U}\label{eq:tailgoal}
 \limsup_{m\to\infty}\ \sup_{A_m^a\le x\le A_m^b}
 \frac{|M(x)-\Psi(x,A_m^\gamma)|}{\sqrt x\,m^{1/4}}
 \le\sqrt{(1-\rho(b/\gamma))\V}.
\end{equation*}

\paragraph{Smooth contribution.}
For \(0<a<b\), as the integer \(K_{\rm cut}\) tends to infinity,
\begin{equation*}\tag{S}\label{eq:earlygoal}
 \lim_{K_{\rm cut}\to\infty}\limsup_{m\to\infty}
 \ \sup_{A_m^a\le x\le A_m^b}
 \frac{|\Psi(x,A_m^{e^{-K_{\rm cut}}})|}{\sqrt x\,m^{1/4}}=0.
\end{equation*}

The variance profile in Corollary~\ref{cor:variance} supplies the
constants in \eqref{eq:lowergoal} and \eqref{eq:tailgoal}.
Theorem~\ref{thm:remove} transfers estimates on the retained spectrum
to the actual sums. Theorem~\ref{thm:lower} proves \eqref{eq:lowergoal}
and Theorem~\ref{thm:tail} proves \eqref{eq:tailgoal}.
To obtain \eqref{eq:earlygoal} we first choose a cutoff depending on
\(m\), then sum the complete bands between it and the fixed cutoff.
The order of limits matters because the modulus of a smooth sum need
not increase with the cutoff. Finally, the blocks with \(a=1,b=e\)
cover the positive tail, while a countable family of narrower blocks
suffices for \eqref{eq:high} and \eqref{eq:power}. For the count in
\eqref{eq:high} we also use the coarse-grid approximation and the
directional tail bound in the proof of \eqref{eq:tailgoal}.
Section~\ref{sec:telescope} makes these
reductions precise.

For deterministic compact intervals above \(e\), the suprema in these
assertions can be computed over rational points and the right endpoint
by right continuity. The same countable reduction applies to the
continuous polynomials below. The high sets are Borel by right
continuity. We use finite separated subsets pathwise, without selecting
a maximizing set as a random variable. We work with measurable versions of the
conditional integrals, obtained by integrating the independent
coordinates that have yet to be revealed.

\subsection{External inputs}

For \eqref{eq:massdef} we use Gorodetsky and Wong,
\emph{On the limiting distribution of sums of random multiplicative
functions} (\preprint{2508.12956v3}, Theorem~1.1 and Corollary~1.2) at shift \(u=0\). The corollary permits
continuous test functions decaying like \(O(|t|^{-\alpha})\) at infinity
for some \(\alpha>1\), hence applies directly to \(\omega\) with
\(\alpha=2\). The identification and strict positivity of the finite
mass are given in their Theorem~1.3. The model can be realized on the
product of its prime coordinates and pulled back by the coordinate
map on any other realization. We invoke only the scalar limit in
probability and the properties of its limit in the proof.

We use the classical prime number theorem in the form
\(\pi(x)=\operatorname{Li}(x)+O(xe^{-c\sqrt{\log x}})\) and
Mertens' formula \(C(B)\sim e^{\gamma_E}\log B\), where \(\gamma_E\)
is Euler's constant. For normal approximation in a fixed dimension
\(r\), Rai\v c~\cite[Theorem~1.1]{Raic} bounds the error on convex sets
for a sum of independent centered vectors with identity total
covariance by \(C_r\) times the sum of their third absolute moments.
We standardize before applying the bound. The couplings and the
accuracy needed for the path estimates are proved in
Section~\ref{sec:barrier}. For a decoupled Gaussian chaos of fixed
degree \(k\), the upper bound of Lata\l a~\cite[Theorem~1]{Latala}
is uniform over moment orders \(p\ge2\), with constants allowed to
depend on \(k\). The growing-order estimate of Section~\ref{sec:graph}
is proved separately.

\subsection{Sampling and approximation}

At a local prime cutoff \(B\) write
\[
 L=\log B,\qquad \ell=\log L,\qquad n=\lfloor\ell\rfloor,\qquad H=L^h,
\]
where \(h>0\) is fixed. The two frequency measures used below satisfy
\[
 \widehat\mu_B(\dd t)=\sqrt\ell\,\omega(t)m_B(t)\dd t,\qquad
 \mu_B(\dd t)=\frac{\sqrt\ell}{L}|a_B(t)|^2\dd t
             =\frac{2\pi C(B)}{L}\widehat\mu_B(\dd t).
\]
Thus \(\widehat\mu_B(\R)=U_B\), whereas \(\mu_B\) gives the norm in the
sampling estimates. Use \(L_A=\log A,\ \ell_A=\log L_A\) for the
base of a macroblock. Unless specified otherwise, almost sure estimates
at local scales refer to a prescribed deterministic sequence \(B=B_m\)
with \(\ell\asymp m\). The exceptional set may depend on the sequence.
The constants implicit in \(\ll\) and \(O(\cdot)\)
may depend on parameters fixed before this limit. A subscript \(f\)
allows a finite random constant. In the next three
lemmas \(d>1\) is fixed. Their proofs are in Appendix~\ref{app:arithmetic}.

\begin{lem}[Sampling and tensor bounds]\label{lem:frame}
Let \(\sigma=1/2-c/L\), \(c\ge0\) fixed, and
\(w_t=(p^{-\sigma-it})_{B<p\le B^d}\).
For the continuous representative of \(G\in L^2(\R)\) with
\(\widehat G\) supported on \([-H,H]\),
\begin{equation}\label{eq:sampling}
 \sup_{u\in\R}\sum_{B<p\le B^d}p^{-2\sigma}|G(u-\log p)|^2
 \ll L^{-1}\int_\R|G(v)|^2\dd v .
\end{equation}
For each fixed positive integer \(j\) and every tensor \(h_j\)
in the corresponding Hilbert tensor product,
\begin{equation}\label{eq:frame}
 \int_{-H}^H|\langle w_t^{\otimes j},h_j\rangle|^2\dd t
 \ll_{j,d,c}L^{-1}\norm{h_j}^2 .
\end{equation}
The bound \eqref{eq:sampling} remains valid with the discrete prime
measure replaced by the positive measure
\[
 \mathsf M_+=\mathop{*}_{B<p\le B^d}
     \left(\sum_{r\ge0}p^{-2r\sigma}\delta_{r\log p}\right)-\delta_0 .
\]
\end{lem}

\begin{lem}[Mellin approximation on a grid]\label{lem:mellin}
Let \(u=\log x\), with \(x\) in a fixed power window, and let
\(\Omega_{(B,B^d]}(r)\) count prime factors in this band with multiplicity.
For \(k\ge1\) fixed put
\begin{align}
 T_{k,x}&=\frac{\ell^{1/4}}{\sqrt x}
   \sum_{\substack{r\le x,\ P(r)\le B^d\\\Omega_{(B,B^d]}(r)=k}}f(r),
 & Z_B(t)&=\sum_{B<p\le B^d}f(p)p^{-1/2-it},\notag\\
 P_{k,u}(J)&=\frac{\ell^{1/4}}{2\pi k!}
        \int_J a_B(t)e^{itu}Z_B(t)^k\dd t ,
 &&J\subset[-H,H].\label{eq:poly}
\end{align}
On any deterministic grid of \(N\le L^D\) points, with \(D\) fixed,
\begin{equation}\label{eq:mellinerror}
 \E\max_x \E_B|T_{k,x}-P_{k,\log x}([-H,H])|^2
 \ll_{k,d,D}N\sqrt\ell\,(H^{-1}+L/H^2+B^{-1}).
\end{equation}
The same bound holds for the expectation of the maximum of the actual
squared errors. For \(h>D+2\), the maximum error is almost surely
\(o(\ell^{-A_0})\) for each fixed \(A_0>0\).
\end{lem}

\begin{lem}[Maximal fourth moment and interpolation]\label{lem:interp}
For deterministic coefficients \(|a_r|\le1\) and \(1\le h_0\le X\),
\begin{equation}\label{eq:short}
 \E\max_{0\le s\le h_0}
 \left|\sum_{X<r\le X+s}a_rf(r)\right|^4
 \ll h_0^2+(h_0^3/X)\log(2h_0).
\end{equation}
On a macroblock a grid of mesh \(L_A^{-2}\) in \(\log x\) suffices
to estimate the supremum of the absolute partial sum divided by
\(\sqrt x\,m^{1/4}\), with almost sure error \(o(1)\).
This holds also for a prescribed deterministic sequence of smooth
cutoffs or prime bands. One may allow a fixed negative power of \(m\)
as the error tolerance on intervals with \(\log x\asymp L_A\), or
more generally with \(cL_A\le\log x\le C L_A m^2\), for fixed \(c,C>0\).
\end{lem}
\section{Tilted Euler paths and barriers}\label{sec:barrier}

A frequency sampled with weight $m_B(t)$ sees a different prime law.
Under this law the logarithm of the Euler product, with the centering
specified below, has zero drift. We first control all frequencies by
one barrier. We then compare two paths after the scale at which their
phases separate.

\subsection{The one-point change of measure}

Write $K=K_{\rm bar}\ge0$ for the barrier parameter. Put $y_j=\exp(e^j)$
for $j\ge1$. At depth zero take the empty product, density one,
$X_0(t)=0$ and the trivial $\sigma$-field $\mathcal G_0$.
For $j\ge1$ set $\mathcal G_j=\F_{y_j}$. In particular the first
step includes every prime up to $y_1$, including $2$. Locally write
$F^{[j]}(t)=F_{y_j}(1/2+it)$ and set
\[
 X_j(t)=\log|F^{[j]}(t)|-\log C(y_j),\qquad
 a_K(t)=K+\log(3+|t|),\qquad z_j(t)=a_K(t)-X_j(t).
\]
Thus $z_j$ is the distance below the barrier. The densities $m_B(t)$
on $\F_B$ are consistent as $B$ increases. Write $\Q_t$ for the resulting product law on prime coordinates.
We only use these densities on the finite prime fields. The coordinates remain independent.
For $r=p^{-1/2}$ the density of $\theta=\arg f(p)-t\log p$ with respect
to uniform measure is the Poisson kernel $(1-r^2)/|1-re^{i\theta}|^2$.
Consequently
\begin{equation}\label{eq:drift}
 \E_{\Q_t}e^{ik\theta}=r^{|k|},\qquad
 \E_{\Q_t}[-\log|1-re^{i\theta}|]
 =\sum_{k\ge1}r^{2k}/k=-\log(1-1/p).
\end{equation}
This gives exact centering. The independent layer increments have
Hoeffding variance proxies bounded by an absolute constant. A single
prime contributes variance $1/(2p)+O(p^{-3/2})$ and third absolute
central moment $O(p^{-3/2})$. Thus a complete layer at large depth has
variance $1/2+o(1)$. We allow separate bounds for the first layer and
the final, possibly incomplete, layer.

\begin{lem}[Oscillation and absorption]\label{lem:ballot}
For fixed $R,c_0>0$,
\begin{equation}\label{eq:osc}
 \sup_{j,t}\E_{\Q_t}\exp\left(R\sup_{|s-t|\le c_0 e^{-j}}
 |X_j(s)-X_j(t)|\right)<\infty.
\end{equation}
Let $\tau(t)=\inf\{j\ge1:z_j(t)<0\}$. For each fixed $D>0$, all
$j\ge3$ and $a,z\ge0$,
\begin{align}
 &\Q_t\{X_i(t)\le a\ (1\le i\le j),\ z\le a-X_j(t)<z+1\}\notag\\
 &\hspace{30pt}\ll_D(1+a+z+(\log j)^2)^3 j^{-3/2}+j^{-D}.
 \label{eq:ballot}
\end{align}
Raising the last barrier and widening the endpoint interval by
$O(\log j)$ costs at most a fixed power of $1+\log j$. Also, for
fixed $q\ge0$ and $r>0$,
\begin{align}
 \Q_t(\tau>j)&\ll (1+a_K(t)+\log j)^C j^{-1/2},\label{eq:surv}\\
 \E_{\Q_t}[\ind_{\tau>j}(1+z_j)^q e^{-r z_j}]
 &\ll_{q,r}(1+a_K(t)+\log j)^C j^{-3/2}.\label{eq:expballot}
\end{align}
\end{lem}
\begin{proof}
The derivative in frequency of a prime term is bounded by
$(\log p)/(\sqrt p-1)$. Its mean under $\Q_t$ is $O((\log p)/p)$,
uniformly in the frequency of evaluation, since its uniform mean
vanishes and the density differs from one by $O(p^{-1/2})$. Summing
gives a mean of size $O(e^j)$ and a sum of squared ranges $O(e^{2j})$.
Bound the oscillation by the integral of $|X_j'|$ on the indicated
interval. Jensen's inequality for normalized length measure there
and Hoeffding's inequality for the derivative prove \eqref{eq:osc}.

We give the coupling details since the accuracy needed later depends on
the event being compared. For large $j$ take
$i_0=\lfloor(\log j)^2\rfloor<j/2$. By \eqref{eq:drift} and Hoeffding's
inequality, $|X_{i_0}|\le C i_0$ except with probability smaller than
every fixed negative power of $j$. Beyond $i_0$, the prime number
theorem gives $\sum_p1/p=1+O_{D'}(j^{-D'})$ on each complete layer,
for arbitrary $D'$. The sum of third moments and the variance error
relative to $1/2$ are equally small. The one-dimensional Berry--Esseen
bound therefore gives this accuracy for distribution functions.

Fix $A>D+4$ and take the distribution function error to be
$O(j^{-D-2A-5})$. Bin the increment and its Gaussian approximation
on $[-j^A,j^A]$ with mesh $j^{-A}$. Each of the $O(j^{2A})$ bin
probabilities differs by at most twice that error, and the two tails
have mass $O(j^{-2A})$ by the second moments. Couple the bin indices
maximally, then sample from the conditional laws within bins. The
increment error is at most $j^{-A}$ except with probability
$O(j^{-D-4})$. Independent couplings over at most $j$ layers give
cumulative error $O(j^{1-A})=o(1)$ and failure probability
$O(j^{-D-3})$. One can correct the Gaussian variance to $1/2$ with
the same standard normal at arbitrarily high polynomial accuracy.
Interpolate with independent Brownian bridges over time steps $1/2$.
The probability of any deviation from linear interpolation exceeding
$C\log j$ is $O(j\exp(-c(\log j)^2))$.

Condition on the initial path satisfying the barrier up to $i_0$.
For a Brownian motion started at zero with absorbing boundary
$A_0=a-X_{i_0}+C\log j>0$, the transition density at time
$T=(j-i_0)/2$ is
\begin{equation}\label{eq:heat}
 p_T^{A_0}(v)
 =\frac{e^{-v^2/(2T)}-e^{-(2A_0-v)^2/(2T)}}{\sqrt{2\pi T}}\ind_{v<A_0}
 \le C A_0(A_0-v)T^{-3/2}\ind_{v<A_0}.
\end{equation}
Integrating within $O(1+z+\log j)$ of the boundary proves
\eqref{eq:ballot}, including the stated allowance at the final step.
Reflection gives survival probability $2\Phi(A_0/\sqrt T)-1$, with
$\Phi$ the standard normal distribution function, yielding
\eqref{eq:surv}. Sum \eqref{eq:ballot} on nonnegative integer bins
with weight $(1+z)^q e^{-rz}$, including this weight on the error
$j^{-D}$, to obtain \eqref{eq:expballot}. Increasing constants covers
bounded $j$. For a tail starting at any deterministic depth
$q\ge c n^{1/3}$ and ending by $n$, the same coupling applies without
an initial truncation, uniformly in the given starting value, with
error $O(\log n)$ and failure probability $O(n^{-D})$.
\end{proof}

\begin{prop}[A barrier for all depths and frequencies]\label{prop:barrier}
Let $\EE=\{X_j(t)\le a_K(t)\ \text{for all }j\ge1,\ t\in\R\}$. Then
\begin{equation}\label{eq:barrier}
 \Pp(\EE^c)\ll(1+K)^3e^{-2K},\qquad
 \Pp\Big(\bigcup_{K\in\mathbb N}\EE\Big)=1.
\end{equation}
\end{prop}
\begin{proof}
Fix $I=[N,N+1]$ and a constant level $a\ge0$. Consider the first
crossing anywhere in $I$,
\[
 J_I=\inf\{j\ge1:\sup_{t\in I}X_j(t)>a\}.
\]
Continuity allows a countable dense set of frequencies in this definition.
At depth $j$ cover $I$ by $O(e^j)$ deterministic cells of width $e^{-j}$
with centers in $I$. If $J_I=j$ and a crossing occurs in a cell centered
at $t_0$, then
\[
 X_i(t_0)\le a\ (i<j),\quad X_j(t_0)>a-\Delta_j,\qquad
 \Delta_j=\sup_{|t-t_0|\le2e^{-j}}|X_j(t)-X_j(t_0)|.
\]
Taking the first crossing on the entire interval ensures the earlier
inequalities at the center selected at depth $j$.

On $\F_{y_j}$ the density for returning from $\Q_{t_0}$ is
\[
 m_{y_j}(t_0)^{-1}=C(y_j)^{-1}e^{-2X_j(t_0)}
 \asymp e^{-j}e^{-2X_j(t_0)}.
\]
Fix $0<\eta<1/4$. For $\Delta_j>\eta\log j$, the original probability
of this cell event is bounded, by \eqref{eq:osc} with $R>2+3/\eta$, by
\[
 C e^{-j-2a}\E_{\Q_{t_0}}
 [e^{2\Delta_j}\ind_{\Delta_j>\eta\log j}]
 \ll e^{-j-2a}j^{-3}.
\]
The part with $X_j(t_0)>a+3\log j$ costs $O(e^{-j-2a}j^{-6})$ directly.
In the remaining case the endpoint lies in
$[a-\eta\log j,a+3\log j]$. Lemma~\ref{lem:ballot} bounds the total
cell probability by
\[
 C e^{-j-2a}\big[j^{-3/2+2\eta}(1+a)^3(1+\log j)^C+j^{-3}\big].
\]
The degree in $a$ follows from the one initial height factor and the
squared width in \eqref{eq:heat}. Bounded $j$ are handled by
\eqref{eq:osc} and the inverse density. Multiplying by the number of
cells and summing over $j$ gives $O((1+a)^3e^{-2a})$ since
$-3/2+2\eta<-1$. Now take
$a=K+\log(2+|N|)\le\inf_{t\in I}a_K(t)$. As
\[
 \sum_{N\in\mathbb Z}\frac{(1+K+\log(2+|N|))^3}{(2+|N|)^2}
 \ll(1+K)^3,
\]
the first claim follows. The events increase with $K$, proving the second.
\end{proof}

\subsection{Two frequencies and their common prefix}\label{sec:two}

Throughout the mass estimates $K$ is fixed. Survival through the current depth means $\tau(t)>n$. The event $\EE$ involves future
primes and will only be used to restrict pathwise conclusions. Recall the
measures of Section~\ref{sec:sampling}. The multiplier
$\mu_B/\widehat\mu_B=2\pi C(B)/L$ tends to $2\pi e^{\gamma_E}$,
so either normalization gives the same power bounds.

\begin{lem}[Coupling after separation]\label{lem:branch}
Let $d_0=|t-s|$. For $0<d_0\le n^{-r}$ with $r>0$ fixed, put
$k=\lfloor\log(1/d_0)\rfloor+C_*$ for a sufficiently large fixed
integer $C_*$. Suppose $k<n$. The tail products $R_t,R_s$ over
$y_k<p\le B$ at $1/2+it,1/2+is$ satisfy
\begin{equation}\label{eq:two-normal}
 \E |R_t|^2|R_s|^2\ll e^{2(\ell-k)}.
\end{equation}
Under the law with density proportional to $|R_t|^2|R_s|^2$, the
increments of the two log moduli, centered by their respective changes
in $\log C$, can be coupled from $k$ to $n$ to two independent Brownian
motions of variance rate $1/2$. The maximal path error at integer depths
is $O(\log n)$ with failure probability $O_D(n^{-D})$ for any fixed $D$.

For $n^{-r}\le d_0\le2n^R$ with fixed $R$, the same coupling holds from
$k_0=\lceil(\log n)^2\rceil$. The full normalization satisfies
\begin{equation}\label{eq:farnormal}
 \E |F_B(1/2+it)F_B(1/2+is)|^2
 \ll L^2(1+d_0^{-2})(1+\log n)^C.
\end{equation}
\end{lem}
\begin{proof}
At one prime write $r_p=p^{-1/2}$ and $\phi=(t-s)\log p$. The Fourier
expansion of the Poisson kernel gives exactly
\[
 \frac{\E[|1-r_pe^{i\theta}|^{-2}|1-r_pe^{i(\theta+\phi)}|^{-2}]}
 {(1-r_p^2)^{-2}}
 =\sum_{a\in\mathbb Z}r_p^{2|a|}e^{ia\phi}
 =\frac{1-r_p^4}{1-2r_p^2\cos\phi+r_p^4}.
\]
The logarithm of this ratio is $2\cos\phi/p+O(p^{-2})$, and the
logarithm of the unnormalized expectation is $(2+2\cos\phi)/p+O(p^{-2})$, uniformly
in $\phi$. For $Y_t=-\log|1-r_pe^{i\theta}|$ and the corresponding
$Y_s$, moments under the normalized two-point tilt satisfy
\[
 \begin{aligned}
 \E Y_t=\E Y_s&=(1+\cos\phi)/p+O(p^{-3/2}),\\
 \Var(Y_t)=\Var(Y_s)&=1/(2p)+O(p^{-3/2}),\\
 \Cov(Y_t,Y_s)&=\cos\phi/(2p)+O(p^{-3/2}).
 \end{aligned}
\]
Indeed, the leading terms of the log moduli are $r_p\cos\theta$ and
$r_p\cos(\theta+\phi)$, and their second harmonics have uniform mean
zero. The density is $1+2r_p(\cos\theta+\cos(\theta+\phi))+O(r_p^2)$.
The third absolute central moment of the vector is $O(p^{-3/2})$.
Independence across primes, including independence of the tail from
$\F_{y_k}$, is preserved.

The prime number theorem and partial summation give
\begin{equation}\label{eq:coslayer}
 \sum_{y_i<p\le y_{i+1}}\frac{\cos(d_0\log p)}p
 =\int_{e^i}^{e^{i+1}}\frac{\cos(d_0 v)}v\dd v
 +O((1+d_0)e^{O(i)}e^{-c\sqrt{e^i}}).
\end{equation}
The integral is $O((d_0e^i)^{-1})$, also for a truncated final layer.
For the first range, $d_0e^k\ge e^{C_*-1}$ and $e^k\gg n^r$. The
prime number theorem errors and third moments beyond $k$ sum to less
than any fixed negative power of $n$. The sum of absolute values of
the integrals is $O(e^{-C_*})$. This proves \eqref{eq:two-normal}
and bounds the cumulative extra drift relative to the one-point
centering by $O(1)$.

Let $\Sigma_i$ be the covariance matrix of the complete layer
$(y_i,y_{i+1}]$ under the two-point tilt. For large enough $C_*$ and
arbitrary fixed $D'$,
\[
 \lambda_{\min}(\Sigma_i)\ge1/4,\qquad
 \|\Sigma_i-I_2/2\|\le C e^{-C_*}e^{-(i-k)}+O_{D'}(n^{-D'}).
\]
After covariance standardization the two-dimensional Berry--Esseen
bound for convex sets \cite[Theorem~1.1]{Raic} gives arbitrarily high
polynomial accuracy for rectangles. Partition $[-n^A,n^A]^2$ into
$O(n^{4A})$ squares of side $n^{-A}$, with tail probability
$O(n^{-2A})$. Choose $A$ large in terms of $D$, then the accuracy
large in terms of $A,D$. Coupling the bin indices as in
Lemma~\ref{lem:ballot} gives independent Gaussian increments across
layers with accumulated error $o(1)$ and failure probability $O(n^{-D})$.

Use the same independent standard Gaussian vectors $g_i$ to compare
$\Sigma_i^{1/2}g_i$ and $g_i/\sqrt2$. The spectral lower bound makes
the square root Lipschitz here, so
$\sum_i\|\Sigma_i^{1/2}-I_2/\sqrt2\|^2=O(1)$. Each coordinate of
the accumulated difference is a Gaussian martingale of bounded total
variance. Its maximum absolute value exceeds $C\log n$ with probability
$O(\exp(-c(\log n)^2))$. Adding the bounded drift and interpolating
with Brownian bridges as above proves the comparison.

The last layer $y_n<p\le B$ can have arbitrarily small variance.
It contributes $O(1)$ to the multiplicative normalization and enters
no integer-depth barrier. For a comparison involving the terminal
log modulus, its centered increment has mean and Hoeffding proxy
$O(1)$ under the tilt, so its absolute value is at most $C\log n$
except with probability $O(\exp(-c(\log n)^2))$.

In the second distance range, Mertens' estimate bounds the prime sum
up to $\log p=(1+\log n)^4$ by $O(\log\log n)$. Beyond this point
partial summation and the cosine integral give an upper bound
$\max(0,\log(1/d_0))+O(\log\log n)$ for the total cross sum.
The exact one-prime formula yields \eqref{eq:farnormal}.
Since $d_0e^{k_0}$ exceeds every fixed power of $n$, the coupling
applies beyond $k_0$. Under the full two-point tilt the absolute
centered positions at $k_0$ are at most $C(\log n)^2$ except with
probability smaller than every negative power of $n$, by the
$O(k_0)$ drift and Hoeffding proxy. All tail comparisons are uniform
in a given prefix. We construct a coupling separately for each pair
and integrate the resulting bounds.
\end{proof}

\begin{lem}[Weighted common prefix]\label{lem:prefix}
For $0<|t-s|<1$ let
$k=\lfloor\log(1/|t-s|)\rfloor+C_*$ with $1\le k\le n$.
Set $a'=K+\log(4+|t|)$ and, for $v=t,s$, write
$z'_v=a'-X_k(v)$ and $B_v=1+z'_v+\log n$. Let $E_{\rm pre}$ be survival
of both paths under their own barriers through $k$. For fixed $p>1$,
which may be arbitrarily close to one,
\begin{equation}\label{eq:prefix}
 \E[|F^{[k]}(t)F^{[k]}(s)|^2\ind_{E_{\rm pre}}B_tB_s]
 \ll e^{3k+2a'}(1+a'+\log n)^C k^{-3/(2p)}.
\end{equation}
Imposing also $z_k(t),z_k(s)\ge b_*\log k$ gains a factor $k^{-b_*/2}$.
\end{lem}
\begin{proof}
The common level $a'$ dominates both barriers. Tilting only at $t$
turns the left side into
\[
 C(y_k)^3 e^{2a'}\E_{\Q_t}[\ind_{E_{\rm pre}} e^{-2z'_s}B_tB_s].
\]
By \eqref{eq:osc}, $D_{ts}=|z'_t-z'_s|$ has every fixed exponential
moment uniformly, since $e^k|t-s|=O(1)$. On survival,
$-2z'_s\le-z'_t+D_{ts}$ and $B_s\le B_t(1+D_{ts})$.
Apply H\"older with exponents $p,p/(p-1)$, using
\eqref{eq:expballot} at the constant level $a'$ for the first factor
and oscillation for the second. This gives $k^{-3/(2p)}$ and
$C(y_k)\asymp e^k$ gives the stated normalization. For the additional
gain, extract $e^{-z'_t}\le k^{-b_*/2}e^{-z'_t/2}$ before H\"older's
inequality. The remaining exponential suffices in \eqref{eq:expballot}.
\end{proof}

\section{Almost sure convergence of the retained critical mass}\label{sec:safe}

There are two steps in passing from $U_B$ to an almost sure limit.
We first derive the limit of the truncated mass from an absorbed
process. The convergence in probability of $U_B$ will enter only
in the identification of that limit.

\subsection{Derivative mass and late visits to the barrier}

\begin{prop}[Absorbed derivative mass]\label{prop:deriv}
With integration in $t$ over $\R$, put
\[
 Z_j^K=\int\omega m_{y_j}\ind_{\tau>j},\qquad
 D_j^K=\int\omega m_{y_j} z_j\ind_{\tau>j}.
\]
For fixed $b_*>0$ and deterministic integer $N\ge1$, mark a path
at its first visit from depth $N$ onwards to the indicated strip,
keeping the mark thereafter. Thus
\[
 H_j^{[N]}(t)=
 \ind_{\{\exists i\in\{N,\ldots,j\}:0\le z_i(t)\le b_*\log i\}},
 \qquad H_j^{[N]}=0\quad(j<N).
\]
Write $D_j^{K,[N]}=\int\omega m_{y_j}z_j\ind_{\tau>j}H_j^{[N]}$.
Then $D_j^K$ is a nonnegative $L^1$-bounded submartingale with
$D_j^K\to D_\infty^K<\infty$ almost surely. For each fixed $\eps>0$,
\begin{equation}\label{eq:marked}
 \sup_{j\ge N} Z_j^K=O_{f,K,\eps}(N^{-1/2+\eps}),\qquad
 \sup_{j\ge N}D_j^{K,[N]}=O_{f,K,b_*,\eps}(N^{-1/2+\eps})\quad\as
\end{equation}
Moreover, $T_j=\int\omega m_{y_j}(a_K-X_j)_+^3$ is a nonnegative
submartingale with $\E T_j\ll_K1+j^{3/2}$. For $q_n\asymp n^{1/3}$,
$T_{q_n}/n\to0$ almost surely.
\end{prop}
\begin{proof}
Under $\Q_t$ the increment $\Delta_{j+1}=X_{j+1}-X_j$ is independent
of the prefix and centered by \eqref{eq:drift}. Absorption gives
\[
 \E_{\Q_t}[z_{j+1}\ind_{\tau>j+1}\mid\mathcal G_j]
 =\ind_{\tau>j}\left(z_j+
 \E_{\Q_t}[(\Delta_{j+1}-z_j)_+\mid\mathcal G_j]\right).
\]
Return to $\Pp$ using consistency of the densities and integrate.
The identity gives the submartingale property of $D_j^K$. The mean
overshoot at step $j$ satisfies
\[
 o_j(t)=\E_{\Q_t}[(X_j-a_K)\ind_{\tau=j}]
 \ll(1+a_K+\log j)^Cj^{-3/2}.
\]
Indeed, if the last increment is at most $C\log j$, both the preceding
gap and the overshoot at a first crossing are at most $C\log j$.
Use \eqref{eq:ballot} at the preceding step and integrate the Hoeffding
tail for larger increments. The latter error is smaller than every
fixed negative power of $j$, and bounded $j$ can be treated directly.
Since $\int\omega(1+a_K)^C<\infty$,
\[
 \E D_j^K=\int\omega a_K+\sum_{i\le j}\int\omega o_i\ll_K1.
\]
The submartingale convergence theorem yields the claimed finite limit.
We need no uniform integrability.

The nonnegative supermartingale $Z_j^K$ satisfies
$\E Z_j^K\ll_K j^{-1/2}(1+\log j)^C$ by \eqref{eq:surv}. Hence
\[
 \Pp\{\sup_{j\ge N}Z_j^K>N^{-1/2+\eps}\}
 \ll N^{-\eps}(1+\log N)^C.
\]
This is summable on dyadic $N$. Monotonicity fills in intermediate
values. The marks are adapted and nondecreasing in $j$, and the gap
on survival is nonnegative. The same conditional identity therefore
makes $D_j^{K,[N]}$ a nonnegative submartingale. Starting from zero,
it gains in expectation through overshoots on previously marked paths,
bounded by $\int\omega o_j$, and through newly marked paths. The latter
contribution is at most
\[
 \int\omega(t)\E_{\Q_t}
 [z_j\ind_{\tau>j,\,0\le z_j\le b_*\log j}]\dd t
 \ll j^{-3/2}(1+\log j)^C.
\]
Consequently
\[
 \sup_{j\ge N}\E D_j^{K,[N]}
 \ll\sum_{i\ge N}i^{-3/2}(1+\log i)^C
 \ll N^{-1/2}(1+\log N)^C.
\]
Apply the maximal inequality first with a finite terminal depth and
let that depth tend to infinity. The same probability bound follows.
Borel--Cantelli on dyadic $N$ and monotonicity of the marks in $N$
prove \eqref{eq:marked}.

Finally $x\mapsto(a_K-x)_+^3$ is convex. Conditional Jensen under
$\Q_t$ followed by the change of measure gives the submartingale
property of $T_j$. The moment estimate follows by integrating
$\E_{\Q_t}|X_j|^3\ll j^{3/2}$ from Hoeffding's inequality. On
$2^h\le n\le2^{h+1}$ we have $q_n\le C2^{h/3}$ and
\[
 \Pp\{\max_{j\le C2^{h/3}}T_j>2^{3h/4}\}
 \ll 2^{h/2-3h/4}=2^{-h/4}.
\]
Borel--Cantelli gives $T_{q_n}/n\le2^{-h/4}$ eventually.
\end{proof}

\subsection{Truncation and conditional concentration}

\begin{defn}[Retained frequencies]\label{def:safe}
Fix a deterministic integer $l_0=l_0(n)\asymp n^{1/3}$, with the
comparison constants chosen in advance, and fix $b_*\ge12$. Put
\begin{equation}\label{eq:safemask}
 S_B(t)=\ind_{\tau(t)>n}\prod_{j=l_0}^n\ind_{z_j(t)\ge b_*\log j}.
\end{equation}
The barrier-truncated spectrum, also called the safe spectrum, with
frequency and amplitude cutoffs is
\begin{equation}\label{eq:asafe}
 J_B^{\mathrm s}
 =\{t:S_B(t)=1,\ |t|\le H,\ |a_B(t)|\le L n^{-M}\},\qquad
 a_B^s(t)=a_B(t)\ind_{J_B^{\mathrm s}}(t).
\end{equation}
Where specified we intersect $J_B^{\mathrm s}$ with $[-n^R,n^R]$.
We fix $M,b_*,R$ before sending the scale to infinity. Here $R\ge10$
suffices whenever a polynomial cutoff is needed. All indicators are
jointly measurable in $\F_B\otimes\mathcal B(\R)$. The future event
$\EE$ is absent from their definition.
\end{defn}

The following estimate allows additional information to be recorded
before the stricter barrier is imposed. The resulting uniformity
will let us separate frequencies according to their last visit to
the strip.

\begin{lem}[Conditional concentration with a prefix mark]\label{lem:center}
Let $l\ge c n^{1/3}$ and $q=l+\lceil n^{1/3}\rceil<n$ be deterministic
integers. Let $A_l(t)$ be a jointly measurable mark determined by
$\F_{y_{l-1}}$. Define
\[
 H_{l,A}(t)=\ind_{\tau>n}\ind_{A_l(t)}
       \prod_{j=l}^n\ind_{z_j\ge b_*\log j},\qquad
 U_{l,A}=\sqrt\ell\int\omega m_B H_{l,A}.
\]
Write $U^c_{l,A}$ for the restriction of this integral to $|t|\le n^R$.
For $b_*\ge12$,
\begin{equation}\label{eq:centervar}
 \E|U^c_{l,A}-\E(U^c_{l,A}\mid\F_{y_q})|^2
 \ll n^{-25/12}(1+\log n)^C+n^{1-2b_*}.
\end{equation}
The expected mass of the omitted tail is $O(n^{1/2-R})$. The bounds
are uniform over the marks.
\end{lem}
\begin{proof}
Condition at the deterministic depth $q$, writing $\mathcal G_q=\F_{y_q}$.
Factor the integrand into a prefix and a tail by setting
\[
 \begin{aligned}
 H_q(t)&=\ind_{A_l(t)}\ind_{\tau(t)>q}
          \prod_{j=l}^q\ind_{z_j(t)\ge b_*\log j},\\
 W_q(t)&=\omega(t)m_{y_q}(t)H_q(t),\qquad
 C_T=C(B)/C(y_q),\qquad R_t=F_B(1/2+it)/F^{[q]}(t),\\
 Y_t&=|R_t|^2C_T^{-1}\prod_{j=q+1}^n
             \ind_{z_j(t)\ge b_*\log j}.
 \end{aligned}
\]
The stricter inequalities imply survival in the tail, so
$U^c_{l,A}=\sqrt\ell\int_{|t|\le n^R}W_q(t)Y_t\dd t$. Given the
prefix, let $p_t^{(1)}$ be the probability of the tail inequalities
under the one-point tilt and $p_{ts}^{(2)}$ the probability of both
sets of inequalities under the two-point tilt. Then, exactly,
\[
 \Cov(Y_t,Y_s\mid\mathcal G_q)
 =K_{ts}p_{ts}^{(2)}-p_t^{(1)}p_s^{(1)},\qquad
 K_{ts}=\E|R_tR_s|^2/C_T^2.
\]
Integrate this covariance against $\ell W_q(t)W_q(s)\dd t\dd s$ and
take expectation.

\emph{Near the diagonal.}
For $|t-s|\le e^{-l}$ we may drop the subtracted product of conditional
means, retaining the actual two-point mass as an upper bound. Set
$k=\lfloor\log(1/|t-s|)\rfloor+C_*$ off the diagonal.
For $k\le n$ both paths satisfy the stricter barrier at $k$.
Lemma~\ref{lem:prefix} with $p=6/5$ gives the power $k^{-5/4-b_*/2}$.
Write $T=n-k$. If $T\le C(\log n)^2$, the bound one for the tail
probability is at most $C'B_tB_s/(1+T)$ since
$B_tB_s\ge(1+\log n)^2$. For larger $T$, the independent Brownian
survival estimates from Lemma~\ref{lem:branch} give the same bound
plus a conditional failure probability $O(n^{-Q})$ for arbitrary
fixed $Q$.

By \eqref{eq:two-normal} the exponential factors combine to give
$e^{3k}e^{2(\ell-k)}e^{-2\ell}=e^k$, cancelled by the distance
shell of length $O(e^{-k})$. At $k=n$ the remaining moment is
$O(1)$ by the one-prime formula on the incomplete layer. For $|t-s|<1$ the weight
$\omega(t)\omega(s)e^{2a'}(1+a')^C$ is bounded by an integrable
function of $t$. With $\alpha=5/4+b_*/2\ge29/4$ the main term is
at most
\[
 \begin{aligned}
 C n(1+\log n)^C\sum_{k=l}^n\frac{k^{-\alpha}}{1+n-k}
 &\ll (1+\log n)^C
       \{l^{-25/4}+n^{-25/4}(1+\log n)\}\\
 &\ll n^{-25/12}(1+\log n)^C.
 \end{aligned}
\]
For the failure term we keep the prefix restrictions. Since
$B_tB_s\ge1$, the same shell integration bounds this term by
$Cn^{1-Q}(1+\log n)^C\sum_{k\ge l}k^{-\alpha}$, negligible for
large fixed $Q$.

If $k>n$, then $|t-s|\ll e^{-n}$ and
\[
 \omega(s)m_{y_n}(s)\ind_{\tau>n,\ z_n\ge b_*\log n}
 \le C_K e^n n^{-2b_*}
\]
because $\omega(s)e^{2a_K(s)}$ is bounded. The normalized two-point
moment of the incomplete layer is $O(1)$. The neighborhood has length
$O(e^{-n})$, and $\E m_{y_n}(t)=1$ with $\int\omega=1$. This gives
$O(n^{1-2b_*})$.

\emph{Away from the diagonal.}
For $|t-s|>e^{-l}$ we have $|t-s|e^q\ge e^{n^{1/3}}$. The exact
one-prime formula of Lemma~\ref{lem:branch} and \eqref{eq:coslayer}
give $K_{ts}=1+O(\exp(-c n^{1/3}))$. On each subsequent complete
layer the differences in mean and marginal variance between the two-point
and one-point tilts, the cross covariance and the sums of third
moments are smaller than every negative power of $n$.

Here we need to preserve individual threshold decisions. We therefore
compare only the integer-depth positions, with finer accuracy than in
the Brownian comparison. Given $Q$, take mesh $n^{-A}$ on
$[-n^A,n^A]^2$ with $A>Q+6$. There are $O(n^{4A})$ cells and the
tail probability is $O(n^{-2A})$. Take the Berry--Esseen and
covariance errors sufficiently small, using the square-root comparison
of Lemma~\ref{lem:branch} with the present arbitrarily high polynomial
accuracy. By maximal coupling layer by layer we can compare the
two-point process and two independent one-point processes to the same
Gaussian sequence, with cumulative position errors at most
$n^{-Q-3}$ and failure probability $O(n^{-Q-2})$. No bridges enter
this comparison.

Given any prefix, the variance of each subsequent Gaussian position
is bounded below by that of a complete layer, so the densities are
uniformly bounded. The probability of coming within $n^{-Q-3}$ of
any of at most $2n$ thresholds is $O(n^{-Q-2})$. Outside these
exceptions both tests agree, uniformly in the prefix. In particular,
\begin{equation}\label{eq:tailcenter}
 |p_{ts}^{(2)}-p_t^{(1)}p_s^{(1)}|\ll_Q n^{-Q}.
\end{equation}
The incomplete final layer affects $K_{ts}$ only.

To integrate this uniform error, discard the marks and stricter
barriers from $W_q$, retaining only survival through $q$. We claim
\begin{equation}\label{eq:prefixweight}
 \E\iint_{\substack{|t|,|s|\le n^R\\|t-s|>e^{-l}}}
 W_q(t)W_q(s)\dd t\dd s\ll n^2.
\end{equation}
For distances at least $n^{-1/8}$ apply \eqref{eq:farnormal} up to
$y_q$ and divide by $C(y_q)^2$. Its proof applies with the same $n$
since $q\ge c n^{1/3}$, and integration gives
$O(n^{1/8}(1+\log n)^C)$. For smaller distances the separation depth
is $k\le l+C_*<q$. Use \eqref{eq:prefix} with $p=6/5$ and keep only
the normalizing moment after $k$. The shell length cancels $e^k$,
leaving a bound $C(1+\log n)^C\sum k^{-5/4}$ by the integrability
noted above. This proves \eqref{eq:prefixweight}. The bound holds for any
$0\le W_q(t)\le\omega(t)m_{y_q}(t)\ind_{\tau(t)>q}$ provided
$l+C_*<q$ and $c n^{1/3}\le q\le n$. We will use this observation
in Section~\ref{sec:energy}. In the present application, multiplying
\eqref{eq:prefixweight} by $\ell\, O(n^{-Q})$ from
\eqref{eq:tailcenter} and the bound on $K_{ts}-1$ gives an
off-diagonal contribution $O(n^{3-Q})$ to \eqref{eq:centervar}.

\emph{Frequency tails.}
The tail and its conditional expectation have first moments bounded by
$\sqrt\ell\int_{|t|>n^R}\omega(t)\dd t=O(n^{1/2-R})$. All conditioning
has stopped at $\mathcal G_q$.
\end{proof}

\subsection{The pathwise limit and its identification}

\begin{thm}[Retained mass]\label{thm:mass}
Fix $b_*\ge12$, with $b_*>M+2$ for the second conclusion. Along
any prescribed deterministic sequence $B=B_m$ with $\log\log B_m\asymp m$,
almost surely on $\EE$,
\begin{equation}\label{eq:safemass}
 \sqrt\ell\int\omega m_B S_B\longrightarrow\V,\qquad
 \frac{\sqrt\ell}{2\pi C(B)}\int|a_B^s|^2\longrightarrow\V.
\end{equation}
The second limit also holds with the additional cutoff $|t|\le n^R$
for $R\ge10$. The exceptional set may depend on the prescribed sequence.
\end{thm}
\begin{proof}
\emph{Existence of the limit.}
Set $l=l_0$, $q=l+\lceil n^{1/3}\rceil$, and let $S_q$ denote the
survival and stricter inequalities through $q$. With the mark
identically one,
\[
 \E(U_{l,\Omega}\mid\F_{y_q})=\sqrt\ell\int\omega m_{y_q} S_q p_t^{(1)}.
\]
On $S_q=1$, the Brownian coupling from depth $q$ in
Lemma~\ref{lem:ballot} sandwiches $p_t^{(1)}$ between
\[
 2\Phi\left(\frac{(z_q-C\log n)_+}{\sqrt{(n-q)/2}}\right)-1
 \quad\text{and}\quad
 2\Phi\left(\frac{z_q+C\log n}{\sqrt{(n-q)/2}}\right)-1
\]
up to additive errors $O(n^{-D})$. For the lower bound require the
continuous path to stay below the lowered barrier, with $C$ absorbing
$b_*\log j\le b_*\log n$ and the coupling error. For the upper bound
drop the extra margin and raise the barrier. The comparison holds
uniformly in the initial gap.

For $v\ge0$ we have $|2\Phi(v)-1-\sqrt{2/\pi}v|\ll v^3$. The linear
coefficient after multiplication by $\sqrt\ell$ is
$\sqrt\ell\sqrt{2/\pi}/\sqrt{(n-q)/2}
=(2/\sqrt\pi)(1+O(q/n))$ since $0\le\ell-n<1$.
After integration the error is bounded by a constant times
\[
 (\log n)Z_q^K+(T_q+(\log n)^3 Z_q^K)/n
 +(q/n)D_q^K+n^{1/2-D}Z_q^K.
\]
This tends to zero almost surely by Proposition~\ref{prop:deriv}.
The excluded derivative mass is at most $D_q^{K,[l]}\to0$. Hence
the conditional mean tends to $(2/\sqrt\pi)D_\infty^K$.
The second moment in Lemma~\ref{lem:center} and the first moments of
the tails for $R\ge10$ are summable along the sequence. The same limit
therefore holds almost surely for $U_B^s=\sqrt\ell\int\omega m_BS_B$.

\emph{Identification on the barrier event.}
For $\E[\ind_{\EE}(U_B-U_B^s)]$, first bound $\ind_{\EE}$ in the
integrand by survival of the individual path through $n$ and then
change to $\Q_t$. A discarded surviving path visits the strip at
some $j\ge l$. The endpoint estimate \eqref{eq:ballot} costs
$j^{-3/2}(1+a_K+\log n)^C$, and subsequent survival from a gap of
size $O(\log n)$ costs $O((1+\log n)^C/\sqrt{1+n-j})$ by reflection.
Summing and integrating gives
\[
 \begin{aligned}
 \E[\ind_{\EE}(U_B-U_B^s)]
 &\ll\sqrt n(1+\log n)^C\sum_{j=l}^n j^{-3/2}(1+n-j)^{-1/2}\\
 &\ll(1+\log n)^C(l^{-1/2}+n^{-1/2})=o(1).
 \end{aligned}
\]
Since $U_B\ip\V$ by \eqref{eq:massdef}, uniqueness of the limit in probability
after multiplication by $\ind_{\EE}$ gives
$(2/\sqrt\pi)D_\infty^K=\V$ almost surely on $\EE$.
In particular, intersecting over the integer heights and using
\eqref{eq:barrier}, almost surely $D_\infty^K=\sqrt\pi\,\V/2$ for
all sufficiently large integers $K$. The starting height can depend
on the path.

\emph{Additional cutoffs.}
At depth $n$ the retained gap is at least $b_*\log n$.
Since $e^{a_K(t)}/|1/2+it|\ll_K1$ and $C(B)\asymp L$, violation
of the amplitude bound requires a centered increment exceeding
$(b_*-M)\log n-O_K(1)$ in the last incomplete layer. Its probability
under $\Q_t$ is $O(\exp(-c(\log n)^2))$ uniformly in $t$, still
summable after multiplication by $\sqrt n\int\omega$. The frequency
tails have expectations $O(\sqrt n/H)$ and $O(n^{1/2-R})$,
respectively. Summability gives almost sure vanishing of the mass
lost to these cutoffs, proving \eqref{eq:safemass}.
\end{proof}

\section{Discarded frequencies and local entropy}\label{sec:bad}

To recover the original polynomial we must estimate a maximum over
time. A first moment bound for the discarded mass alone need not be
summable. The location of that mass matters. On a frequency interval
of radius $r$ about $v_0$, removing the common phase $e^{iv_0u}$ leaves
phase increments of size at most $r|\Delta u|$. On a time interval of
length $W$ we can therefore begin a chaining argument with just
$O(1+Wr)$ points. We first estimate the mass of pairs farther apart
than $r$. This identifies a short interval outside which the mass is
small, while inside it we can exploit the reduced number of time points.

\subsection{The last visit to the barrier strip}

We classify every surviving path that fails the buffer condition by
its last visit to the strip. The terminal amplitude is unrestricted
in this classification. The only separate amplitude estimate will be
on $\{S_B=1\}$, where the last complete layer already has a large gap.

Put $D=\lfloor n^{3/5}\rfloor$. For
$t\in[-H,H]\cap\{\tau>n\}\cap\{S_B=0\}$ let
$j_*(t)=\max\{j\in[l_0,n]:z_j(t)<b_*\log j\}$, where $j$ is integral.
Write $J_1,J_2,J_3$ for the respective sets on which $j_*$ lies in
\[
 [l_0,\lfloor n/2\rfloor],\qquad
 (\lfloor n/2\rfloor,n-D],\qquad (n-D,n].
\]
An early last visit leaves enough time for conditional concentration.
For the third set we use a new distance scale.

\begin{prop}[Early and late visits]\label{prop:high}
For $b_*\ge12$, fixed $R\ge10$ and along a prescribed sequence $\ell\asymp m$,
\begin{equation}\label{eq:earlybad}
 \mu_B(J_1)+\mu_B(J_2)=O_f(n^{-1/8})\quad\as
\end{equation}
For $\mu=\mu_B|_{J_3}$, $\mu^c=\mu|_{[-n^R,n^R]}$ and
$r_3=e^{4D}/L$, we have
\begin{align}
 \E\mu(\R)&\ll n^{-1}\sqrt D(1+\log n)^C,\label{eq:late1}\\
 \E\iint_{|t-s|>r_3}\mu^c(\dd t)\mu^c(\dd s)
 &\ll n^{-36/35}(1+\log n)^C.\label{eq:late2}
\end{align}
\end{prop}
\begin{proof}
For $J_1,J_2$ extend the frequency integrals to the whole real line. Apply Lemma~\ref{lem:center} with
$l=\lfloor n/2\rfloor+1$ and $l=n-D+1$, respectively. The mark
$A_l(t)$ records at least one visit in the relevant interval ending
at $l-1$, hence is $\F_{y_{l-1}}$-measurable. The stricter inequalities
from $l$ onwards ensure that the last visit lies in that interval.
In both cases $q=l+\lceil n^{1/3}\rceil<n$ for large $n$. The resulting upper bound for the mass is $(2\pi C(B)/L)U_{l,A}$, with bounded prefactor.
Reflection gives
$\sqrt\ell p_t^{(1)}\ll\sqrt{n/(n-q)}z_q+O(n^{1/2-D_0})$
for arbitrarily large $D_0$, since $z_q\ge b_*\log q$ absorbs the
$O(\log n)$ error on the retained prefix. The conditional mean is
bounded by
\[
 C\sqrt{n/(n-q)}D_q^{K,[N]}+O(n^{1/2-D_0}Z_q^K),
\]
with $N=l_0$ and $N=\lfloor n/2\rfloor+1$, respectively.
Proposition~\ref{prop:deriv} gives $O_f(n^{-1/6+\eps})$ and
$O_f(n^\eps/\sqrt D)$. By \eqref{eq:centervar} the probability that
the centered part on $[-n^R,n^R]$ exceeds $n^{-1/8}$ in modulus is
\[
 O(n^{1/4-25/12}(1+\log n)^C+n^{5/4-2b_*})
 =O(n^{-11/6}(1+\log n)^C+n^{5/4-2b_*}).
\]
The frequency tail costs $O(n^{5/8-R})$ at that threshold. Taking
$R\ge10$ and $\eps<1/24$ proves \eqref{eq:earlybad} by summability.

For $J_3$, the probability of a visit at depth $j$ followed by
survival gives a total mass bound
\[
 C\sqrt n(1+\log n)^C\sum_{j>n-D}^{n}
 j^{-3/2}(1+n-j)^{-1/2},
\]
which proves \eqref{eq:late1}. Write $d_0=|t-s|$. For $r_3<d_0<n^{-1/8}$ take $k$ as in
Lemma~\ref{lem:branch}. There are
$T=n-k\ge3D$ layers after separation. Given an initial gap $z$,
let $z_+=1+z+C\log n$ and $H_0=C'\log n$. With the coupling errors
absorbed in these constants, the Brownian path must survive under
the raised barrier and come within a gap $y\in[0,H_0]$ at one of the
last $D$ integer depths. If $h$ layers remain at that visit,
\eqref{eq:heat} bounds the density by $Cz_+ yT^{-3/2}$ since
$T-h\ge2T/3$. Subsequent survival costs at most
$C\min(1,y/\sqrt h)$, interpreted as one for $h=0$. Thus the
one-path probability is at most
\[
 \begin{aligned}
 C z_+T^{-3/2}\sum_{h=0}^D
  \int_0^{H_0}y\min(1,y/\sqrt h)\dd y
 &\le C z_+T^{-3/2}(H_0^2+H_0^3\sqrt D)\\
 &\ll(1+z+\log n)T^{-3/2}\sqrt D(1+\log n)^C.
 \end{aligned}
\]
The survival factor after the visit is what reduces the cost from
$D$ to $\sqrt D$. Multiply the two bounds and apply \eqref{eq:prefix}
with $p=21/20$, so $3/(2p)=10/7$. By \eqref{eq:two-normal},
the common prefix and the tail normalizations, including the
prefactor from the two measures, contribute at most
\[
 C n e^k e^{2a'} k^{-10/7}(1+a'+\log n)^C\omega(t)\omega(s).
\]
Indeed $(\sqrt\ell/L)^2 e^{2(\ell-k)}e^{3k}\asymp n e^k$.
For fixed $t$ the shell at $k$ has length $O(e^{-k})$ in $s$.
For $|t-s|<1$ the remaining weight
$\omega(t)\omega(s)e^{2a'}(1+a')^C$ is integrable in $t$ uniformly
in the displacement. The resulting contribution is
\[
 \ll nD(1+\log n)^C\sum_{k\le n-3D}k^{-10/7}(n-k)^{-3}
 \ll(1+\log n)^C(D n^{-2}+n^{1-10/7}/D).
\]
Indeed, for $k\le n/2$ sum $k^{-10/7}$ and use $(n-k)^{-3}\ll n^{-3}$.
For $k>n/2$ use $k^{-10/7}\ll n^{-10/7}$ and
$\sum_{h\ge3D}h^{-3}\ll D^{-2}$.
For $d_0\ge n^{-1/8}$, use \eqref{eq:farnormal} with the two
independent paths started at $k_0=\lceil(\log n)^2\rceil$. Their
initial positions are $O_Q((\log n)^2)$ outside an event of
probability $O(n^{-Q})$ under the double tilt, by bounded layer
drifts and Hoeffding's inequality. The same integration against the
absorbed heat kernel now gives a cost $O(\sqrt D n^{-3/2}(1+\log n)^C)$ for each tail
path. Distance integration contributes $n^{1/8}$, giving
$O(D n^{-2+1/8}(1+\log n)^C)$ overall. The coupling failure in the
first range, after weighting by the prefix, contributes at most
\[
 Cn^{1-Q}(1+\log n)^C\sum_{k\le n}k^{-10/7}.
\]
In the second range \eqref{eq:farnormal} costs only a fixed power of
$n$, so a sufficiently large fixed $Q$ suffices throughout. With
$D\asymp n^{3/5}$ the three main exponents are $-7/5,-36/35,-51/40$,
all below $-1$. This proves \eqref{eq:late2}.
For $D\asymp n^\delta$ the distant-pair sum requires
$1-10/7-\delta<-1$, whereas the cluster estimate below requires
$-2+3\delta/2<-1$. Thus $4/7<\delta<2/3$ is admissible and $3/5$
leaves room for both estimates.
\end{proof}

\subsection{Measurable clusters and maximal inequalities}

\begin{lem}[Selecting a narrow cluster]\label{lem:cluster}
For a finite nonnegative Borel measure $\nu$ and $r\ge0$, set
$F(r)=\iint_{|t-s|>r}\nu(\dd t)\nu(\dd s)$. For each deterministic
$\eps>0$ one may select a center $v$ measurably in $\nu$ so that
\[
 \nu(\R\setminus[v-2r,v+2r])\le\sqrt{F(r)}+\eps.
\]
\end{lem}
\begin{proof}
Take $v=0$ for the zero measure. If $e=\nu(\R)>0$, the average of
$\nu(\R\setminus[v-r,v+r])$ with respect to $\nu(\dd v)/e$ is
$F(r)/e$. Its infimum is at most $\min(e,F(r)/e)\le\sqrt{F(r)}$.
For $r>0$ choose a real center achieving the bound with error
$\eps/2$. A rational center within $r/2$ covers this interval after
doubling its radius. Selecting the first qualifying rational in a
fixed enumeration is measurable.

For $r=0$, enumerate the quantiles
$\inf\{x:\nu((-\infty,x])\ge ue\}$ for rational $u\in(0,1)$.
They are measurable and include every positive atom by the jump of
the distribution function there. If $e\le\sqrt{F(0)}+\eps$ take
$v=0$. Otherwise the infimum bound supplies a qualifying atom and we
take the first qualifying quantile.
\end{proof}

When the pair estimate is available only on $[-n^R,n^R]$ we will
select the cluster for the restricted measure. In the next two lemmas
an initially measurable set $J\subset[-H,H]$ means that $\ind_J$ is
$\F_B\otimes\mathcal B([-H,H])$-measurable. Thus, on conditioning on
$\F_B$, the frequencies are fixed and all randomness comes from the new
prime band.

\begin{lem}[Moments under an amplitude bound]\label{lem:mom}
Fix the degree $k\ge1$, $d>1$ and $h>0$. For $P_{k,u}(J)$ as in
\eqref{eq:poly} and initially measurable $J$, write $e(J)=\mu_B(J)$,
$w_t=(p^{-1/2-it})_{B<p\le B^d}$ and
\[
 A_{k,u}(J)=\frac{\ell^{1/4}}{2\pi k!}
          \int_J a_B(t)e^{itu}w_t^{\otimes k}\dd t.
\]
Then $k!\|A_{k,u}\|^2\ll_{k,d,h} e(J)$. If $|a_B|\le L n^{-M}$ on $J$,
each nontrivial bipartition operator norm is $\ll_{k,d,h} n^{1/4-M}$
and for every even $p\ge2$,
\begin{equation}\label{eq:polymom}
 \|P_{k,u}(J)\|_{p\mid\F_B}
 \le C_k\sqrt{p\,k!\|A_{k,u}\|^2}+C_{k,d,h}p^{k/2}n^{1/4-M}.
\end{equation}
For $k=1$ the last term may be omitted.
The coefficient of the first term depends only on $k$.
The constant in the second may also depend on the fixed sampling
and cutoff parameters.
\end{lem}
\begin{proof}
The adjoint of \eqref{eq:frame} gives
$k!\|A_{k,u}\|^2\ll_{k,d,h}\ell^{1/2}L^{-1}\int_J|a_B|^2=e(J)$.
For $1\le i<k$, let $h'$ and $h''$ be unit tensors of orders $i$
and $k-i$. By Cauchy--Schwarz the bipartition pairing is bounded by
\[
 \begin{aligned}
 |\langle A_{k,u},h'\otimes h''\rangle|
 &\ll_k\ell^{1/4}\|a_B\ind_J\|_\infty
 \|\langle w_t^{\otimes i},h'\rangle\|_{2}
 \|\langle w_t^{\otimes(k-i)},h''\rangle\|_{2}\\
 &\ll_{k,d,h} n^{1/4-M},
 \end{aligned}
\]
where both norms in $t$ are on $[-H,H]$ and the last step uses
\eqref{eq:frame}. Products of unit test tensors for a finer
partition are still unit tensors for a bipartition. Thus the same
bound holds for all partition norms with at least two groups.

To compare even moments, expand an analytic polynomial as
$P(z)^r=\sum_\alpha c_\alpha z^\alpha$. For independent standard
circular complex Gaussian coordinates $g$,
\[
 \E|P(f)|^{2r}=\sum_\alpha|c_\alpha|^2
 \le\sum_\alpha\alpha!|c_\alpha|^2=\E|P(g)|^{2r}.
\]
For homogeneous degree $k$, take independent copies $g_1,\ldots,g_k$
and condition on $g=k^{-1/2}\sum_i g_i$. In
$g_i=g/\sqrt k+\xi_i$ the joint residual vector is conditionally
centered circular Gaussian. Every positive-degree moment involving
only unconjugated residuals vanishes, even though the residuals are
correlated. Thus the conditional expectation of the decoupled
multilinear form is exactly $k^{-k/2}$ times the original polynomial
at $g$. Conditional Jensen bounds its coupled $L^p$ norm by
$k^{k/2}$ times the decoupled norm. Splitting real and imaginary parts
and applying Lata{\l}a's partition norm estimate
\cite[Theorem~1]{Latala} proves \eqref{eq:polymom}.
In degree one use $I_0(v)\le e^{v^2/4}$ directly, where $I_0$ is
the modified Bessel function.

These comparisons are pointwise in $u$. We will use the bound with
an amplitude cutoff only on the retained set.
\end{proof}

\begin{lem}[Local entropy without an amplitude bound]\label{lem:abnentropy}
Use the notation of Lemma~\ref{lem:mom}. Let
$J\subset[v_0-r,v_0+r]\cap[-H,H]$ be initially measurable, where
$v_0$ is real-valued, $r$ is nonnegative and both are $\F_B$-measurable.
For a deterministic interval $I$ of length $0\le W\le CL n^2$ and
fixed $Q>0$, except with conditional probability $O(n^{-Q})$,
\begin{equation}\label{eq:abnentropy}
 \sup_{u\in I}|P_{k,u}(J)|
 \ll_{k,d,h,Q}\sqrt{e(J)}(1+\log n)^{(k-1)/2}
 \sqrt{\log(2+Wr)+\log n+1}.
\end{equation}
The constant is independent of how many frequency cells cover $J$.
\end{lem}
\begin{proof}
Fix the prime coordinates through $B$. For an initially measurable
square-integrable amplitude $a$ with $\int_J|a|^2>0$, let
\[
 \nu_{a,J}(\dd t)=\frac{\ind_J(t)|a(t)|^2\dd t}{\int_J|a(s)|^2\dd s}.
\]
For $Y(t)\ge0$ and $p\ge1$, Minkowski's inequality gives
\begin{equation*}\tag{E}\label{eq:weighted}
 \left\|\int Y(t)\nu_{a,J}(\dd t)\right\|_{p\mid\F_B}
 \le\int \|Y(t)\|_{p\mid\F_B}\nu_{a,J}(\dd t).
\end{equation*}
The weights depend only on the primes already revealed. Here and in
Section~\ref{sec:wholeband}, zero energy gives a zero integral directly.

Take $a=a_B$, $Z=Z_B$ and
$D_k=\int |Z(t)|^{2(k-1)}\nu_{a,J}(\dd t)$, with $D_1=1$.
Independence on the prime band, $\sum_{B<p\le B^d}1/p=O_d(1)$ and
$I_0(v)\le e^{v^2/4}$ yield
$\|Z(t)\|_{s\mid\F_B}\le C_d\sqrt{s}$ uniformly for $s\ge2$ and
all $t$. For $k\ge2$,
\[
 \|D_k\|_{p\mid\F_B}
 \le\int\|Z(t)\|_{2p(k-1)\mid\F_B}^{2(k-1)}\nu_{a,J}(\dd t)
 \le(C_{k,d}p)^{k-1}.
\]
Taking $p=(Q+2)\log n$ and using Markov's inequality gives
$D_k\le C_{k,d,Q}(1+\log n)^{k-1}$ except with conditional probability
at most $n^{-Q-2}$. This good set is common to all times.

For two phase vectors $z,w$ in this set, use
\[
 |Z_z^k-Z_w^k|\le C_k |Z_z-Z_w|
 \bigl(|Z_z|^{k-1}+|Z_w|^{k-1}\bigr).
\]
By Cauchy--Schwarz and \eqref{eq:frame},
\[
 \begin{aligned}
 &|P_{k,u}(J;z)-P_{k,u}(J;w)|\\
 &\quad\ll_k \ell^{1/4}\|a_B\ind_J\|_2
 \bigl(\sqrt{D_k(z)}+\sqrt{D_k(w)}\bigr)\|Z_z-Z_w\|_{L^2([-H,H])}\\
 &\quad\ll_{k,d,h,Q}\sqrt{e(J)}(1+\log n)^{(k-1)/2}\|z-w\|_2,
 \end{aligned}
\]
since $\|Z_z-Z_w\|_{L^2([-H,H])}\ll L^{-1/2}\|z-w\|_2$.
Differences of $e^{-iv_0u}P_{k,u}$ between $u$ and $v$ gain the
factor $D(u,v)=\min(2,r|u-v|)$.

Extend real and imaginary parts from the good set by the McShane
extension theorem. Write $z_p=e^{2\pi i\Phi(g_p)}$ for independent
standard real normals $g_p$. This map has a dimension-free Lipschitz
constant. By the second moment comparison in Lemma~\ref{lem:mom},
the original variables and the phase-adjusted differences have
conditional second moments at most $C e(J)$ and $C e(J)D(u,v)^2$,
respectively. Each lies within a sufficiently large constant times
the corresponding root second moment bound with probability at least
$7/8$. Intersecting with the common good set leaves probability
greater than $1/2$, so the same size bound holds for medians of the
extensions.

Gaussian concentration now gives sub-Gaussian tails for each point
and difference. If $r=0$ the integral vanishes, and $W=0$ needs
only one point. Otherwise put $A=\log(2+Wr)+\log n+1$.
Begin with $O(1+Wr)$ points of spacing at most $1/r$ and bisect
successively. At level $j$ there are $O((1+Wr)2^j)$ edges, counting
the initial point estimates at level zero. Use tail exponent
$C_Q(A+j)$ for the real and imaginary parts on each edge. With $C_Q$
large enough, the union bound costs $O(n^{-Q})$. The factor $O(2^{-j})$ and
$\sum_{j\ge0}2^{-j}\sqrt{A+j}\ll\sqrt A$ give \eqref{eq:abnentropy},
counting failure of the common good set only once. The extensions
can be made separately for each fixed initial environment. The
original supremum is measurable by continuity and a countable dense set.
\end{proof}

\subsection{Removing the discarded polynomials}

\begin{thm}[Negligible discarded contribution]\label{thm:remove}
Fix an integer $k\ge1$, $d>1$ and $h>0$. Take $M>k/2+3$ and
$b_*$ sufficiently large. For deterministic time intervals $I$ of
length $W\le CL n^2$, along any prescribed sequence $\ell\asymp m$,
almost surely on $\EE$,
\begin{equation}\label{eq:remove}
 \frac1{\sqrt\ell}\sup_{u\in I}
 |P_{k,u}([-H,H])-P_{k,u}(J_B^{\mathrm s})|\longrightarrow0.
\end{equation}
The same holds with $J_B^{\mathrm s}$ further restricted to $|t|\le n^R$
for fixed $R\ge10$.
\end{thm}
\begin{proof}
We construct every random set using $\F_B$ under the original law
and restrict to $\EE$ only at the end.

\emph{One cluster and its complement.}
Fix $R\ge10$ and let
\[
 Y=([-H,H]\cap\{\tau>n\})\setminus J_B^{\mathrm s},
 \qquad \nu=\mu_B|_{J_3\cap[-n^R,n^R]}.
\]
We allow the optional frequency cutoff in $J_B^{\mathrm s}$.
Apply Lemma~\ref{lem:cluster} to $\nu$ with $r=r_3=e^{4D}/L$
and error $n^{-10}$. Let $C$ be the selected part of
$J_3\cap[-n^R,n^R]$ within radius $2r_3$ of the center and let
$F=Y\setminus C$. We claim that almost surely
\begin{equation}\label{eq:clusterlimits}
 n^{1/20}\mu_B(C)D/n\longrightarrow0,\qquad
 n^{1/140}\mu_B(F)\longrightarrow0 .
\end{equation}
Indeed, writing $e_2=\nu(\R\setminus C)$, \eqref{eq:late1},
\eqref{eq:late2} and the selection inequality give
\[
 \E[\mu_B(C)D/n]\ll n^{-2}D^{3/2}(1+\log n)^C,\qquad
 \E e_2^2\ll n^{-36/35}(1+\log n)^C+n^{-20}.
\]
After weighting the first expectation by $n^{1/20}$ and the second
by $n^{2/140}$ the exponents are $-21/20$ and $-71/70$.
Both are summable even with arbitrary fixed logarithmic factors.
The contributions of $J_1$ and $J_2$ obey \eqref{eq:earlybad}.
Finally, for $b_*>M+2$ the remaining losses satisfy
\begin{equation}\label{eq:terminal1}
 \begin{aligned}
 \E\mu_B(\{|t|>n^R\})&\ll n^{1/2-R},\\
 \E\mu_B(\{S_B=1,\ |a_B|>Ln^{-M}\})
   &\ll_K\sqrt n\,\exp(-c(\log n)^2).
 \end{aligned}
\end{equation}
The first follows from $\E m_B(t)=1$. For the second, the gap at
depth $n$ is at least $b_*\log n$, so the incomplete-layer estimate
at the end of the proof of Theorem~\ref{thm:mass} applies. This use
of the terminal bound is confined to the buffered paths. Summing
the weighted estimates proves \eqref{eq:clusterlimits}.

\emph{From mass to a maximum.}
Apply \eqref{eq:abnentropy} to $C$ with radius $2r_3$ and to $F$
with radius $H$. Since $W\le CL n^2$, the two logarithmic factors
inside the square roots are $O(D)$ and $O(n)$, respectively.
Integrate the conditional failure probabilities with $Q=3$ and use
Borel--Cantelli. After division by $\sqrt\ell$, the total is at most
\[
 O_{k,d,h}\left((1+\log n)^{(k-1)/2}
       \left(\sqrt{\mu_B(C)D/n}+\sqrt{\mu_B(F)}\right)\right)=o(1).
\]
On $\EE$ all the frequencies survive through $n$, so $C,F$ exhaust
the discarded set. This proves \eqref{eq:remove}. The strict powers
in \eqref{eq:clusterlimits} will also absorb the cost of shifting the
line in the proof of Theorem~\ref{thm:band}.
\end{proof}
\section{Phase-sensitive energy and variance profiles}\label{sec:energy}

The retained mass determines the total energy. To determine the variance
available from a given prime band at a given time we need its distribution
in the time variable. The relevant statistic is the complex autocorrelation
of the truncated Euler product at frequency shifts of order $1/L$.
With $a_B^s$ as in \eqref{eq:asafe}, put
\[
 g_B^s(u)=\frac1{2\pi}\int_\R a_B^s(t)e^{itu}\dd t,\qquad
 \lambda_B^s(\dd v)=\sqrt\ell\,|g_B^s(Lv)|^2\dd v.
\]
The measure on the left below is defined on the whole real line.
Frequency truncation can destroy the one-sided support of the original
Perron integral.

\begin{thm}[Pathwise Dickman energy]\label{thm:dickman}
Fix the amplitude parameter $M$ and take
$b_*\ge\max\{64,2M+8\}$ subject to the conditions of
Theorem~\ref{thm:mass}. Along any prescribed deterministic sequence
with $\ell\asymp m$, almost surely on $\EE$,
\begin{equation}\label{eq:dickman}
 \lambda_B^s\ \Longrightarrow\ \V\rho(v)\ind_{v\ge0}\dd v
\end{equation}
in the weak topology of finite measures. This also holds with the
additional restriction $|t|\le n^R$ for any fixed $R>3/2$.
\end{thm}

\begin{proof}
We first work without the additional restriction. Indeed,
\[
 \E\bigg[\sqrt\ell\int_{|t|>n^R}\omega(t)m_B(t)\dd t\bigg]
 \ll n^{1/2-R}.
\]
For $R>3/2$ the right side is summable. By Tonelli and Plancherel the
corresponding squared $L^2$ error, with the normalization of the theorem,
tends to zero almost surely. The total energies are bounded on $\EE$
by Theorem~\ref{thm:mass} and Mertens' formula, so Cauchy--Schwarz
also gives convergence of the difference in total variation.

\emph{A prefix with additional clearance.}
Set $R_*=\lceil40\log n\rceil$, $r=n-R_*$, $P=y_r$ and
$C_T=C(B)/C(P)$. Put
\[
 S'_P(t)=\ind_{\tau(t)>r}\prod_{j=l_0}^r\ind_{z_j(t)\ge2b_*\log j},
 \qquad b_P(t)=a_P(t)S'_P(t),\qquad
 R(t)=\frac{F_B(1/2+it)}{F_P(1/2+it)}.
\]
Here $S'_P$ imposes neither a frequency cutoff nor a terminal amplitude
bound. Since $l_0\asymp r^{1/3}$ and $r/\ell\to1$,
Theorem~\ref{thm:mass} gives
$\sqrt\ell\int\omega m_P S'_P\to\V$ almost surely on $\EE$.
Equivalently one can bound $l_0$ between two fixed multiples of
$r^{1/3}$ and use the theorem at both extremes.

Fix $\xi\in\R$, write $h_\xi=\xi/L$ and define
\[
 Y_t=R(t)\overline{R(t+h_\xi)}/C_T,\qquad
 J_B(\xi)=\sqrt\ell\int\omega(t)m_P(t)S'_P(t)Y_t\dd t.
\]
Orthogonality in the geometric series gives
\begin{equation}\label{eq:phi}
 \E Y_t=\phi_{P,B}(\xi)
 =\prod_{P<p\le B}\frac{1-1/p}{1-e^{i\xi\log p/L}/p}
 \longrightarrow
 \phi(\xi):=\exp\bigg(\int_0^1\frac{e^{i\xi v}-1}{v}\dd v\bigg).
\end{equation}
For the limit, take logarithms and use the prime number theorem,
$\log P/L\to0$ and $\sum_{p>P}p^{-2}=o(1)$. Independence gives
$\E_P J_B(\xi)=\phi_{P,B}(\xi)\sqrt\ell\int\omega m_P S'_P$.

\emph{Concentration of the complex integral.}
Restrict both integration variables to $[-n^R,n^R]$, say with $R=10$.
The $L^1$ costs for the integral and its conditional mean are
$O(n^{1/2-R})$ since $\E|Y_t|\le1$. When $|t-s|>e^{-n+2R_*}$ the
coefficient of $p^{-1}$ in the expectation of the four unnormalized
Euler factors from $R(t)\overline{R(t+h_\xi)R(s)}R(s+h_\xi)$ is
\[
 e^{ih_\xi\log p}+e^{-ih_\xi\log p}
 +e^{i(s-t)\log p}+e^{i(t-s)\log p}.
\]
Only the first two terms occur in the product of the two expectations.
Thus
\[
 \E(Y_t\overline{Y_s})=|\phi_{P,B}(\xi)|^2
 \exp\bigg(2\sum_{P<p\le B}\frac{\cos((s-t)\log p)}p
       +O\bigg(\sum_{p>P}p^{-2}\bigg)\bigg).
\]
The oscillatory integral from the prime number theorem is
$O(1/(|t-s|\log P))=O(e^{-R_*})$ by integration by parts. The
remainder is smaller throughout this polynomial frequency range.
The centered covariance is therefore $O(e^{-R_*})$.

Write $W(t)=\omega(t)m_P(t)S'_P(t)$. Applying the argument of
\eqref{eq:prefixweight} with $q=r$ and $l=n-2R_*$ gives
\[
 \E\iint_{\substack{|t|,|s|\le n^R\\|t-s|>e^{-n+2R_*}}}
 W(t)W(s)\dd t\dd s\ll n^2.
\]
For this estimate the branching depth need only satisfy
$k\le n-2R_*+O(1)<r$. The volume of its distance shell cancels
$e^k$ in the prefix bound, leaving a summable $k^{-5/4}$ times
logarithmic factors. The larger separation in depth used to compare
conditional survival events in Lemma~\ref{lem:center} is unnecessary
here. The contribution to the mean squared error from these pairs
is $O(n^3e^{-R_*})=O(n^{-37})$.

For the remaining pairs, Cauchy--Schwarz gives
\[
 \E|Y_t|^2\le \E|R(t)|^4/C_T^2
 =\prod_{P<p\le B}\frac{1+1/p}{1-1/p}\ll e^{2R_*}.
\]
The stronger prefix condition
implies $W(t)\le C_K e^r r^{-4b_*}$, while $\E\int W\le1$. The
neighborhood of each $t$ has length $O(e^{-n+2R_*})$, so this
contribution is
\[
 O(n e^{3R_*}n^{-4b_*})=O(n^{121-4b_*}).
\]
This is summable for $b_*>30.5$. Including the $L^1$ errors gives
\begin{equation}\label{eq:Jlimit}
 J_B(\xi)-\E_P J_B(\xi)\to0\quad\as,\qquad
 J_B(\xi)\to\V\phi(\xi)\quad\text{almost surely on }\EE.
\end{equation}

\emph{Changing the truncation.}
Let $\widetilde a_B=b_P R=a_B S'_P$. When $S'_P=1$, failure of a
retention condition at some $r<j\le n$ requires
\[
 X_j-X_r>2b_*\log r-b_*\log j\ge(b_*/2)\log n.
\]
Failure of the amplitude bound requires an increment at least as
large, counting the final incomplete layer. Indeed
$e^{a_K(t)}/|1/2+it|\ll_K1$ and $b_*\ge2M+8$.
Under $\Q_t$ the tail is independent of the prefix, and the range of
one prime log-modulus has length
$\log((1+p^{-1/2})/(1-p^{-1/2}))=(2+o(1))p^{-1/2}$.
A Hoeffding variance proxy for any of these increments is at most
$2(R_*+2)$. The conditional failure probability is at most
\[
 C\log n\exp\bigg(-\frac{b_*^2(\log n)^2}{16(R_*+2)}\bigg)
 \le C\log n\,n^{-b_*^2/672}
\]
by a union bound. Even after multiplication by $\sqrt\ell$, the bound
is summable for $b_*\ge64$. The frequency tail has summable expected
mass as well.

This controls the mass retained by $S'_P$ but discarded at $B$.
For the reverse difference use the fact that $J_B(0)$ and the final
retained mass both tend to $\V$. Indeed, the difference of the two
one-sided losses equals the difference of the total masses. This
argument requires no nesting of the two random sets and gives
\begin{equation}\label{eq:maskl2}
 \frac{\sqrt\ell}{2\pi C(B)}\int|\widetilde a_B-a_B^s|^2\dd t
 \longrightarrow0\quad\text{almost surely on }\EE.
\end{equation}

\emph{Stability of the prefix under a shift.}
Denote by $F'_P(t)$ the derivative of $t\mapsto F_P(1/2+it)$.
Expanding and using orthogonality gives
\[
 \E|F'_P(t)|^2=C(P)\bigg[
 \bigg(\sum_{p\le P}\frac{\log p}{p-1}\bigg)^2+
 \sum_{p\le P}\frac{p(\log p)^2}{(p-1)^2}\bigg]
 \ll C(P)(\log P)^2.
\]
Consequently $\E\int|a'_P|^2\ll C(P)(\log P)^2$ and
$\E\int|a_P(t+h_\xi)-a_P(t)|^2\dd t\ll_\xi C(P)e^{-2R_*}$.
Under $\Q_t$ the derivative of $X_j$ has mean and standard deviation
$O(e^j)$ uniformly in the required neighborhood, by the estimates
in Lemma~\ref{lem:ballot}. Thus
\[
 \E_{\Q_t}\max_{j\le r}|X_j(t+h_\xi)-X_j(t)|
 \ll |h_\xi|\sum_{j\le r}e^j\ll_\xi e^{-R_*}.
\]
The barrier moves by at most $|h_\xi|/3$ since
$a_K(t)=K+\log(3+|t|)$. For $\eta=e^{-R_*/2}$ this is $o(\eta)$.
With probability at least $1-O_\xi(e^{-R_*/2})$ all the random
displacements are at most $\eta$ by Markov's inequality. A change of
$S'_P$ then requires a position within $O(\eta)$ of a threshold.

Under $\Q_t$, condition on all primes except $2$. The phase
$\theta=\arg f(2)-t\log 2$ keeps its bounded Poisson kernel density.
Writing $r_2=2^{-1/2}$ and
$H_2(x)=-\tfrac12\log(1-2r_2x+r_2^2)$, we have
$H_2'(x)\ge r_2/(1+r_2)^2$ on $[-1,1]$. The arcsine law gives
\[
 \sup_{|I|\le C\eta}
 \Q_t\{H_2(\cos\theta)\in I\mid(f(p))_{p\ne2}\}
 \le C'\sqrt\eta .
\]
The remaining primes determine only the location of the interval.
No further survival condition is imposed. Taking the union over
$O(n)$ thresholds bounds the probability of a change by
$O_\xi(e^{-R_*/2}+n e^{-R_*/4})$.

To pass to weighted differences, use the decomposition
\[
 \begin{aligned}
 b_P(t+h_\xi)-b_P(t)
 &=[a_P(t+h_\xi)-a_P(t)]S'_P(t+h_\xi)\\
 &\quad+a_P(t)[S'_P(t+h_\xi)-S'_P(t)] .
 \end{aligned}
\]
For the event $D_t=\{S'_P(t+h_\xi)\ne S'_P(t)\}$, the expectation of
the squared modulus of the second term is
$C(P)\Q_t(D_t)/(1/4+t^2)$. Thus only the tilt at $t$ is needed, and
\begin{equation}\label{eq:maskshift}
 \frac{\sqrt\ell}{C(P)}\E\int|b_P(t+h_\xi)-b_P(t)|^2\dd t
 \ll_\xi\sqrt n(e^{-2R_*}+e^{-R_*/2}+n e^{-R_*/4}).
\end{equation}
The right side is $O(n^{-17/2})$. Independence and
$\E|R(t+h_\xi)|^2=C_T$ preserve the bound when we insert
$|R(t+h_\xi)|^2$ in the integral and replace $C(P)$ by $C(B)$.
By Cauchy--Schwarz the difference between $J_B(\xi)$ and the
normalized autocorrelation of $\widetilde a_B$ is bounded by
\[
 J_B(0)^{1/2}
 \bigg(\frac{\sqrt\ell}{2\pi C(B)}
 \int|b_P(t+h_\xi)-b_P(t)|^2|R(t+h_\xi)|^2\dd t\bigg)^{1/2}.
\]
The first factor is bounded almost surely on $\EE$, and the square
of the second has summable expectation. By \eqref{eq:maskl2},
translation invariance of the $L^2$ norm and Cauchy--Schwarz we may
now replace $\widetilde a_B$ by $a_B^s$. We have proved
\begin{equation}\label{eq:correl}
 \frac{\sqrt\ell}{2\pi C(B)}\int a_B^s(t)\overline{a_B^s(t+\xi/L)}\dd t
 \longrightarrow\V\phi(\xi)\quad\text{almost surely on }\EE.
\end{equation}
In particular, the shift estimate was required only for the prefix.

\emph{Identification and tightness.}
For measures we use the characteristic function convention $e^{i\xi v}$. Plancherel gives
$\widehat\lambda_B^s(\xi)$ as the left side of \eqref{eq:correl}
multiplied by $C(B)/L\to e^{\gamma_E}$. Write
$\mathscr D(s)=\int_0^\infty e^{-sv}\rho(v)\dd v$ for $s>0$.
The delay equation for $\rho$ gives
$s\mathscr D'(s)=(e^{-s}-1)\mathscr D(s)$ by integration by parts.
Since $\mathscr D(s)\sim1/s$ as $s\to\infty$, the identity
$\int_0^s(1-e^{-u})\dd u/u=\log s+\gamma_E+o(1)$ gives
\[
 \mathscr D(s)=e^{\gamma_E}
 \exp\bigg(\int_0^1(e^{-su}-1)\frac{\dd u}{u}\bigg).
\]
Letting $s\downarrow0$ yields $\int_0^\infty\rho=e^{\gamma_E}$ by
monotone convergence. Both sides are holomorphic on $\Rea s>0$.
By analytic continuation and then dominated convergence at
$s=\varepsilon-i\xi$, $\varepsilon\downarrow0$, the Fourier
transform of $\rho(v)\dd v$ is $e^{\gamma_E}\phi(\xi)$.

By joint measurability and Fubini we can work on an event of full
probability relative to $\EE$ where \eqref{eq:correl} holds for
Lebesgue-almost every $\xi$ and also at $\xi=0$. For $T>0$,
\[
 \lambda_B^s(|v|>2/T)\le2\bigg(\lambda_B^s(\R)-
 \frac1{2T}\int_{-T}^T\widehat\lambda_B^s(\xi)\dd\xi\bigg),
\]
as follows by integrating $1-\sin(Tv)/(Tv)$. Dominated convergence
followed by $T\downarrow0$ proves tightness. Every subsequential weak
limit has the target Fourier transform almost everywhere, hence
everywhere by continuity. This proves \eqref{eq:dickman}.
\end{proof}

\begin{cor}[Uniform variance profiles]\label{cor:variance}
Use $w_t$ from Lemma~\ref{lem:frame} at $\sigma=1/2$, and put
\[
 \begin{aligned}
 A^s_{k,x}&=\frac{\ell^{1/4}}{2\pi k!}
 \int a_B^s(t)e^{it\log x}w_t^{\otimes k}\dd t,\\
 \Lambda_k(t;d)&=\frac1{k!}\int_{[1,d]^k}
 \rho(t-u_1-\cdots-u_k)\prod_{i=1}^k\frac{\dd u_i}{u_i}.
 \end{aligned}
\]
Under the hypotheses of Theorem~\ref{thm:dickman}, for fixed $k\ge1$
and $d>1$, almost surely on $\EE$,
\begin{equation}\label{eq:variance}
 \sup_{x>0}\big|k!\|A^s_{k,x}\|^2-\Lambda_k(\log x/L;d)\V\big|
 \longrightarrow0.
\end{equation}
For $k=1$ the tensor expression is the conditional complex variance
of the Steinhaus linear form. For general $k$ it is the second
absolute moment of the corresponding analytic polynomial in independent
standard circular complex Gaussians. Moreover,
\begin{equation}\label{eq:convolution}
 \rho(t/d)=\rho(t)+\sum_{k\ge1}\Lambda_k(t;d).
\end{equation}
\end{cor}

\begin{proof}
Let $\pi_B=\sum_{B<p\le B^d}p^{-1}\delta_{\log p}$ and
$\nu_B(\dd u)=\kappa\ind_{[L,dL]}(u)\dd u/u$, where
$\kappa=\pi_B(\R)/\log d\to1$. The prime number theorem bounds
the uniform difference $\Delta_B$ of their cumulative masses by
$O_A(L^{-A})$ for every fixed $A$. Divide $[L,dL]$ in increasing prime
order into adjacent intervals $I_p$ of $\nu_B$-mass $1/p$.
The density is at least $c_d/L$, so
$\sup_{u\in I_p}|u-\log p|\le C_d L(\Delta_B+1/p)$.
The isometry $e_p\mapsto\sqrt p\,\ind_{I_p}$ from the prime coordinate
space to $L^2(\nu_B)$ sends $w_t$ to the function equal to
$e^{-it\log p}$ on $I_p$. Its distance from $e^{-itu}$ decays faster
than any power of $L^{-1}$ uniformly in $|t|\le H=L^h$. The same
holds for each fixed tensor power. The bounds
$\int|a_B^s|^2=O_f(L/\sqrt\ell)$ and
$\|a_B^s\|_1\le(2H)^{1/2}\|a_B^s\|_2$ give an $o(1)$ error in the
embedded tensor norm uniformly in $x$.

Put $g_{k,d}=(\ind_{[1,d]}(u)/u)^{*k}$. In the continuous model the
variable \(w=\sum_{i=1}^k u_i/L\) has integration weight
\(\kappa^k g_{k,d}(w)\dd w\) under \(\nu_B^{\otimes k}\).
In the squared norm the remaining factor is
\(\sqrt\ell\,|g_B^s(\log x-Lw)|^2\). Set \(v=\log x/L-w\), so
\(|\dd w|=|\dd v|\) and the normalized energy is already
\(\lambda_B^s(\dd v)\). This gives
\[
 k!\|A^s_{k,x}\|^2=
 \frac{\kappa^k}{k!}\int g_{k,d}(\log x/L-v)\lambda_B^s(\dd v)+o(1).
\]
Indeed the continuous norms are uniformly bounded by boundedness of
the kernel and of the total masses, which justifies squaring after
the approximation. For $k\ge2$ the kernel is continuous and compactly
supported. Weak convergence gives convergence uniformly over all
translations by uniform continuity on bounded sets and tightness for
distant translates. For $k=1$ let
$\lambda(\dd v)=\V\rho(v)\ind_{v\ge0}\dd v$. Integration by parts gives
\[
 \begin{aligned}
 \sup_t\bigg|\int g_{1,d}(t-v)(\lambda_B^s-\lambda)(\dd v)\bigg|
 &\le\operatorname{TV}(g_{1,d})
 \sup_y|\lambda_B^s((-\infty,y])-\lambda((-\infty,y])|\\
 &\longrightarrow0.
 \end{aligned}
\]
Here $\operatorname{TV}$ denotes total variation of a function.
The distribution functions converge uniformly because the limit has
no atoms and the total masses converge. This proves \eqref{eq:variance}.
The factor $k!$ for the Gaussian polynomial follows by pairing its
$k$ coordinates with the $k$ conjugates, using tensor symmetry.

Finally,
$d\,\mathscr D(ds)/\mathscr D(s)=\exp(\int_1^d e^{-su}\dd u/u)$.
Expanding the exponential and inverting Laplace transforms gives
\eqref{eq:convolution} for $t>0$ by continuity. At $t\le0$ it follows
directly from the definition.
\end{proof}

\section{A sparse covariance graph}\label{sec:graph}

For the lower bound we need many points whose linear forms have
small conditional covariances. Following the covariance graph approach
of Harper~\cite{HarperAS}, fix $0<a'<b'$ and form the grid
\[
 \mathcal X_B=\{B^{a'}e^{2\pi r}:r\in\mathbb Z\}\cap[B^{a'},B^{b'}].
\]
For the retained set $J_B^{\mathrm s}$ in \eqref{eq:asafe}, possibly
with the extra frequency restriction, write
\[
 S_x=P_{1,\log x}(J_B^{\mathrm s}),\qquad
 C_{xz}^s=\E_B[S_x\overline{S_z}].
\]
Join distinct points whose absolute covariance is at least $n^{-1/10}$.
The following estimate controls the largest degree, even if we count
diagonal entries. Its summability will let us use a new graph in
every block.

\begin{thm}[Sparsity of the covariance graph]\label{thm:graph}
Fix $K\ge0$, $d>1$, $h>0$ and $R\ge10$. For each $\eps>0$
and sufficiently large fixed $M,b_*$ chosen in this order,
\begin{equation}\label{eq:graph}
 \Pp\bigg(\max_{x\in\mathcal X_B}\#
 \{z\in\mathcal X_B:|C_{xz}^s|\ge n^{-1/10}\}>L^\eps\bigg)
 \ll n^{-5/2}.
\end{equation}
The estimate holds with the cutoff $H=L^h$ alone and with the
additional cutoff $n^R$. The threshold can be multiplied by any
fixed positive constant. In particular, along a prescribed sequence
$\ell\asymp m$ the degree bound holds eventually almost surely under
the original law.
\end{thm}

\begin{proof}
First include the cutoff $n^R$. Denote the full retention indicator
in this case by $I(t)$ and abbreviate $F_B(1/2+it)$ by $F_B[t]$,
with the same convention for other prime cutoffs. Orthogonality gives
\[
 C_{xz}^s=\frac{\sqrt\ell}{4\pi^2}
 \iint I(v)I(t)a_B(v)\overline{a_B(t)}
 x^{iv}z^{-it}P_B(v-t)\dd v\dd t,\qquad
 P_B(u)=\sum_{B<p\le B^d}p^{-1-iu}.
\]
By the prime number theorem,
$|P_B(u)|\ll\min(1,(L|u|)^{-1})$ for $|u|\le2H$.

\emph{Removing distant pairs.}
Let $w_0=n^{100}/L$. For $u=v-t$ with $0<|u|\le1$,
\[
 \E|F_B[v]F_B[t]|\ll\sqrt L\min(L,1/|u|)^{1/2}.
\]
Indeed the logarithm of this expectation equals
$\tfrac12\sum_{p\le B}(1+\cos(u\log p))/p+O(1)$ by expansion
prime by prime. The cosine sum is at most
$\log\min(L,1/|u|)+O(1)$ by the prime number theorem.
For $1\le|u|\le2n^R$ use Mertens' formula up to
$\log p=(1+\log n)^4$ and partial summation above that point.
The expectation is then $\ll\sqrt L(1+\log n)^C$.

Take absolute values in the double integral over $|u|>w_0$, omitting
the prefactor, and call the result $D_B$. It bounds this part
simultaneously for every $x,z$. The $L^2$ norm of the denominator
weight $|1/2+it|^{-1}$ is finite. Hence
\[
 \E D_B\ll L^{-1/2}\int_{w_0}^1 u^{-3/2}\dd u+L^{-1/2}n^C
 \ll n^{-50}+L^{-1/2}n^C.
\]
Let $J_{xz}$ be the integral on $|v-t|\le w_0$, again without the
prefactor. We bound $\E\max_x\sum_z|J_{xz}|^{2\nu}$.
Here the moment order $2\nu$ grows with $n$, whereas the chaos degree
$k$ in each application of Lemma~\ref{lem:mom} is fixed before
the scale tends to infinity.

\emph{Multipoint moments with growing order.}
Let $N=2\nu$, $1\le\nu\le n$ an integer, and set
$g(t)=I(t)|F_B[t]|^2$. Sort $N$ frequencies in an interval of length
at most $3$ as $u_1\le\cdots\le u_N$. For $j<N$ put
\[
 d_j=u_{j+1}-u_j,\qquad h_j=\max(0,\lfloor\log(Ld_j)\rfloor),
 \qquad \widetilde h_j=\min(h_j,\lfloor\ell-2\log n\rfloor)
\]
with $h_j=0$ when $d_j=0$. Take $q_j=B$ if $h_j=0$ and
$q_j=y_{\lfloor\ell-\widetilde h_j\rfloor}$ otherwise.
Thus $\log q_j\asymp Le^{-\widetilde h_j}$ and
$\log q_j\ge n^2/e$ for large $n$.

For fixed $0<\beta<1$ and $M_1>0$, on $I(u_j)=1$ we have
\[
 |F_{q_j}[u_j]|\le C(\log q_j)\alpha_j,\qquad
 \alpha_j=
 \begin{cases}
 n^{-M_1},& h_j\le(1-\beta)\ell,\\
 n^{C_0},& h_j>(1-\beta)\ell.
 \end{cases}
\]
Indeed in the first case with $h_j>0$ the depth is at least
$\beta\ell-O(1)>l_0$. The barrier margin supplies the factor
$(\beta\ell-O(1))^{-b_*}$, which absorbs the cost of $|u_j|\le n^R$
once $b_*>M_1+R+2$.
For $h_j=0$ take $M>M_1+R+2$ in the amplitude bound. In the second
case survival to the prescribed depth suffices, with $C_0$ depending
only on $R,K$.

Set $A_j=C(\log q_j)\alpha_j$ and $R_j=F_B[u_j]/F_{q_j}[u_j]$.
Pointwise,
\[
 \prod_{i=1}^N g(u_i)
 \le\bigg(\prod_{j<N}A_j^2\bigg)
 |F_B[u_N]|^2\prod_{j<N}|R_j|^2 .
\]
If any indicator vanishes the left side is zero, and otherwise all
the prefix bounds apply. The right side contains no indicators.
We may therefore use prime independence under the original law to
prove
\begin{equation}\label{eq:multipoint}
 \E\prod_{i=1}^{N}g(u_i)
 \le (C \nu^{C_1})^N L^N
 \prod_{j<N}(L e^{-\widetilde h_j}\alpha_j^2).
\end{equation}

To track the dependence on $N$, let $S_p$ contain index $N$ and
all $j<N$ with $p>q_j$. When at least two indices occur,
$p>q_{\min}:=\min_{j<N}q_j\ge\exp(n^2/e)$, so
$N/\sqrt p=o(1)$ uniformly. Integration over the circle cancels
the linear terms, and Taylor expansion gives
\[
 \log\E\prod_{i\in S_p}|1-f(p)p^{-1/2-iu_i}|^{-2}
 =\frac{|S_p|+2\sum_{i<j\in S_p}\cos((u_j-u_i)\log p)}p
 +O(N^3p^{-3/2}).
\]
The logarithmic correction $O(N^4p^{-2})$ fits in this error, and
$N^3\sum_{p>q_{\min}}p^{-3/2}\ll n^3e^{-n^2/(2e)}=o(1)$.
For smaller primes keep the exact single second moment. The product
from the diagonal terms is at most
$C^N L\prod_{j<N}e^{\widetilde h_j}$.

For a pair $i<j<N$ that occurs in some $S_p$, integration by parts
bounds the main integral of its cosine sum by
\[
 C\frac{\min(e^{h_i},e^{h_j})}{L(u_j-u_i)} .
\]
The lower endpoint has logarithm at least $n^2/e$ and the frequency
difference is at most $3$, so the prime number theorem costs
$O(n^C e^{-cn})$ per pair, still $o(1)$ in total.
Put $a_i=e^{h_i}$ when $h_i\ge1$ and $a_i=0$ otherwise. For fixed
$i$ with $a_i>0$ let $b_j=\min(a_i,a_j)$. The gaps give
$L(u_j-u_i)\ge a_i+\sum_{i<l<j}b_l$. As
$b_j/(a_i+\sum_{i<l<j}b_l)\le1$, the inequality
$x\le2\log(1+x)$ on $[0,1]$ gives
\[
 \sum_{j=i+1}^{N-1}\frac{\min(a_i,a_j)}{L(u_j-u_i)}
 \le2\log\frac{a_i+\sum_{j=i+1}^{N-1}b_j}{a_i}
 \le2\log N.
\]
Each pair involving the final index costs $O(1)$ since
$e^{\widetilde h_i}/(L(u_N-u_i))\le e^{\widetilde h_i}/(Ld_i)\le1$
for $a_i>0$. Thus the cross terms total $O(N\log N)$ in the
logarithm. Restoring the squared prefix bounds proves
\eqref{eq:multipoint}. The exponent $C_1$ is independent of
$M_1,\beta,b_*$. The base $C$ may depend on these fixed parameters,
in particular through $\beta^{-b_*}$.

\emph{Integrating the Dirichlet kernel.}
Let $D_L(u)=\min(L,\|u\|_{\R/\mathbb Z}^{-1})$. Its integral over
any translate of an interval of length at most $3$ is $O(\ell)$.
For such an interval $I_0$, signs $\sigma_i\in\{-1,1\}$ and
$c\in\R$, put
\[
 \mathcal T=\int_{I_0^N}D_L\big(c+\textstyle\sum_i\sigma_i t_i\big)
 \E\prod_{i=1}^N g(t_i)\dd\bm t .
\]
Fix an ordering and gap classes $h_j$. With $D_j=e^{h_j+1}/L$
the volume is at most $3\prod_{j<N}D_j$. First replace the expectation
by the deterministic bound \eqref{eq:multipoint} on this class.
Only then enlarge the domain of integration of the kernel.

Call a gap large if $h_j>(1-\beta)\ell$, so $D_j\ge L^{-\beta}$.
If some coordinate has only large incident gaps, take the first
such coordinate. Drop its one or two incident constraints. The
remaining variables form at most two chains with initial coordinates
of joint volume at most $9$. Integration of the chosen coordinate in
the kernel costs $O(\ell)$ since its coefficient is $\pm1$. Relative
to the volume bound this costs at most $C\ell/D_j$ or
$C\ell/(D_{j-1}D_j)$, both $O(\ell L^{2\beta})$.
If no such coordinate exists, at least $N/2$ gaps are small. Use
$D_L\le L$ and $\prod\alpha_j^2\le n^{(-M_1+C_0)N}$.
In both cases the volume factors cancel the corresponding factors
in \eqref{eq:multipoint} up to
$e^{h_j-\widetilde h_j}\ll n^2$ per gap. Summing at most
$(Cn)^N$ classes and $N!$ orderings gives, uniformly in $c$,
\begin{equation}\label{eq:dirichlet}
 \mathcal T\le L^N(C\nu^{C_2})^N
 \big[\ell L^{2\beta}n^{C_3N}+L n^{(-M_1+C_3)N}\big],
\end{equation}
with $C_2,C_3$ independent of $M_1,\beta,b_*$.

\emph{A single bound for every row.}
Split $J_{xz}$ according to $t\in[j,j+1)$ into $J_{xz}^{(j)}$.
Then $v\in[j-1,j+2]$ for large $n$. Write
$w_j=(1+j^2)^{-1}$, $H_{xz}^{(j)}=J_{xz}^{(j)}/w_j$ and
$W=\sum_jw_j$. The product of reciprocal denominators is at most
$Cw_j$. Weighted H\"older gives
\[
 |J_{xz}|^N\le W^{N-1}\sum_j w_j |H_{xz}^{(j)}|^N.
\]
The partition costs only $C^N$ regardless of the number of intervals.

Expand $|H_{xz}^{(j)}|^{2\nu}$ and sum over $z=B^{a'}e^{2\pi r}$
before taking absolute values. For the $\nu$ positive and $\nu$
negative signs from the expansion, the geometric sum satisfies
\[
 \bigg|\sum_{z\in\mathcal X_B}z^{-i\sum_l\sigma_l t_l}\bigg|
 \le C D_L\big(\textstyle\sum_l\sigma_l t_l\big).
\]
Taking absolute values now removes the $x$-phase. To make the order
of operations explicit, let $\mathcal D_j$ consist of
$t\in[j,j+1)$ and $|v-t|\le w_0$. Put
\[
 \mathcal B_j=C^N\int_{\mathcal D_j^N}
 D_L\big(\textstyle\sum_i\sigma_i t_i\big)
 \prod_{i=1}^N I(v_i)I(t_i)|F_B[v_i]F_B[t_i]P_B(v_i-t_i)|
 \dd\bm v\dd\bm t .
\]
Thus $\sum_z |H_{xz}^{(j)}|^N\le\mathcal B_j$ for every $x$, with the
same right side before expectation. In particular
$\max_x\sum_z|J_{xz}|^N\le W^{N-1}\sum_j w_j\mathcal B_j$.
With $w_i'=v_i-t_i$, $|w_i'|\le w_0$, use
\[
 \prod_i I(v_i)I(t_i)|F_B[v_i]F_B[t_i]|
 \le\tfrac12\bigg(\prod_i g(v_i)+\prod_i g(t_i)\bigg).
\]
For the $t_i$ apply \eqref{eq:dirichlet} directly. In the other term
change variables to $v_i$, shifting the kernel by
$c=-\sum_i\sigma_i w_i'$. Each integration in $w_i'$ gives
$\int_{-w_0}^{w_0}|P_B(u)|\dd u\ll(\log n)/L$, cancelling $L^N$.
Summing the weights and absorbing fixed logarithmic losses, we obtain
\begin{equation}\label{eq:graphmoment}
 \E\max_x\sum_z|J_{xz}|^{2\nu}
 \le(C_{\beta,M_1,b_*}\nu^{A_1}n^{A_2})^{2\nu}
 \left[\ell L^{2\beta}+L n^{-2\nu M_1}\right].
\end{equation}
The exponents $A_1,A_2$ are independent of $\beta,M_1,b_*$.
Dependence on the other fixed parameters is suppressed in the base.

\emph{Choosing the order and removing the cutoff.}
Count entries above $n^{-1}$ in absolute value. For some exponent
$A$ independent of $M_1,\beta,b_*$ (take $A=1+A_1+A_2$),
\[
 n^{2\nu}\E\max_x\sum_z|J_{xz}|^{2\nu}
 \le(Cn^A)^{2\nu}\left[\ell L^{2\beta}+L n^{-2\nu M_1}\right].
\]
Take $\nu=\lfloor\kappa\ell/\log n\rfloor$. The two exponents of $L$
on the right are
$2\beta+2\kappa A+o(1)$ and $1+2\kappa(A-M_1)+o(1)$.
Choose $2\beta<\eps/4$, then $2\kappa A<\eps/4$, then
$M_1>A+1/\kappa$. Finally fix $M,b_*$ to meet the prefix bounds and
Theorem~\ref{thm:dickman}. Now $C^{2\nu}=L^{o(1)}$ for every such
fixed base. By Markov's inequality the probability of a count
exceeding $L^\eps$ is at most $L^{-\eps/2+o(1)}$.
The unnormalized threshold corresponding to $n^{-1/10}$ is of order
$n^{-3/5}$, larger than $n^{-1}$. For each fixed $c_0>0$,
\[
 \Pp(\sqrt{\ell}D_B>c_0 n^{-1/10})
 \ll_{c_0} n^{3/5}(n^{-50}+L^{-1/2}n^C).
\]
Together these estimates give $o(n^{-5/2})$, proving
\eqref{eq:graph} with the extra cutoff for any fixed multiple of
the threshold.

Let $a_{\rm full}$ be the retained amplitude with cutoff $H$ alone,
$a_{\rm cut}=a_{\rm full}\ind_{|t|\le n^R}$ and
$a_{\rm tail}=a_{\rm full}-a_{\rm cut}$. Write
$E(a)=\sqrt\ell L^{-1}\int|a|^2$.
By the adjoint of \eqref{eq:frame}, the linear coefficient vector
satisfies $\sup_x\|c_x(a)\|_2^2\le CE(a)$. Covariances are inner
products of these vectors, so
\[
 \sup_{x,z}|C_{\rm full}(x,z)-C_{\rm cut}(x,z)|
 \le C\sqrt{E(a_{\rm full})E(a_{\rm tail})}+CE(a_{\rm tail}).
\]
Unconditional second moments give
$\E E(a_{\rm full})\ll\sqrt n$ and $\E E(a_{\rm tail})\ll n^{1/2-R}$.
Except on an event of probability
$O(n^{-5/2}+n^{9/2-R})=O(n^{-5/2})$, both
$E(a_{\rm full})\le n^3$ and $E(a_{\rm tail})\le n^{-4}$ hold.
The difference is then $O(n^{-1/2}+n^{-4})=o(n^{-1/10})$ for all
endpoints. Halving the threshold in the truncated graph covers every
edge of the full graph. This proves \eqref{eq:graph}.
\end{proof}

\section{High values in every sufficiently large block}\label{sec:lower}

We successively expose thin prime bands. In each band many points
gain a prescribed amount in the direction of their current partial sum.
To keep the next set of candidates measurable we select it using the
actual partial sums. All thresholds in this construction use a mass
known before the first band is exposed.

Allow the base to be $A=A_m^\lambda$ with fixed $\lambda>0$. Set
$L_A=\log A$ and $\ell_A=\log L_A=m+\log\lambda$.
For a band $(B,B^d]$, where $B=A^{\lambda_0}$ with $\lambda_0>0$ and $d>1$
fixed, we have $L=\lambda_0 L_A$ and $\ell=\ell_A+\log\lambda_0$.
We use grids with logarithmic spacing $2\pi$ as in
Theorem~\ref{thm:graph}. In this section $S_x$ may include the
normalizing factor $(\ell_A/\ell)^{1/4}$. It tends to one, so the
graph theorem still applies by a fixed reduction of the threshold.
We always form the graph with the same normalization as $S_x$.

\subsection{Counting linear gains conditionally}

\begin{lem}[A conditional count in prescribed directions]\label{lem:count}
Fix $v,c_0>0$, an integer $j\ge2$, $b_0\ge0$ and
$b_0^2/v<r<s\le1$. Take $0<\eta<s-r$ and $0<\eps<\eta/4$.
Let the candidate set $\mathcal H\subset\mathcal X_B$, the unit
complex numbers $(\tau_x)$ and the positive random variable $U$ be
$\F_B$-measurable. Let $G$ be the event that the maximum degree on
the entire grid is at most $L^\eps$ and
\[
 1/j\le U\le j,\qquad |\mathcal H|\ge c_0 L_A^s,\qquad
 \E_B|S_x|^2\ge vU\quad(x\in\mathcal H).
\]
Write $N$ for the number of $x\in\mathcal H$ satisfying
$\Rea(\tau_x S_x)>b_0\sqrt{U\ell_A}$.
There are constants $c_1,c_2>0$ such that for all sufficiently large
$m$, uniformly in the measurable choices,
\[
 \ind_G\Pp_B\{N<c_1|\mathcal H|L_A^{-r-\eps}\}
 \le C_j e^{-c_2\ell_A}\qquad\as
\]
On $G$ the counting threshold eventually exceeds $L_A^{s-r-\eta}$.
\end{lem}

\begin{proof}
Fix a realization of the exposed primes satisfying $G$.
Following a deterministic ordering of the grid, greedily select an
independent set in the covariance graph restricted to $\mathcal H$.
Its size is at least $|\mathcal H|/(1+L^\eps)$.
Form groups of size $\lfloor L_A^r\rfloor$, discarding the remainder.
The number $g$ of complete groups satisfies
$g\ge c|\mathcal H|L_A^{-r-\eps}$ and tends to infinity uniformly.
This construction is $\F_B$-measurable.

Replace the phases in the band by independent standard circular
complex Gaussians $g_p$, obtaining $S_x^G$. Since $\E|g_p|^2=1$
and $\E g_p^2=0$, writing $C_{xz}^s=\E_B S_x\overline{S_z}$ gives
\[
 \begin{aligned}
 \Var_B\Rea(\tau_x S_x^G)&=\tfrac12\E_B|S_x|^2\ge vU/2,\\
 |\Cov_B(\Rea(\tau_xS_x^G),\Rea(\tau_zS_z^G))|
 &\le |C_{xz}^s|/2.
 \end{aligned}
\]
After standardizing each real projection, the off-diagonal
correlations within a group have absolute value at most
$\varrho_n=C_j n^{-1/10}<1$ for large $m$.
Choose $b'_0>b_0$ and $q$ with $T=b'_0\sqrt{2/v}<q<\sqrt{2r}$.
If no point in a group exceeds $b'_0\sqrt{U\ell_A}$, every
standardized projection is at most $T\sqrt{\ell_A}$. By Slepian's
inequality~\cite{Slepian} this probability is bounded by the probability that the
maximum of
\[
 Y_l=\sqrt{\varrho_n}Z_0+\sqrt{1-\varrho_n}Z_l
\]
is at most $T\sqrt{\ell_A}$, where $Z_0,Z_1,\ldots$ are independent
standard real normals. On $Z_0\ge-\sqrt{\ell_A}$, the inequality
$Y_l\le T\sqrt{\ell_A}$ implies
\[
 Z_l\le\frac{T+\sqrt{\varrho_n}}{\sqrt{1-\varrho_n}}\sqrt{\ell_A}
       <q\sqrt{\ell_A}
\]
eventually. By the lower Mills bound and
$\lfloor L_A^r\rfloor\ge\tfrac12\exp(r\ell_A)$, a group fails with
probability at most
\[
 p_m=\exp(-\ell_A/2)+
 \exp\bigg(-c\,\frac{\exp((r-q^2/2)\ell_A)}{\sqrt{\ell_A}}\bigg).
\]
Markov's inequality for the number of failed groups shows that,
except with probability at most $2p_m$, at least $g/2$ distinct
points exceed the higher threshold. No independence between groups
is needed.

\emph{Returning to circle variables.}
Take a smooth nondecreasing function $0\le\chi\le1$ equal to zero
on $(-\infty,0]$ and one on $[1,\infty)$. For a vector $y$ of real
projections put
\[
 F(y)=\chi\bigg(\sum_{x\in\mathcal H}
       \chi(y_x-b_0\sqrt{U\ell_A})-g/4\bigg).
\]
On $G$ we eventually have $(b'_0-b_0)\sqrt{U\ell_A}>1$ uniformly.
Hence $F=1$ on the Gaussian success event above. Conversely $F>0$
requires more than $g/4$ exceedances of the lower threshold.

With the normalization for the block, the coefficients are
\[
 c_{p,x}=\frac{\ell_A^{1/4}}{2\pi\sqrt p}
 \int a_B^s(t)e^{it\log(x/p)}\dd t.
\]
For local normalization replace $\ell_A$ by $\ell$. The frequency
and amplitude restrictions give, for large $m$,
\[
 \max_x|c_{p,x}|\ll\ell_A^{1/4}HLn^{-M}/\sqrt p
 \le L^{h+2}/\sqrt p .
\]
The fourth derivative of the composite test function along any unit
direction in the real plane of a single prime is bounded by
$C(\sum_{x\in\mathcal H}|c_{p,x}|)^4$, by the chain rule. The two
input laws match in all real bivariate moments through order three
and have bounded fourth absolute moments. With the other coordinates
fixed, Taylor expand through order three at zero and replace the
primes one at a time. As $|\mathcal H|\ll L_A$,
\[
 |\E_B F_{\rm circ}-\E_B F_{\rm Gauss}|
 \ll L_A^C\sum_{p>B}p^{-2}\ll L_A^C/B .
\]
Choose $c_1$ with $c_1|\mathcal H|L_A^{-r-\eps}\le g/4$. A deficient
count implies $F_{\rm circ}=0$, so its probability is at most
$1-\E_B F_{\rm circ}\le2p_m+O(L_A^C/B)$. The required exponential
bound follows from $B=A^\theta$ and $r-q^2/2>0$. The band has the
same product law for every fixed past, giving the asserted uniformity.
\end{proof}

\subsection{The recursion across bands}

\begin{thm}[Many separated high points in every block]\label{thm:lower}
For fixed $0<p<q$, $0<c<1$ and $0<\xi<1-c^2$, almost surely
for all sufficiently large integers $m$,
\begin{equation}\label{eq:hit}
 N_c(A_m;p,q;2\pi)\ge e^{\xi m}.
\end{equation}
This proves \eqref{eq:lowergoal} and gives $\mathcal L(f)\ge\sqrt{\V}$ almost surely.
\end{thm}

\begin{proof}
\emph{The common grid and the initial mass.}
First fix $\lambda>0$ and $1<a<b<2$. Work in $[A^a,A^b]$.
Choose $t_0\in(a,b)$ and a closed interval
$[a_\circ,b_\circ]\subset(a,b)$ around $t_0$, whose width will be
chosen below. Set
\[
 \mathcal H_0=\{A^{a_\circ}e^{2\pi l}:l\in\mathbb Z\}
 \cap[A^{a_\circ},A^{b_\circ}].
\]
For $0<\gamma<1$ take a fixed partition
$\gamma=a_0<a_1<\cdots<a_J=1$ and write
$B_i=A^{a_i}$, $\delta_i=a_i-a_{i-1}$ and $\delta=\max_i\delta_i$.
For band $i$ the choices $B=B_{i-1}$, $a'=a_\circ/a_{i-1}$ and
$b'=b_\circ/a_{i-1}$ recover precisely $\mathcal H_0$ as the grid
of Theorem~\ref{thm:graph}. The final band $(A,A^{b_\circ}]$ uses
the same grid.

Fix an integer barrier height $K\ge0$. For $m$ large enough that
$\logtwo B_0>0$, define two $\F_{B_0}$-measurable variables by
\[
 U=\max\bigg\{\ell_A^{-1},
 \sqrt{\logtwo B_0}\int_\R\omega(t)m_{B_0}(t)S_{B_0}(t)\dd t\bigg\},
 \qquad h_A=\sqrt{U\ell_A}.
\]
Theorem~\ref{thm:mass} gives $U\to\V$ almost surely on $\EE$.
Using the truncation here allows us to work with a pathwise limit
even though the input for $U_{B_0}$ is convergence in probability.

Write $W_i(x)=\ell_A^{1/4}\Psi(x,B_i)/\sqrt x$.
Lemma~\ref{lem:mellin} and Theorem~\ref{thm:remove} give, almost
surely on $\EE$,
\[
 W_i(x)-W_{i-1}(x)=S_i(x)+Q_i(x)+R_i(x),\qquad
 \max_{x\in\mathcal H_0}|R_i(x)|=o(\sqrt{\ell_A}).
\]
Here $S_i$ is the retained linear term and $Q_i$ is the sum of the
retained terms of degrees $2$ through $K_{\rm deg}=\lceil b/\gamma\rceil$.
No larger degree occurs in the original arithmetic sum.
The grid has $O(L_A)$ points and the interval in logarithmic time
has length $O_\gamma(\log B_{i-1})$, so one sufficiently large $h$
works for all bands. The polynomials include the normalization
$(\ell_A/\logtwo B_{i-1})^{1/4}=1+O_\gamma(1/m)$.

\emph{Variance bounds before exposure.}
Set $t_x=\log x/L_A$ and
$v_i(t)=\Lambda_1(t/a_{i-1};a_i/a_{i-1})$.
Denote the corresponding tensors with the block normalization by
$A^s_{i,k,x}$. Corollary~\ref{cor:variance} gives, uniformly on the
grid and almost surely on $\EE$,
\[
 \begin{aligned}
 \E_{B_{i-1}}|S_i(x)|^2&=v_i(t_x)\V+o(1),\\
 \sum_{k=2}^{K_{\rm deg}}k!\|A^s_{i,k,x}\|^2
 &\le C_{\gamma,b}\delta_i^2\V+o(1).
 \end{aligned}
\]
For the second bound use $\rho\le1$ and
$\sum_{k\ge2}(\log(a_i/a_{i-1}))^k/k!\ll_\gamma\delta_i^2$.

Choose $0<v_i^*<\min_{[a_\circ,b_\circ]}v_i$.
For each fixed integer $j\ge2$, let $G_{i,m,j}\in\F_{B_{i-1}}$
require the degree bound of Theorem~\ref{thm:graph}, with loss
exponent $\eps_i$ to be chosen, $1/j\le U\le j$, and the bounds
\[
 \E_{B_{i-1}}|S_i(x)|^2\ge v_i^*U,\qquad
 \sum_{k=2}^{K_{\rm deg}} k!\|A^s_{i,k,x}\|^2\le 2C_{\gamma,b}\delta_i^2 U
 \qquad(x\in\mathcal H_0),
\]
where $C_{\gamma,b}>0$. By \eqref{eq:graph}, Borel--Cantelli and the
pathwise limits, almost every sample in $\EE$ admits an integer $j$
for which these events eventually hold in all bands.
We first prove the failure bounds separately for each deterministic
$j$. The choice depending on the sample will be made only after
summation.

\emph{Losses from higher degrees.}
On $G_{i,m,j}$, for any preassigned $R_0>0$ and all sufficiently
large $m$, \eqref{eq:polymom} gives
\begin{equation}\label{eq:thinmom}
 \|Q_i(x)\|_{p\mid\F_{B_{i-1}}}\le C'_{\gamma,b}\delta_i\sqrt{pU},
 \qquad 2\le p\le R_0\ell_A,\quad p\ \text{even}.
\end{equation}
Indeed, sum the leading terms by Cauchy--Schwarz using the tensor
bound. For degree $k$ the ratio of the remainder
$Cp^{k/2}\ell_A^{1/4-M}$ to $\delta_i\sqrt{pU}$ is at most
\[
 C_{\gamma,b,R_0,h,M}\ell_A^{K_{\rm deg}/2-M-1/4}/(\delta_i\sqrt U).
\]
This tends to zero for $M>K_{\rm deg}/2+3$. The starting scale may depend on
$j,R_0$ and the smallest mesh interval, which is positive. The
sampling estimates use the containing prime band with $d=b/\gamma$,
so $C'_{\gamma,b}$ is independent of the partition. The leading term in \eqref{eq:polymom} uses a Gaussian comparison constant depending only on the degree. Any dependence on the truncation parameters in the remainder affects only the starting scale.

Given $J_0>0$ take $R_0>J_0(1-\gamma)+2$. Let $p$ be the least even
integer at least $J_0\delta_i\ell_A$. Eventually
$p\le(J_0+1)\delta_i\ell_A$. Fix
$K_0>eC'_{\gamma,b}\sqrt{J_0+1}$. On $G_{i,m,j}$, Markov's
inequality yields
\begin{equation}\label{eq:thinbad}
 \Pp\bigl(|Q_i(x)|>K_0\delta_i^{3/2}h_A\mid\F_{B_{i-1}}\bigr)
 \le e^{-p}\le L_A^{-J_0\delta_i}.
\end{equation}

\emph{One step and its failure probability.}
Starting with $s_0=1$, $d_0=0$, take positive
$b_i,r_i,\eta_i,\zeta_i,\eps_i$ satisfying
\[
 b_i^2/v_i^*<r_i,\quad r_i+\eta_i<s_{i-1},\quad
 J_0\delta_i>r_i+2\eta_i,\quad \eps_i<\eta_i/4 .
\]
Define
\[
 \begin{aligned}
 s_i&=s_{i-1}-r_i-\eta_i,\qquad
 d_i=d_{i-1}+b_i-K_0\delta_i^{3/2}-\zeta_i,\\
 \mathcal H_i&=\{x\in\mathcal H_{i-1}:|W_i(x)|\ge d_i h_A\}.
 \end{aligned}
\]
The set $\mathcal H_i$ is $\F_{B_i}$-measurable since its definition
uses the actual partial sums and a known threshold.
Put $\mathcal H=\mathcal H_{i-1}$ and, for $x\in\mathcal H$, take
$\tau_x=\overline{W_{i-1}(x)}/|W_{i-1}(x)|$, using $1$ at zeros.
Let
\[
 G=G_{i,m,j}\cap\{|\mathcal H|\ge c_0L_A^{s_{i-1}}\}
 \in\F_{B_{i-1}} .
\]
Use the same $c_0=(b_\circ-a_\circ)/(4\pi)<1$ throughout, since
$|\mathcal H_0|=(b_\circ-a_\circ)L_A/(2\pi)+O(1)$.

On $G$, Lemma~\ref{lem:count} gives at least
$N_i=c_1|\mathcal H|L_A^{-r_i-\eps_i}$ points with
$\Rea(\tau_x S_i(x))>b_i h_A$ except with conditional probability
at most $C_j e^{-c_2\ell_A}$. By \eqref{eq:thinbad} the conditional
expected number of points of $\mathcal H$ where $|Q_i(x)|$ exceeds
its bound is at most $|\mathcal H|L_A^{-J_0\delta_i}$.
Let $F_{i,m,j}$ be the event that the linear count falls short or the
number of higher-degree exceptions exceeds $N_i/2$. By Markov's
inequality and conditioning,
\[
 \begin{aligned}
 \Pp(G\cap F_{i,m,j})
 &=\E\big[\ind_G\Pp(F_{i,m,j}\mid\F_{B_{i-1}})\big]\\
 &\le C_j e^{-c_2\ell_A}+C_j L_A^{-(J_0\delta_i-r_i-\eps_i)}.
 \end{aligned}
\]
Both terms are summable in $m$. We counted exceptions on the original
candidate set, so this argument allows arbitrary dependence between
$Q_i$ and $S_i$.

Apply Borel--Cantelli for each $j$ and the finitely many bands,
then restrict to $\EE$. Almost surely there we can now choose the
integer $j$ above, and eventually
$\max_x|R_i(x)|\le\zeta_i h_A$ since $U\to\V>0$.
Every linear success outside the exceptional set then satisfies
\[
 |W_i(x)|\ge\Rea(\tau_x W_i(x))\ge d_i h_A.
\]
As $\eps_i<\eta_i$, eventually $N_i/2\ge L_A^{s_i}$ whenever the
previous size bound holds. Induction from $\mathcal H_0$ gives
$|\mathcal H_i|\ge L_A^{s_i}$ at every step. The conditioning events
used only information available before exposure. In particular
$\EE$, $\V$ and future values of the remainders enter no such event.

\emph{Allocating the gains.}
The final band has linear variance coefficient
$\Lambda_1(t;b_\circ)=\log t$ for $a_\circ\le t\le b_\circ<2$.
For $0<\alpha_0<\log a_\circ$ put
$S=\alpha_0+\sum_{i=1}^J v_i^*$.
Telescoping \eqref{eq:convolution} at $t_0$ gives
\[
 \log t_0+\sum_{i=1}^J v_i(t_0)
 =1-\rho(t_0/\gamma)
   -\sum_{i=1}^J\sum_{k\ge2}\Lambda_k(t_0/a_{i-1};a_i/a_{i-1}).
\]
Here $\rho(t_0)=1-\log t_0$. The double sum lies between zero
and $C_{\gamma,b}\sum_i\delta_i^2$. Thus $S\le1$, and we can make
$S$ arbitrarily close to one by taking $\gamma$ small, refining
the partition, narrowing the interval about $t_0$ and reducing
the slack in the variance lower bounds, in that order. This uses
continuity of $v_i$ and $\rho(u)\to0$ at infinity. Since
$t\ge a_\circ>1\ge a_i$, we also have
\[
 v_i(t)=\int_{a_{i-1}}^{a_i}\rho((t-u)/a_{i-1})\frac{\dd u}{u}
 \ \in\ [\rho(b/\gamma)\delta_i,\ \delta_i/\gamma].
\]
We can therefore keep $v_i^*\ge c_\gamma\delta_i$ and
$\alpha_0\ge\alpha_{\min}$, where
$c_\gamma=\rho(b/\gamma)/2$ and $\alpha_{\min}=(\log a)/2>0$.

Choose $c<\theta<\sqrt{1-\xi}$. There exist $\kappa,\eps_0>0$ with
$\theta\sqrt{1-\eps_0}>c+3\kappa$. First choose $\gamma$ so that
$\rho(t_0/\gamma)<\eps_0/4$. Fix $J_0>1/(\gamma\alpha_{\min})+3$,
then $R_0,K_0$ as in \eqref{eq:thinbad}. Next take $\tau>0$ with
\[
 \tau<\min(1,\theta\alpha_{\min},\theta c_\gamma/2),\qquad
 \tau(2-\gamma)<\min(\kappa,(1-\theta^2-\xi)/2).
\]
Choose a finite partition so fine that
\[
 \tau+K_0\sqrt\delta<\theta c_\gamma,\quad
 K_0(1-\gamma)\sqrt\delta<\kappa,\quad
 C_{\gamma,b}\sum_i\delta_i^2<\eps_0/4 .
\]
Now choose the small window and the strict variance bounds to have
$1-\eps_0<S\le1$. Only at this point do we allocate the heights.
Write $w_i=v_i^*$, $d_i'=\delta_i$ for $i\le J$, and put
$w_{J+1}=\alpha_0$, $d_{J+1}'=1$. For all $1\le i\le J+1$ take
\[
 b_i=\theta w_i/\sqrt S,\qquad r_i=\theta^2w_i/S+\tau d_i',
 \qquad \eta_i=\zeta_i=\tau d_i'.
\]
The sum of $b_i^2/w_i$ equals $\theta^2$, and the residual exponent is
\begin{equation}\label{eq:residual}
 s_{J+1}=1-\sum_{i=1}^{J+1}(r_i+\eta_i)
        =1-\theta^2-2\tau(2-\gamma)>\xi .
\end{equation}
Thus $r_i+\eta_i<s_{i-1}$ at every step. For $i\le J$,
$r_i+2\eta_i\le(\theta^2/(\gamma\alpha_{\min})+3\tau)\delta_i
<J_0\delta_i$, and the height gain is at least
$\delta_i(\theta c_\gamma-K_0\sqrt\delta-\tau)>0$.
The last gain $b_{J+1}-\tau$ is positive as well. Finally fix
$0<\eps_i<\eta_i/4$ and choose the graph and truncation parameters
for all the bands. None of these choices depends on $m$.

\emph{The last band.}
For every $x$ in the window, $x<A^2$, so the remaining sum is
exactly linear in the new phases,
\[
 M(x)-\Psi(x,A)=\sum_{A<p\le A^{b_\circ}} f(p)\Psi(x/p,A).
\]
After multiplication by $\ell_A^{1/4}/\sqrt x$, another application
of Lemma~\ref{lem:mellin} and Theorem~\ref{thm:remove} gives the
retained linear form and a uniform $o(\sqrt{\ell_A})$ error.
The last budget event requires only the linear variance lower bound
$\alpha_0 U$, the degree bound and the same compact range for $U$.
Apply Lemma~\ref{lem:count} to $\mathcal H_J$ in the directions
given by $W_J$. Integrate the failure probability at each fixed $j$
before applying Borel--Cantelli, just as for the previous steps.
There is no nonlinear term in this band. Once the uniform remainder
is at most $\tau h_A$, all the linear successes can be kept. Their
number is eventually at least
\[
 c_1|\mathcal H_J|L_A^{-r_{J+1}-\eps_{J+1}}
 \ge c_1 L_A^{s_{J+1}+\tau-\eps_{J+1}}\ge L_A^{s_{J+1}} .
\]
At each of these points, since $\sum_i\delta_i^{3/2}\le(1-\gamma)\sqrt\delta$,
\begin{equation}\label{eq:lowerconstant}
 \frac{|M(x)|}{\sqrt x\,\ell_A^{1/4}\sqrt U}
 \ge \theta\sqrt S-K_0(1-\gamma)\sqrt\delta-\tau(2-\gamma)>c+\kappa .
\end{equation}
Almost surely on $\EE$ we have $U/\V\to1$ and, uniformly on the
window, $\logtwo x=\ell_A+O(1)$. Thus all these points eventually
satisfy $\Rf(x)>c\sqrt\V$ and the same strict inequality with
$\logtwo x$ replaced by $\ell_A$. Their logarithms are $2\pi$-separated.
Take the union over integer $K$ and use \eqref{eq:barrier}. For
$\lambda=1$ this also gives a hit with probability tending to one
under the block normalization.

\emph{General exponent intervals.}
Choose $p<u<v<q$ with $v<2u$ and then $\lambda\in(v/2,u)$.
Apply the result with $a=u/\lambda$, $b=v/\lambda$. Since
$1<a<b<2$, the points lie in $[A_m^u,A_m^v]\subset[A_m^p,A_m^q]$.
By \eqref{eq:residual}, $L_A^{s_{J+1}}=\exp((m+\log\lambda)s_{J+1})
\ge e^{\xi m}$ eventually. This proves \eqref{eq:hit}. Fix one pair
$p,q$ and intersect over a sequence $c\uparrow1$ with a permissible
$\xi$ for each $c$ to obtain the global lower bound.
\end{proof}
\section{Predictable variance budgets and the upper bound}\label{sec:upper}

The upper bound has to retain the constant from the variance profile.
There are two potential losses. A grid fine enough for arithmetic
interpolation has about $e^{3m}$ points, whereas the linear terms should
pay only for $e^{m+o(m)}$ points. Also, estimating the maximum of each
nonlinear term separately would produce an error proportional to the
sum of the band widths. We deal with the first issue by stopping
increments on a second grid and with the second by iterating conditional
exponential moment bounds.

\begin{thm}[Upper bound above a fixed cutoff]\label{thm:tail}
For every fixed $0<\gamma<a<b$, the bound \eqref{eq:tailgoal} holds
almost surely.
\end{thm}
\begin{proof}
Write $A=A_m$, $L_A=e^m$ and $\ell_A=m$. Fix a finite partition
\[
 \gamma=a_0<a_1<\dots<a_J=b,\qquad
 \delta_i=a_i-a_{i-1},\qquad B_i=A^{a_i}.
\]
Group the integers in the tail first by the band containing the largest
prime factor, then by the number of prime factors in that band counted
with multiplicity. The degree is at most $K_{\rm deg}=\lceil b/\gamma\rceil$.
In band $i$ use $B=B_{i-1}$, $d=a_i/a_{i-1}$ and
$\ell_i=\log\log B_{i-1}$. Write $S_i(x)$ and $Q_i(x)$ for the retained
polynomials of degree one and of degrees $2$ through $K_{\rm deg}$,
respectively, in \eqref{eq:poly}, with $J_B^{\mathrm s}$ as integration
set. Multiply both by $(m/\ell_i)^{1/4}$ and include the same factor in
their coefficient tensors $A_{i,k,x}^{\mathrm s}$. Choose the frequency
cutoff, $M>K_{\rm deg}/2+3$ and then $b_*$ to meet the requirements of
all the finitely many applications below and of Theorem~\ref{thm:dickman}.
All these choices precede the limit in $m$.

Fix a barrier height $K_{\rm bar}$. On $\mathcal E_{K_{\rm bar}}$,
Lemma~\ref{lem:mellin} and Theorem~\ref{thm:remove} give, almost surely,
\[
 \frac{m^{1/4}}{\sqrt x}\bigl(M(x)-\Psi(x,A^\gamma)\bigr)
   =\sum_{i=1}^J\bigl(S_i(x)+Q_i(x)\bigr)+o(\sqrt m)
\]
uniformly on the grid of mesh $L_A^{-2}$ in $\log x$ over $[A^a,A^b]$.
We call this the fine grid. Its cardinality is $O(L_A^3)$,
so in Lemma~\ref{lem:mellin} we can take $D=4$ and $h>6$ for
each fixed band. We include both endpoints here and on all
grids used below.

\smallskip\noindent\emph{The two budgets.}
Let $\sigma_\gamma^2=1-\rho(b/\gamma)$ and $t_x=\log x/L_A$. Almost
surely on the barrier event, \eqref{eq:variance} and
\eqref{eq:convolution} give
\begin{align}
 \sup_x\sum_i\E\bigl[|S_i(x)|^2\mid\F_{B_{i-1}}\bigr]
  &\le \sigma_\gamma^2\V+o(1),\label{eq:linearbudget}\\
 \sup_x\sum_{k=2}^{K_{\rm deg}} k!\|A_{i,k,x}^{\mathrm s}\|^2
  &\le C_{\gamma,b}\delta_i^2\V+o(1)\qquad (1\le i\le J).
  \label{eq:highbudget}
\end{align}
The suprema here range over the entire block. To see the telescoping
explicitly, set $v_{i,k}(t)=\Lambda_k(t/a_{i-1};a_i/a_{i-1})$. For
$t\in[a,b]$,
\[
 \sum_{k\ge1}v_{i,k}(t)=\rho(t/a_i)-\rho(t/a_{i-1}),\qquad
 \sum_i\sum_{k\ge1}v_{i,k}(t)=1-\rho(t/\gamma),
\]
since $a_J=b$. All degrees together give the identity. Nonnegativity
and monotonicity of $\rho$ on $[0,\infty)$ imply
$\sum_i v_{i,1}(t)\le1-\rho(t/\gamma)\le\sigma_\gamma^2$.
With $\lambda_i=\log(a_i/a_{i-1})$, the sum over $k\ge2$ in band $i$
is bounded by $e^{\lambda_i}-1-\lambda_i\le C_{\gamma,b}\delta_i^2$.
Uniformity in the translation in \eqref{eq:variance} and the fixed
numbers of bands and degrees give the stated uniform errors. The
squared normalization factor is $(m/\ell_i)^{1/2}=1+O_{\gamma,b}(m^{-1})$.
In particular, \eqref{eq:linearbudget} controls the actual predictable
complex variance of the retained linear terms. This argument requires
no pathwise limit for the untruncated quadratic variation.

\smallskip\noindent\emph{The linear terms on a coarse grid.}
Fix positive rationals $v,b_0$ with $b_0>\sigma_\gamma^2v$. At each
$x$, arrange $\sum_i S_i(x)=\sum_p c_{p,x}f(p)$ in increasing prime
order. Each coefficient is known at the start of its band and is thus
$\F_{p^-}$-measurable, where $\F_{p^-}=\sigma(f(q):q<p)$ with $q$ prime.
Stop permanently just before the first term that would take the
accumulated sum of $|c_{p,x}|^2$ above $b_0$. Denote the resulting sum
by $S^{\rm st}(x)$. For every deterministic unit complex number $\tau$,
\[
 \E\bigl[e^{\lambda\Rea(\tau c_{p,x}f(p))}\mid\F_{p^-}\bigr]
 =I_0(\lambda|c_{p,x}|)\le e^{\lambda^2|c_{p,x}|^2/4}.
\]
The same inequality holds with the stopped coefficients. Iterating it
after subtracting $\lambda^2|c_{p,x}|^2/4$ in the exponent for each
included term, and taking $\lambda=2u/b_0$, gives
\begin{equation}\label{eq:stopped-direction}
 \Pp\{\Rea(\tau S^{\rm st}(x))>u\}\le e^{-u^2/b_0}\qquad (u>0).
\end{equation}
The budget in this estimate is deterministic throughout.

Choose a finite set of directions such that one projection of any complex
number is at least $1-\eps$ times its modulus. The coarse grid has mesh
$m^{-3}$ in $\log x$ and $O(L_A m^3)$ points. Given $c>\sqrt{b_0}$,
take $\eps>0$ so small that $(1-\eps)^2c^2/b_0>1$. A union bound in
\eqref{eq:stopped-direction} shows that the probability of exceeding
$c\sqrt m$ in modulus anywhere on the coarse grid is $O(e^{-c'm})$
for some $c'>0$. On $\mathcal E_{K_{\rm bar}}\cap\{\V<v\}$,
\eqref{eq:linearbudget} eventually makes all the stops inactive.

\smallskip\noindent\emph{Increments to the fine grid.}
Pair each fine point $x$ with \emph{every} coarse point $z$ at logarithmic
distance at most $3m^{-3}$. Use uniform meshes with a possibly shorter
final gap. Each fine point then has only a bounded number of partners. For each band with lower endpoint $B$, the adjoint
of \eqref{eq:frame} bounds the conditional variance of $S_i(x)-S_i(z)$
by a constant times the common integral
\[
 I_B=\frac{\sqrt\ell}{L}\int_{\R}|a_B(t)|^2\min(4,9t^2m^{-6})\dd t.
\]
Since $\E|F_B(1/2+it)|^2=C(B)\asymp L$,
\[
 \E I_B\ll\sqrt m\int_{\R}\frac{\min(4,9t^2m^{-6})}{1/4+t^2}\dd t
 \ll m^{-5/2}.
\]
Tonelli's theorem gives $\sum_m I_B<\infty$ almost surely for each of
our band sequences. In particular the total increment variance tends
to zero simultaneously for all the pairs.

Fix $\eta>0$. Apply the same stopping procedure to each sum of
increments with a deterministic budget $d_0$. Four directions in
\eqref{eq:stopped-direction} give
\[
 \Pp\{|\Delta S^{\rm st}|>\eta\sqrt m\}
 \le4\exp\{-\eta^2m/(2d_0)\}.
\]
Choose $\eta^2/(2d_0)>3$. The union over the $O(L_A^3)$ pairs still
gives a summable bound. The increment stops are eventually inactive.
Along a countable sequence $\eta\downarrow0$ this gives a uniform
$o(\sqrt m)$ error almost surely. Intersect the probability-one events
for the countably many rational budget and threshold choices above.
We may now take $c\downarrow\sqrt{b_0}$, $b_0\downarrow\sigma_\gamma^2v$
and $v\downarrow\V$ on each path. The linear contribution divided by
$\sqrt m$ has upper limit at most $\sigma_\gamma\sqrt{\V}$.

\smallskip\noindent\emph{Higher degrees across all bands.}
For each $i$ let $G_i\in\F_{B_{i-1}}$ be the event that the left side
of \eqref{eq:highbudget}, restricted to the fine grid, is at most
$2C_{\gamma,b}\delta_i^2v$. This event uses only coefficient tensors.
By \eqref{eq:polymom}, summing over degrees and using Cauchy--Schwarz,
on $G_i$ we have for even $p\ge2$
\[
 \|Q_i(x)\|_{p\mid\F_{B_{i-1}}}
 \le C_{\gamma,b}\delta_i\sqrt{pv}
     + C_{\gamma,b,h,M}p^{K_{\rm deg}/2}m^{1/4-M}.
\]
As in \eqref{eq:thinmom}, the second term is $o(\delta_i\sqrt{pv})$
uniformly for $2\le p\le R_0m$ with $R_0$ fixed. Thus, on $G_i$,
\[
 Z_i=\frac{|Q_i(x)|}{\delta_i\sqrt v}
 \quad\text{satisfies}\quad
 \|Z_i\|_{p\mid\F_{B_{i-1}}}\le C_0\sqrt p
\]
for large $m$. The starting index may depend on the smallest
width and the fixed values of $v,R_0,h,M$. The constant
$C_0$ depends only on $\gamma,b$, since in the frame estimate we can
enlarge each prime range to $(B,B^{b/\gamma}]$ and the degrees are bounded
in terms of $\gamma,b$. In particular $C_0$ remains bounded under
refinement.

Put $p_*=2\lfloor R_0m/2\rfloor$ and $T_*=eC_0\sqrt{p_*}$.
For $2eC_0\le u\le T_*$ choose
$p(u)=2\lfloor u^2/(2e^2 C_0^2)\rfloor$.
This is an admissible even order with $C_0\sqrt{p(u)}/u\le e^{-1}$.
Markov's inequality gives on $G_i$
\[
 \Pp(Z_i>u\mid\F_{B_{i-1}})
 \le e^{-p(u)}\le e^2\exp\{-u^2/(e^2C_0^2)\}.
\]
At $T_*$ the order $p_*$ gives the bound $e^{-p_*}$. For small $u$
use the trivial bound $1$. With $\widetilde Z_i=\ind_{G_i}\min(Z_i,T_*)$
and $c_0=(2e^2C_0^2)^{-1}$, integration of the tail gives
\[
 \E[e^{c_0\widetilde Z_i^2}\mid\F_{B_{i-1}}]
 =1+\int_0^{T_*}2c_0u e^{c_0u^2}
       \Pp(\widetilde Z_i>u\mid\F_{B_{i-1}})\dd u
 \le C_1.
\]
The integral accounts for the atom at the truncation point. Only the
truncated variables need this exponential moment. Since $\widetilde Z_i$
is measurable at the end of band $i$, iteration yields
$\E\exp(c_0\sum_i\widetilde Z_i^2)\le C_1^J$, without any independence
assumption on the successive polynomials. When all $G_i$ hold and no
truncation occurs, Cauchy--Schwarz gives
\[
 \left|\sum_i Q_i(x)\right|
 \le \left(v\sum_i\delta_i^2\right)^{1/2}
       \left(\sum_i\widetilde Z_i(x)^2\right)^{1/2}.
\]
Thus the probability that all $G_i$ hold and the sum exceeds
$c_2\sqrt{v m\sum_i\delta_i^2}$ in modulus at some fine point is at most
\[
 JN_f e^{-p_*}+N_f C_1^J e^{-c_0c_2^2m},\qquad N_f=O(L_A^3).
\]
Take $R_0>3$ and $c_0c_2^2>3$. The bound is summable for every fixed
partition and $c_2$ is independent of the partition. By
\eqref{eq:highbudget} all $G_i$ eventually hold almost surely on
$\mathcal E_{K_{\rm bar}}\cap\{\V<v\}$. Taking rational $v\downarrow\V$
after Borel--Cantelli gives the upper bound
$C_{\gamma,b}\sqrt{\V\sum_i\delta_i^2}$ for the normalized nonlinear
contribution.

\smallskip\noindent\emph{Removing the partition.}
Combine these bounds with the discarded frequencies and Mellin errors.
Apply Lemma~\ref{lem:interp} to the original sum with deterministic
coefficients $\ind_{P(r)>A_m^\gamma}$ to pass to all real endpoints.
For this partition the upper bound in \eqref{eq:tailgoal} holds with
right side
\[
 \sqrt{(1-\rho(b/\gamma))\V}
       + C_{\gamma,b}\sqrt{\V\sum_i\delta_i^2}.
\]
Take a countable intersection for a prescribed sequence of partitions
and then let their mesh tend to zero.
Since $\sum_i\delta_i^2\le(b-\gamma)\max_i\delta_i$, the second term
vanishes. Each partition may have its own fixed $M,b_*$, as all bounds
now concern the same original sum. Finally take the union over integer
$K_{\rm bar}$ using Proposition~\ref{prop:barrier}.
\end{proof}

\section{Smooth contributions and complete Euler bands}\label{sec:early}

We will first move the cutoff far enough to apply a direct count of
smooth integers. Returning from that scale to a fixed cutoff requires
bounds for a growing number of complete Euler bands. We prove the
latter here on a time interval long enough for the whole sum in
Section~\ref{sec:telescope}. In particular the bound will hold
simultaneously at all sufficiently large integer scales.

\subsection{Conditional concentration for a complete band}\label{sec:wholeband}

Return to the local parameters $L=\log B$, $\ell=\log L$,
$n=\lfloor\ell\rfloor$ and $H=L^h$. For fixed $c\ge0$ and $d>1$ put
\[
 \sigma=\frac12-\frac cL,\qquad
 a^\sigma(t)=\frac{F_B(\sigma+it)}{\sigma+it},\qquad
 R^\sigma(t)=\frac{F_{B^d}(\sigma+it)}{F_B(\sigma+it)}.
\]
For an $\F_B$-measurable random set $J\subset[-H,H]$ define
\[
 e_\sigma(J)=\frac{\sqrt n}{L}\int_J|a^\sigma(t)|^2\dd t,\qquad
 T_J(u)=\frac{n^{1/4}}{2\pi}\int_J
             a^\sigma(t)(R^\sigma(t)-1)e^{itu}\dd t.
\]
Here $a^{1/2}=a_B$ and $e_{1/2}=\sqrt{n/\ell}\,\mu_B$ on the frequency
interval. The factor $R^\sigma-1$ includes every nonconstant term in
the band, with all prime powers. In particular, concentration must be
independent of any bound on the degree. We work under the original
law throughout the conditional estimates.

\begin{lem}[Two-point Lipschitz bounds for a complete band]\label{lem:whole}
In $T_J$ one may replace $a^\sigma$ by any
$\F_B\otimes\mathcal B([-H,H])$-measurable amplitude $a$ that is
square integrable in frequency. Suppose
$J\subset[v_0-r,v_0+r]\cap[-H,H]$ with $J,v_0,r$ measurable before
the band is revealed and $r\ge0$. For a deterministic interval $I$
of length $0\le W\le Ln^2$, put
\[
 \mathfrak e=\frac{\sqrt n}{L}\int_J|a(t)|^2\dd t,\qquad
 A_0=\log(2+Wr)+\log n+1.
\]
If $|a|\le Ln^{-M}$ on $J$ with $M\ge20$, then except with conditional
probability $O(n^{-5})$,
\begin{equation}\label{eq:whole1}
 \sup_{u\in I}|T_J(u)|\le C\sqrt{\mathfrak e+n^{-10}}\sqrt{A_0}.
\end{equation}
For arbitrary $a$ as above, except with conditional probability $O(n^{-5})$,
\begin{equation}\label{eq:whole2}
 \sup_{u\in I}|T_J(u)|\le
 C\exp(C\sqrt{\log n})\sqrt{\mathfrak e}\sqrt{A_0}.
\end{equation}
\end{lem}

\begin{proof}
Absolute convergence of the Dirichlet series gives $\E_B R^\sigma(t)=1$.
The monomials belonging to distinct integers in the band are orthogonal.
Let
\[
 \mathsf M=\mathop{*}_{B<p\le B^d}
     \left(\sum_{k\ge0}p^{-2k\sigma}\delta_{k\log p}\right),\qquad
 \mathsf M_+=\mathsf M-\delta_0,\qquad
 \pi_\sigma=\sum_{B<p\le B^d}p^{-2\sigma}\delta_{\log p}.
\]
We have $\mathsf M(\R)=O_{c,d}(1)$ and
$\mathsf M_+\le\pi_\sigma*\mathsf M$ coefficientwise, since every
nontrivial integer in the band has at least one prime divisor.
Thus $\mathsf M_+$ inherits the mass bound $O((HL)^{-1})$ on
intervals of length $H^{-1}$. Lemma~\ref{lem:frame} gives
\[
 \E_B|T_J(u)|^2
 =\frac{\sqrt n}{4\pi^2}\int
   \left|\int_J a(t)e^{it(u-v)}\dd t\right|^2\mathsf M_+(\dd v)
 \le C\mathfrak e.
\]
After removing the factor $e^{iv_0u}$ the corresponding increment at
$u,v$ has second moment at most $C\mathfrak e D(u,v)^2$,
where $D(u,v)=\min(2,r|u-v|)$.

\smallskip\noindent\emph{Lipschitz control on an energy sublevel set.}
Write $r_p=p^{-\sigma}$. For a phase vector $z=(z_p)_{B<p\le B^d}$ set
\[
 \mathcal Z(z;t)=\sum_p\sum_{k\ge1}
          \frac{z_p^k r_p^k e^{-ikt\log p}}{k},\qquad
 R(z;t)=\exp\mathcal Z(z;t).
\]
The term $k=1$ is controlled by \eqref{eq:frame}. For $k\ge2$,
$|z_p^k-w_p^k|\le k|z_p-w_p|$ and $\sum_p r_p^4\ll B^{-1}$.
The contribution of these higher powers to the $L^2$ norm of the
difference is at most
\[
 \sqrt{2H}\sum_{k\ge2}\left(\sum_p r_p^{2k}\right)^{1/2}\|z-w\|_2
 \ll\sqrt H B^{-1/2}\|z-w\|_2.
\]
Consequently
\begin{equation}\label{eq:loglip}
 \|\mathcal Z(z)-\mathcal Z(w)\|_{L^2([-H,H])}
       \le C L^{-1/2}\|z-w\|_2.
\end{equation}
The straight line integral for the exponential gives
$|e^u-e^v|\le |u-v|(|e^u|+|e^v|)$. Define
\[
 e_R(z)=\frac{\sqrt n}{L}\int_J |a(t)|^2|R(z;t)|^2\dd t.
\]
For any two points $z,w$ of $\{e_R\le b\}$, Cauchy--Schwarz and
\eqref{eq:loglip} bound the Lipschitz constant of $T_J(u)$ there
by $C\sqrt b$. The corresponding increment after removal of the
central phase has constant $C\sqrt b\, D(u,v)$. This two-point
argument requires no energy control along a path joining $z$ and $w$.

\smallskip\noindent\emph{Choice of $b$ under the amplitude bound.}
Let $c_T=\prod_p(1-r_p^2)^{-1}\le C_T=O_{c,d}(1)$.
Suppress the superscript on $R^\sigma$. Expanding the four factors at
each prime and averaging over the phase removes all odd total degrees,
giving
\[
 \frac{\E_B(|R(t)|^2|R(s)|^2)}{c_T^2}
  =\exp\left(2\sum_p r_p^2\cos((t-s)\log p)+O\left(\sum_p r_p^4\right)\right).
\]
The prime number theorem replaces the cosine sum by
$\int_L^{dL}e^{2cv/L}\cos((t-s)v)\dd v/v$ up to an error smaller
than every fixed negative power of $L$, uniformly for $|t-s|\le2H$.
Integration by parts bounds its absolute value by
$C\min(1,(L|t-s|)^{-1})$ up to this error. Therefore the integral of
the absolute covariance kernel of $|R|^2$ over $|t-s|\le2H$, with
$t$ fixed, is $O(\log(HL)/L)=O(n/L)$. Even after multiplication by
$H$ the prime number theorem error is negligible. Hence
\[
 \Var_B(e_R)\le C\frac n{L^2}\|a\|_{L^2(J)}^2
                  \|a\|_{L^\infty(J)}^2\frac nL
 \le C n^{3/2-2M}\mathfrak e.
\]
Since $\E_B e_R=c_T\mathfrak e$, taking $b=2C_T\mathfrak e+n^{-10}$
gives
\[
 \Pp_B(e_R>b)\le
 C n^{3/2-2M}\frac{\mathfrak e}{(C_T\mathfrak e+n^{-10})^2}
 \le C n^{23/2-2M}\ll n^{-57/2}.
\]

\smallskip\noindent\emph{Choice of $b$ for general amplitudes.}
If $\mathfrak e=0$ the assertion is immediate. Otherwise
$e_R/\mathfrak e=\int |R^\sigma(t)|^2\nu_{a,J}(\dd t)$, with the
probability measure of Lemma~\ref{lem:abnentropy}. In
$\log|R^\sigma(t)|$ the first-order terms are independent centered
real variables bounded in absolute value by $r_p$, and the sum of the
absolute values of the remaining terms is $O(\sum_p r_p^2)=O_{c,d}(1)$.
By Hoeffding's bound and Jensen's inequality, for $p\ge1$,
\[
 \E_B (e_R/\mathfrak e)^p
 \le\int\E_B|R^\sigma(t)|^{2p}\nu_{a,J}(\dd t)\le \exp(Cp^2).
\]
Take $p=\lceil\sqrt{\log n}\rceil$, $C_1>4C+6$ and
$b=\mathfrak e\exp(C_1\sqrt{\log n})$. Then
$\Pp_B(e_R>b)\le\exp(Cp^2-C_1p\sqrt{\log n})\le n^{-6}$.

\smallskip\noindent\emph{From points to the time interval.}
Both choices give a single good set for all times. As in the proof of
Lemma~\ref{lem:abnentropy}, extend the real and imaginary parts of
each value and each increment from this set by the McShane extension.
Their original second moment bounds and the small exceptional probability
place the medians of the extensions within $C\sqrt{\mathfrak e}$ and
$C\sqrt{\mathfrak e}D(u,v)$ of zero, respectively. Parameterizing phases
by independent standard Gaussians, concentration for the extensions
bounds the probabilities of exceeding $C\sqrt{bs}$ and
$C\sqrt{bs}D(u,v)$ on the good set by $Ce^{-c_1s}$ for $s\ge1$.
Start with $O(1+Wr)$ grid points and use dyadic refinements with
$O((1+Wr)2^j)$ edges and increment factor $O(2^{-j})$. Take
$s=C'(A_0+j)$ with $C'$ sufficiently large at level $j$.
Summing the probabilities and adding the common exceptional probability
once gives $O(n^{-5})$. The thresholds sum to $C\sqrt{bA_0}$.
Continuity and substitution of the two choices of $b$ prove
\eqref{eq:whole1} and \eqref{eq:whole2}.
\end{proof}

\subsection{Transferring the mass bound to a shifted line}

A comparison with a small power loss suffices for the discarded
frequencies. On the retained set we need a bounded energy, so we
separate an earlier prefix from a short terminal segment and control
the latter by its conditional variance. Write $e_\sigma(S_B)$ for
$e_\sigma(\{S_B=1\}\cap[-H,H])$.

\begin{lem}[Mass comparison and a bound on the retained energy]\label{lem:shift}
Along a prescribed sequence with $\ell\asymp m$, fix $\eta,Q>0$ and put
$E_n=\{t\in[-H,H]: |a^\sigma(t)|>n^\eta|a_B(t)|\}$. Then
\begin{equation}\label{eq:ratiobad}
 e_\sigma(E_n)=o(n^{-Q})\qquad\as
\end{equation}
On $E_n^c$ we have $e_\sigma\le n^{2\eta}e_{1/2}$ as measures. If the
buffer $b_*$ satisfies $b_*>60.75$ and the earlier lower bounds, then
\begin{equation}\label{eq:shiftbudget}
 \limsup_m e_\sigma(S_B)<\infty
         \qquad\text{almost surely on }\mathcal E_{K_{\rm bar}}.
\end{equation}
\end{lem}

\begin{proof}
For $p\le B$ put $r'_p=p^{-\sigma}$ and $r_p=p^{-1/2}$. At each $t$
tilt by $|F_B(\sigma+it)|^2/C_\sigma(B)$, where
\[
 C_\sigma(y)=\prod_{p\le y}(1-p^{-2\sigma})^{-1}.
\]
The new law $Q$ uses Poisson kernels with parameters $r'_p$.
Let $\Delta_p$ be the contribution of $p$ to
$\log|F_B(\sigma+it)|-\log|F_B(1/2+it)|$. Then
$|\Delta_p|\ll p^{-1/2}(\log p)/L$ and
\[
 0\le\E_Q\Delta_p
   =\sum_{k\ge1}\frac{((r'_p)^k-r_p^k)(r'_p)^k}{k}
   \ll (r'_p-r_p)r'_p.
\]
Both the total mean and the Hoeffding variance bound are $O(1)$ by
$\sum_{p\le B}(\log p)/p\ll L$ and
$\sum_{p\le B}(\log p)^2/p\ll L^2$.
Also $C_\sigma(B)\asymp L$ since
$\sum_{p\le B}(p^{-2\sigma}-1/p)=O(1)$.
The ratio $|(1/2+it)/(\sigma+it)|$ is at most two for large $B$.
Thus $Q(t\in E_n)\ll\exp(-c_\eta(\log n)^2)$ uniformly in $t$.
Integrating with respect to the shifted mass gives
$\E e_\sigma(E_n)\ll\sqrt n\exp(-c_\eta(\log n)^2)$.
The bound is summable with every fixed power weight, proving
\eqref{eq:ratiobad} by Tonelli. The comparison on the complement follows
pointwise.

For the second assertion put $R_*=\lceil40\log n\rceil$, $q=n-R_*$
and $P=y_q$. We have $S_B\le S_P^n$, where
\[
 S_P^n(t)=\ind_{\tau(t)>q}\prod_{j=l_0}^q\ind_{z_j(t)\ge b_*\log j}.
\]
The prefix here needs only the survival and buffer conditions,
whereas the frequency-shift argument of Section~\ref{sec:energy}
also compares masks at two nearby frequencies. Even when $q$ repeats,
$l_0(n)$ lies between two deterministic integer sequences of order
$q^{1/3}$, by $q\sim n$. The mask increases with the starting depth.
Applying Theorem~\ref{thm:mass} to the two bounding sequences and
squeezing gives
\[
 U_P^n:=\sqrt n\int_\R\omega m_P S_P^n\longrightarrow\V
       \qquad\text{almost surely on }\mathcal E_{K_{\rm bar}}.
\]
Here $\sqrt{n/q}\to1$. Put
\[
 a_P^\sigma(t)=\frac{F_P(\sigma+it)}{\sigma+it},\qquad
 R_{P,B}^\sigma(t)=\frac{F_B(\sigma+it)}{F_P(\sigma+it)}.
\]
We keep $\sigma=1/2-c/\log B$ tied to the final cutoff even in the
prefix.

Let $G_p$ be independent with
$\Pp(G_p=k)=(1-1/p)p^{-k}$ for $k\ge0$, and set
$S=\sum_{p\le P}G_p\log p$. The Laplace transform
$\E e^{vS}=\prod_{p\le P}(1-1/p)/(1-e^{v\log p}/p)$ is bounded
for $|v|\le2c/L$. The first two derivatives of its logarithm are
$O(\log P)$ and $O((\log P)^2)$ in this range, by the same prime sums
as above. Hence $\E[S^2e^{2cS/L}]\ll(\log P)^2$. Orthogonality in the
original model gives
\[
 \frac{\E|F_P(\sigma+it)-F_P(1/2+it)|^2}{C(P)}
 =\E(e^{cS/L}-1)^2\ll(\log P/L)^2.
\]
The tail has independent second moment
$C_{\sigma,T}:=C_\sigma(B)/C_\sigma(P)\asymp e^{R_*}$. The denominators
differ by a relative $O(L^{-1})$. Integrating, with
$a_P(t)=F_P(1/2+it)/(1/2+it)$, gives
\begin{equation}\label{eq:shiftprefix}
 \E\frac{\sqrt n}{L}\int_\R |(a_P^\sigma-a_P)R_{P,B}^\sigma|^2\dd t
 \ll\sqrt n(e^{-2R_*}+L^{-2}).
\end{equation}
This is summable, so the nonnegative error tends to zero almost surely.

Set $W_P=\omega m_P S_P^n$ and
$X(t)=|R_{P,B}^\sigma(t)|^2/C_{\sigma,T}$, so $\E_P X(t)=1$.
Fix $R_0>3/2$. For $|t|,|s|\le n^{R_0}$ and
$|t-s|>e^{-n+2R_*}$, the four-factor expansion from
Lemma~\ref{lem:whole} gives
$|\Cov_P(X(t),X(s))|\ll e^{-R_*}$. Indeed the cosine integral now starts
at $\log P=e^{n-R_*}$, and integration by parts bounds it by
$C/(|t-s|\log P)$. The prime number theorem error is negligible uniformly
in the indicated range. At smaller distances the covariance is bounded
by $Ce^{2R_*}$ since
$\sum_{P<p\le B}p^{-2\sigma}\le R_*+O(1)$.
The condition at depth $q$ gives
$W_P\le C_{K_{\rm bar}}e^q q^{-2b_*}$, using
$\sup_t\omega(t)e^{2a_{K_{\rm bar}}(t)}<\infty$.

Localize on the $\F_P$-measurable event $\{U_P^n\le K'\}$ with $K'$
a positive integer. The far pairs contribute at most
$C(K')^2e^{-R_*}$ to the conditional variance of
$\sqrt n\int_{|t|\le n^{R_0}}W_P X$. For the near pairs the bound is
\[
 C_{K_{\rm bar}}K'\sqrt n\,e^{2R_*}
        e^{-n+2R_*}e^q q^{-2b_*}
 \ll_{K_{\rm bar},K'} n^{120.5-2b_*}.
\]
Thus summability holds for $120.5-2b_*<-1$, explaining the strict
condition on $b_*$. We can use $b_*\ge64$. Apply conditional Chebyshev
on the localization event, integrate and use Borel--Cantelli for each
fixed $K'$ and each positive rational tolerance. Intersect these
countably many events. The omitted tails, both of the integral and of
its conditional mean, have expectations $O(\sqrt n\,n^{-R_0})$ by the
unit mean of the two densities and the decay of $\omega$. These bounds
are summable. As $U_P^n$ is eventually bounded on the barrier event,
\[
 \sqrt n\int_\R W_P(t)X(t)\dd t=U_P^n+o(1)
       \qquad\text{almost surely on }\mathcal E_{K_{\rm bar}}.
\]
We have conditioned only on the prefix. Now use $S_B\le S_P^n$ and
the squared triangle inequality to obtain
\[
 e_\sigma(S_B)\le
  \frac{4\pi C(P)C_{\sigma,T}}{L}\left(\sqrt n\int_\R W_P X\right)
  +\frac{2\sqrt n}{L}\int_\R
              |(a_P^\sigma-a_P)R_{P,B}^\sigma|^2\dd t.
\]
The deterministic factor $C(P)C_{\sigma,T}/L$ is bounded and the last
term tends to zero by \eqref{eq:shiftprefix}. This proves
\eqref{eq:shiftbudget}.
\end{proof}

\subsection{Exponential decay on a growing time interval}

\begin{thm}[Uniform bound for complete bands]\label{thm:band}
Let $B=y_n$, $L=e^n$ and $d=e$. On a single event of probability one
there is a finite random constant $C_f$ such that for every sufficiently
large integer $n$ and every $L\le u\le Ln^2$,
\begin{equation}\label{eq:band}
 \frac{|\Psi(e^u,y_{n+1})-\Psi(e^u,y_n)|}{e^{u/2}n^{1/4}}
 \le C_f e^{-cu/L}+n^{-2}.
\end{equation}
One may take $c=1$.
\end{thm}

\begin{proof}
Take $c=1$, $\sigma=1/2-1/L$, $H=L^{20}$, $M=20$,
$\eta=10^{-4}$ and a fixed frequency tail exponent $R\ge10$.
Take $b_*\ge64$ satisfying all previous requirements for the amplitude
parameter $M$. First fix an integer $K_{\rm bar}$. We estimate the
integrals on a finite family of $\F_B$-measurable frequency sets over
the common time interval $[L,Ln^2]$. The conditional estimates are
under the original law. Only at the end will we use that $\tau(t)>n$
for all $t$ on $\mathcal E_{K_{\rm bar}}$. Throughout this proof,
a normalized contribution from $J$ means
$n^{-1/2}\sup_{L\le u\le Ln^2}|T_J(u)|$.

\smallskip\noindent\emph{Large ratios.}
On $E_n$ apply \eqref{eq:whole2} with radius $H$. The entropy $A_0$
is $O(n)$, so the normalized contribution is bounded by
$C\exp(C\sqrt{\log n})\sqrt{e_\sigma(E_n)}$ and tends almost surely
to zero by \eqref{eq:ratiobad}.

\smallskip\noindent\emph{Last visits and the retained set.}
At $B=y_n$ there is no incomplete layer. On $\{S_B=1\}$,
\[
 |a_B(t)|\ll_{K_{\rm bar}}L n^{-b_*},
\]
by the gap at $n$ and the bound for $e^{a_K(t)}/|1/2+it|$.
Thus for large $n$ the retained set in $[-H,H]$ is exactly
$\{S_B=1\}\cap[-H,H]$ without the optional frequency cutoff.
Use the sets $C,F$ constructed before \eqref{eq:clusterlimits} with the optional cutoff omitted.
On $E_n^c$ each shifted energy is at most $n^{2\eta}$ times its
critical mass, since $\ell=n$. For $E_n^c\cap C$ and $E_n^c\cap F$
the entropies are $O(D)$ and $O(n)$, respectively. By
\eqref{eq:whole2} their combined normalized contribution is at most
\[
 n^{\eta+o(1)}
 \left(\sqrt{\mu_B(C)D/n}+\sqrt{\mu_B(F)}\right)=o(1)
\]
almost surely by \eqref{eq:clusterlimits}, since $2\eta<1/140$.
On the fourth set $[-H,H]\cap E_n^c\cap\{S_B=1\}$ we have
$|a^\sigma|\ll_{K_{\rm bar}}L n^{\eta-b_*}\le L n^{-M}$ for
large $n$ after absorbing the fixed constant. Its shifted energy
is almost surely bounded on the barrier event by \eqref{eq:shiftbudget}.
Thus \eqref{eq:whole1} gives a maximum of order $O_f(\sqrt n)$.
Here bounded energy alone would not absorb the extra factor in
\eqref{eq:whole2}.

There are four sets. For each the conditional
probability of failure is $O(n^{-5})$, which is summable after
integration over the initial environment. For each fixed barrier
height apply Borel--Cantelli along \emph{all} integers $n$, and then
intersect these probability-one events over $K_{\rm bar}$. On the union
of the barrier events, which has probability one by
Proposition~\ref{prop:barrier}, the sets used above cover the entire
frequency interval. We obtain
\[
 \sup_{L\le u\le Ln^2}|T_{[-H,H]}(u)|=O_f(\sqrt n)
 \qquad\as
\]
The implied random constant works for every sufficiently large integer
$n$. No bound on the full shifted mass was needed.

\smallskip\noindent\emph{Recovering the complete arithmetic band.}
Write $\Delta\Psi(x)=\Psi(x,B^e)-\Psi(x,B)$ and $u=\log x$.
The Dirichlet series of the finite Euler products converge absolutely
for $\sigma>0$. All repeated prime powers occur with their exact
coefficients. The Perron identity \eqref{eq:perron} gives
\[
 \frac{n^{1/4}}{\sqrt x}\Delta\Psi(x)
 =e^{-u/L}T_{[-H,H]}(u)+n^{1/4}\mathcal R_x,
\]
where the remainder $\mathcal R_x$ already includes division by
$\sqrt x$. Orthogonality yields
\[
 \E|\mathcal R_x|^2
 =x^{-1}\sum_{B<P(r)\le B^e}(x/r)^{2\sigma}
                       |r_{H,\sigma}(\log(x/r))|^2
 \ll H^{-1}+x^{-1}+L/H^2 .
\]
For $r\asymp x$ sum by distance from $x$ as in Lemma~\ref{lem:mellin}.
Elsewhere use $x^{2\sigma-1}\le1$ and $C_\sigma(B^e)\ll L$. These
bounds hold throughout $L\le\log x\le Ln^2$.
On a logarithmic grid of mesh $L^{-2}$ there are at most $CL^3n^2$
points. In the final normalization the remainder is
$\mathcal R_x/n^{1/4}$. By Markov's inequality the probability of
exceeding $n^{-4}$ on this grid is at most
\[
 C L^3n^2\,n^{8-1/2}L^{-20}=C n^{19/2} L^{-17}.
\]

For interpolation apply Lemma~\ref{lem:interp} with deterministic
coefficients $\ind_{B<P(r)\le B^e}$. At a left endpoint $X$, use
$h_0\asymp XL^{-2}$ to cover the next gap. Since
$\log(2h_0)\ll Ln^2$, \eqref{eq:short} gives
\[
 \E\max_{0\le s\le h_0}|\Delta\Psi(X+s)-\Delta\Psi(X)|^4
 \ll X^2L^{-4}+X^2n^2 L^{-5}.
\]
The fourth power of the target error $\sqrt X\,n^{1/4}n^{-4}$ is
$X^2n^{-15}$. Summing over the gaps bounds the failure probability by
$C(n^{17}L^{-1}+n^{19}L^{-2})$. Both this and the preceding grid
probability are summable. Divide the Perron identity by $\sqrt n$ and
use the bound for $T_{[-H,H]}$ to get the decay $C_f e^{-u/L}$ on
the grid. In passing from $X$ to $x\ge X$ the factor $\sqrt X/\sqrt x$
is at most one and adjacent exponential factors have ratio
$e^{O(L^{-3})}$. Enlarge the random constant once to absorb this ratio.
The additive error $O(n^{-4})$ is eventually at most $n^{-2}$.
This proves \eqref{eq:band} with $c=1$ and a single finite $C_f$ for
all sufficiently large integer scales and their entire time intervals.
\end{proof}

\section{Completion of the main theorems}\label{sec:telescope}

We now remove the smooth cutoff. We write $K_{\rm cut}$ for its
parameter. The barrier height $K_{\rm bar}$ was already eliminated in
Theorem~\ref{thm:band}.

\begin{thm}[Removing the early cutoff]\label{thm:early}
For fixed $0<a<b$, \eqref{eq:earlygoal} holds almost surely.
More precisely, on a single event of probability one, for all
sufficiently large fixed integers $K_{\rm cut}$,
\begin{equation}\label{eq:earlysummation}
 \limsup_{m\to\infty}\sup_{A_m^a\le x\le A_m^b}
 \frac{|\Psi(x,A_m^{e^{-K_{\rm cut}}})|}{\sqrt x\,m^{1/4}}
 \le C_f\sum_{k\ge K_{\rm cut}+1}e^{-cae^k},
\end{equation}
with the same finite random constant $C_f$ as in Theorem~\ref{thm:band},
independent of $K_{\rm cut}$.
\end{thm}

\begin{proof}
\emph{The moving cutoff.}
Set $J_m=\lceil(3/2)\log m\rceil$ and $Y_m=y_{m-J_m}$, so
$m^{3/2}\le e^{J_m}\le e m^{3/2}$. With
$\alpha=1-1/(2\log Y_m)$, orthogonality and Rankin's inequality give
uniformly on the block
\[
 \frac{\E|\Psi(x,Y_m)|^2}{x}
 =\frac{\#\{r\le x:P(r)\le Y_m\}}x
 \le x^{\alpha-1}\prod_{p\le Y_m}(1-p^{-\alpha})^{-1}
 \ll \exp\{m-\tfrac a2m^{3/2}\}.
\]
Indeed $\sum_{p\le Y_m}(p^{-\alpha}-1/p)\ll
(\log Y_m)^{-1}\sum_{p\le Y_m}(\log p)/p\ll1$.
The higher powers are summable uniformly for $\alpha\ge3/4$,
so Mertens' formula bounds the product by $O(\log Y_m)$.
There are $O_{a,b}(e^{3m})$ points on the fine grid of
Section~\ref{sec:upper}. For every fixed $\eps>0$,
\begin{equation}\label{eq:earlytail}
 \Pp\left\{\max_{\rm grid}\frac{|\Psi(x,Y_m)|}{\sqrt{x}\,m^{1/4}}>\eps\right\}
 \ll_{a,b} \eps^{-2}m^{-1/2}\exp\{4m-\tfrac a2m^{3/2}\}.
\end{equation}
Sum over $m$ and use Lemma~\ref{lem:interp} with coefficients
$\ind_{P(r)\le Y_m}$. The normalized maximum at this moving cutoff
tends to zero almost surely on the whole block.

\emph{Summing the complete bands.}
For each fixed $K_{\rm cut}$, eventually
$J_m>K_{\rm cut}$ and
\[
 \Psi(x,y_{m-K_{\rm cut}})=\Psi(x,y_{m-J_m})+
 \sum_{j=m-J_m}^{m-K_{\rm cut}-1}
             [\Psi(x,y_{j+1})-\Psi(x,y_j)] .
\]
For $k=m-j$, $u=\log x\in[ae^m,be^m]$ and
$ae^{K_{\rm cut}+1}\ge1$, we have throughout the sum
\[
 1\le ae^k\le\frac{u}{e^j}\le be^{J_m}\le be\,m^{3/2}\le j^2
\]
for all sufficiently large $m$, since $j=m-O(\log m)\sim m$.
Thus every term lies in the time interval $[e^j,e^j j^2]$ of
Theorem~\ref{thm:band}. All indices in this moving range share the
same event and the same constant. Changing the normalization introduces
only the factor $(j/m)^{1/4}\le1$. Summation gives
\[
 \sup_{A_m^a\le x\le A_m^b}
 \frac{|\Psi(x,y_{m-K_{\rm cut}})|}{\sqrt x\,m^{1/4}}
 \le o_f(1)+C_f\sum_{k\ge K_{\rm cut}+1}e^{-cae^k}
             +O\bigl(J_m(m-J_m)^{-2}\bigr).
\]
The last error tends to zero. Since $y_{m-K_{\rm cut}}=A_m^{e^{-K_{\rm cut}}}$,
we obtain \eqref{eq:earlysummation}. Take a countable intersection over
the deterministic integers $K_{\rm cut}$ and then send $K_{\rm cut}$
to infinity. The series tail tends to zero superexponentially.
This argument uses complete bands and requires no monotonicity of
$|\Psi(x,y)|$ in $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For fixed $0<a<b$ take the intersection of the probability-one events
in Theorem~\ref{thm:tail} for $\gamma=e^{-K_{\rm cut}}<a$ over integer
$K_{\rm cut}$, together with the event of Theorem~\ref{thm:early}.
For every sufficiently large fixed $K_{\rm cut}$ the triangle inequality
gives
\[
 \limsup_{m\to\infty}\sup_{A_m^a\le x\le A_m^b}
 \frac{|M(x)|}{\sqrt x\,m^{1/4}}
 \le\sqrt{(1-\rho(be^{K_{\rm cut}}))\V}
      +C_f\sum_{k\ge K_{\rm cut}+1}e^{-cae^k}.
\]
Let $K_{\rm cut}\to\infty$. As $\rho(be^{K_{\rm cut}})\to0$, the
right side tends to $\sqrt{\V}$. Taking $a=1,b=e$, the blocks
$[y_m,y_{m+1}]$ cover every sufficiently large $x$, and
$\log\log x=m+O(1)$ uniformly on each block. This proves the upper
bound in \eqref{eq:main}. The lower bound follows from
Theorem~\ref{thm:lower}.
\end{proof}

\subsection{Counting high points and measuring their duration}

Write $I_m=[pe^m,qe^m]$ for fixed $0<p<q$, and put
\[
 D_m(u)=m^{-1/4}e^{-u/2}M(e^u),\qquad
 \Rf(e^u)=(m/\log u)^{1/4}|D_m(u)|.
\]
The factor multiplying $|D_m|$ is $1+O_{p,q}(m^{-1})$. Let
$\mathcal Z_m$ be the coarse grid in $I_m$ of Section~\ref{sec:upper},
now in logarithmic coordinates. For $\gamma=e^{-K_{\rm cut}}<p$,
a fixed partition of $[\gamma,q]$ and a fixed barrier height $K$,
denote by $S_m^{\rm st}(z;b_0)$ the stopped linear sum of that section
at $x=e^z$ with deterministic budget $b_0$. We retain the factor
$(m/\ell_i)^{1/4}$ in each band.

\begin{lem}[Coarse approximation and oscillation]\label{lem:oscillation}
For each rational $b_0>0$, almost surely on $\EE\cap\{\V<b_0\}$,
\begin{align}
 &\limsup_{m\to\infty}
 \sup_{\substack{u\in I_m,\ z\in\mathcal Z_m\\ |u-z|\le 2m^{-3}}}
 \left|D_m(u)-m^{-1/2}S_m^{\rm st}(z;b_0)\right|
 \notag\\[-2pt]
 &\hspace{22mm}\le C_{\gamma,q}\Big(\V\sum_i\delta_i^2\Big)^{1/2}
   +C_f\sum_{k\ge K_{\rm cut}+1}\exp(-c_0pe^k),
 \label{eq:coarseapprox}
\end{align}
where $c_0>0$ is the constant of Theorem~\ref{thm:early}.
Consequently, almost surely,
\begin{equation}\label{eq:oscillation}
 \sup_{\substack{u,v\in I_m\\ |u-v|\le m^{-3}}}
 |D_m(u)-D_m(v)|\longrightarrow0 .
\end{equation}
\end{lem}
\begin{proof}
For each $u$ take the fine grid point $w$ immediately to its left
(or $u$ itself at an endpoint). The increment estimate in the proof
of Lemma~\ref{lem:interp}, with all coefficients one, gives
$m^{-1/4}e^{-w/2}|M(e^u)-M(e^w)|=o(1)$ uniformly. Replacing $w$ by
$u$ in the normalizing exponential costs $o(1)$ by $u-w\le e^{-2m}$
and the already proved Theorem~\ref{thm:main}.

At $w$ use the expansion in Section~\ref{sec:upper} divided by
$\sqrt m$. Its nonlinear part contributes at most the first term
of \eqref{eq:coarseapprox} in the limit, and \eqref{eq:earlysummation}
bounds the smooth part by the second. Every pair $w,z$ in question
has distance at most $3m^{-3}$ for large $m$. Thus the simultaneous
increment estimate replaces the linear sum at $w$ by the one at $z$
with error $o(1)$. By \eqref{eq:linearbudget} all stops at $z$ are
eventually inactive on the stated event.

Intersect over integer cutoffs and barriers, rational budgets and a
fixed sequence of refining partitions for each cutoff. On a path
choose $K$ with $\EE$ occurring and $b_0>\V$. Two arguments in
\eqref{eq:oscillation} share a grid point within $2m^{-3}$ of both.
Apply \eqref{eq:coarseapprox} twice. For each fixed cutoff first
send the partition mesh to zero, then let $K_{\rm cut}\to\infty$.
The constant $C_f$ is common to all cutoffs. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
\emph{An upper bound for the number of occupied cells.}
First take $X=A_m$ and rational $0<p<q$ in place of $a,b$.
For fixed choices as in the lemma and rational $t>0$, count the grid
points with $|S_m^{\rm st}(z;b_0)|>t\sqrt m$ and denote their number
by $Z_m$. For any rational $0<\eps<1$, the finite set of directions
used in \eqref{eq:stopped-direction} gives
\begin{equation}\label{eq:coarsecount}
 \E Z_m\ll_{p,q,\eps}m^3 e^{rm},
 \qquad r=1-(1-\eps)^2t^2/b_0 .
\end{equation}
For each rational $\zeta>0$, the probability that
$Z_m>\exp\{(\max(r,0)+\zeta)m\}$ is $O_{p,q,\eps}(m^3e^{-\zeta m})$.
No independence of the cells is needed. Take the countable
intersection of the resulting eventual bounds and the events in the
lemma, including all the deterministic choices made there.

Fix a path with $0<\V<\infty$ in this event. For $0<c<1$ choose
$t<c\sqrt{\V}$ and $b_0>\V$ from the rational parameters. Take a
barrier containing the path, a cutoff and then a partition making
the right side of \eqref{eq:coarseapprox} less than
$(c\sqrt{\V}-t)/2$. Every $u\in E_c(A_m;p,q)$ then has its nearest
coarse point counted by $Z_m$ for all large $m$. Points at any fixed
separation $g>0$ have distinct images once $2m^{-3}<g$. Let
$t\uparrow c\sqrt{\V}$, $b_0\downarrow\V$ and $\eps,\zeta\downarrow0$.
We obtain
\[
 \limsup_m m^{-1}\log(1+N_c(A_m;p,q;g))\le 1-c^2 .
\]

\emph{Separation and duration.}
Intersect also with \eqref{eq:hit} for rational $p,q,c,\xi$ in the
specified ranges. From a $2\pi$-separated set keep every
$\lceil g/(2\pi)\rceil$-th point in increasing order starting with
the first. The loss is a constant factor. Letting $\xi\uparrow1-c^2$
gives the matching lower bound for rational $c$ and all fixed $g$.
For rational $c<c'<1$, eventually
\[
 m^{-3}N_{c'}(A_m;p,q;2\pi)\le H_c(A_m;p,q)
 \le 4\pi N_c(A_m;p,q;2\pi).
\]
Indeed, \eqref{eq:oscillation} and the uniform normalization show
that the $m^{-3}$-neighborhood of each point at level $c'$ stays
above level $c$ inside $I_m$. For a $2\pi$-separated family these
neighborhoods are disjoint and each has length at least $m^{-3}$
even at a boundary. Conversely, intervals of radius $2\pi$ around
a largest separated family cover the level set. Let $c'\downarrow c$.
Monotonicity and rational approximation now give both limits for
every real $c\in(0,1)$.

\emph{All real windows.}
Write $m=\lfloor\log\log X\rfloor$ and $s=e^{-m}\log X\in[1,e)$.
For any real $0<a<b$ choose positive rationals $p<a$, $q>eb$ for
an outer block. For inner blocks the open sets
$\{s:sa<p'<q'<sb\}$, indexed by positive rational pairs $p'<q'$,
cover $[1,e]$. Select a finite subcover. Thus
$[sae^m,sbe^m]$ contains one of finitely many inner blocks and lies
in the outer block. Both quantities are monotone under inclusion
with the same level and gap. Squeezing and using $m/\log\log X\to1$
proves \eqref{eq:high} on the single event already chosen.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:power}]
Since $1-c^2>0$, every sufficiently large window has positive
logarithmic measure above level $c\sqrt{\V}$. Let $c\uparrow1$.
The reverse inequality for the upper limit follows from
\eqref{eq:main} since $X^a\to\infty$.
\end{proof}
\section{Formal verification and reproducibility}\label{sec:audit}

\subsection{The model and the joint statement}

The accompanying Lean~4 development starts with a probability measure
\(\mu\) on a measurable space and functions
\(\mathit{phase}:\mathbb N\to\Omega\to\C\).
In the namespace \code{SteinhausLIL}, the predicate
\code{IsSteinhaus} requires the prime coordinates to be measurable
and jointly independent, each with law the image of Lebesgue measure
on \([0,1]\) under \(t\mapsto e^{2\pi it}\).
The function \code{randomMult} uses prime factorization for positive
integers. The values of \(\mathit{phase}\) at composite indices are
irrelevant. The definitions in \code{Foundations.lean} sum from \(1\)
to \(\lfloor x\rfloor\) and take products over primes at most \(B\).
The declaration \code{manuscriptLIL\_prime} spells out the formulas for
\(M,F_B,C(B),U_B\) and \(\Rf\) in the first theorem.

The joint entry point is \code{Moment.momentJoint} in
\code{MomentJoint.lean}. Its sole probabilistic hypothesis is
\code{IsSteinhaus}. It produces a measurable \(V:\Omega\to\R\)
with \(U_B\ip V\) such that on a single event of probability one
\[
 0<V,\qquad \mathcal L(f)=\sqrt V,\qquad
 \text{\eqref{eq:high} and \eqref{eq:power} hold with mass } V.
\]
The same declaration gives \eqref{eq:truncated},
\eqref{eq:nearcritical} and both integrability equivalences in
Theorem~\ref{thm:moments}. The function \code{Moment.amplitude}
is the limsup of the normalized sums over real arguments.
In \code{HighPointLaws} the universal quantifiers over \(a,b,c\)
and the packing gap \(g\) are inside the almost sure assertion.
The set \code{logHighSet} uses a strict inequality at height
\(c\sqrt V\). Its size is measured by real Lebesgue measure and
by \code{logPackingNumber}, the real supremum of the cardinalities
of finite separated subsets. The empty set contributes zero, and
boundedness follows from the covering estimate. Both limits use
\(\log(1+\cdot)/\log\log X\) with \(X\) real.
The declarations \code{highPointLaws\_of\_massLimit} and
\code{powerWindowLimit\_of\_massLimit} apply to any specified version
of the limit in probability. This identifies the mass with \(\V\)
by almost sure uniqueness.

\subsection{Scope of the comparison}

\begin{table}[!htbp]
\caption{Selected formal statements. Names omit the namespace.}
\label{tab:formal}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}P{32mm}P{57mm}Y@{}}
\toprule
Paper & Lean declaration & Content\\
\midrule
\eqref{eq:main}, \eqref{eq:high}, \eqref{eq:power} &
\code{highPointJoint} & Joint limits and positivity.\\
\eqref{eq:massdef}, Section~\ref{sec:safe} &
\code{gwInterface\_steinhaus}, \code{safe\_mass\_limit} &
Scalar convergence in probability and a masked pathwise limit.\\
Section~\ref{sec:bad} &
\code{abnormalEntropy}, \code{abnormalMask\_width\_nonneg}, \code{wideRemoval} &
Maximal bounds including width zero, and removal on the formal masks.\\
Theorem~\ref{thm:dickman} &
\code{dickman\_energy\_limit} &
Weak convergence on the barrier event.\\
Theorem~\ref{thm:graph} &
\code{graphConditional}, \code{safeGraph\_steinhaus} &
Conditional covariance and vanishing graph failure probability.\\
Theorem~\ref{thm:lower} &
\code{highPacking\_of\_massLimit} &
Many separated points at any subcritical exponent.\\
Sections~\ref{sec:upper}--\ref{sec:telescope} &
\code{manuscriptWhole}, \code{upperPath\_steinhaus}, \code{linearCount} &
Complete bands, the eventual upper bound and counts on a grid.\\
Theorem~\ref{thm:high} &
\code{cellProfile\_ae}, \code{highUpper}, \code{highVolumeLower}, \code{highPointLimits} &
Covering, intervals inside the high set and both exponents.\\
Corollary~\ref{thm:power} & \code{powerWindowJoint} &
An independent deduction from block hits and the global bound.\\
Theorem~\ref{thm:moments} &
\code{Moment.truncatedMoment}, \code{Moment.abelLimit},
\code{Moment.amplitudeMoments} &
Truncation, the passage to powers and the limsup moments.\\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tab:formal} identifies common conclusions and intermediate
inputs. The formal argument establishes the scalar mass limit from
the prime law. The library retains a separate treatment of large
terminal amplitudes. Here we use the last visit alone for the
unbuffered paths. The Rankin estimate \code{rankinPath\_ae} uses a
lag \(\lceil\log(Dm)\rceil\) for a suitable fixed \(D\) on the
standard block. In \eqref{eq:earlytail} we use
\(\lceil(3/2)\log m\rceil\) for every fixed block.

For the lower bound, the rate in \eqref{eq:graph} is proved here.
A probability tending to zero would not suffice for our summation
over blocks. The formal proof instead uses almost sure decorrelation
on a sparser grid and direct tilting of prime phases. It tracks a
signed projection, allowing both signs for the initial sum. Scaling
the prescribed heights by a factor \(\theta\) multiplies their
quadratic costs by \(\theta^2\). The proof retains the surviving set
through the last layer and uses the remaining exponent to pay for
the spacing of the grid.

For the upper count the formal proof bounds the number of large
linear values satisfying a deterministic cost constraint. It passes
through a fine grid to cells of width \(m^{-3}\). A high point assigns
a high value to a representative, and on the middle half of the
corresponding cell that representative is unique. This gives intervals
above a slightly lower level, after accounting for block boundaries.
It suffices for the measure lower bound without the full oscillation
statement of Lemma~\ref{lem:oscillation}.

In Appendix~\ref{app:moments}, \eqref{eq:heatvar} follows by
differentiation on the torus. The formal proof uses a resampling
inequality and estimates the difference caused by replacing a prime
phase. Both retain the factor \(e^{2K}\) and use a centered
difference on the deleted event. The formal proof of the survival
bound uses a ballot estimate. The moment calculation proves
integrability before using the real-valued expectation. The mass
statements hold for any version of the limit in probability.

\paragraph{Reproduction.}
The review archive fixes Lean~4.36.0 and the dependency revisions.
It supplies a source build driver, statement and axiom reports and
kernel replay scripts. The recorded run compared the base sources
and configuration with a local build, reused the compiled base and
compiled all twenty extension modules anew. The axiom audit permits
only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The replay starts from the external dependencies, checks repeated
declarations and excludes six compiler helpers. It checks that no
retained type or value refers to those helpers. Kernel verification
applies to the formal statements and their proofs. The mathematical
comparison above explains the differences in the intermediate steps.
\appendix
\section{Arithmetic estimates for the prime bands}\label{app:arithmetic}

\begin{proof}[Proof of Lemma~\ref{lem:frame}]
Let \(\pi_B=\sum_{B<p\le B^d}p^{-2\sigma}\delta_{\log p}\).
Here \(p^{-2\sigma}\asymp_{c,d}1/p\), so \(\pi_B(\R)\ll1\).
The prime number theorem and partial summation give
\[
 \sup_v\pi_B([v,v+H^{-1}])\ll (HL)^{-1}.
\]
Indeed the integral for the main term has density \(e^{2cu/L}/u\)
on \([L,dL]\). The endpoint errors are \(O(e^{-c_1\sqrt L})\)
for a \(c_1>0\), and any single endpoint atom is \(O(B^{-1})\).
These errors are admissible for every fixed \(h\).
For a positive finite measure \(\nu\),
\[
 (\pi_B*\nu)([u,u+H^{-1}])
 \le \nu(\R)\sup_v\pi_B([v,v+H^{-1}]).
\]
This gives the same local bound for \(\pi_B^{*j}\).
Let \(\mathsf M=\mathsf M_++\delta_0\). Its mass is
\(\prod_{B<p\le B^d}(1-p^{-2\sigma})^{-1}\ll1\).
Moreover, \(\mathsf M_+\le\pi_B*\mathsf M\), since a band integer
\(r>1\) has weight \(r^{-2\sigma}\) on the left and occurs once for
each distinct prime divisor on the right. Thus the local estimate also
covers all repeated powers.

Take a Schwartz function whose Fourier transform is one on \([-1,1]\)
and dilate it to obtain a reproducing kernel for \([-H,H]\).
By Cauchy--Schwarz,
\[
 |G(w)|^2\ll\int_\R H(1+H|w-v|)^{-2}|G(v)|^2\dd v .
\]
Integrating against any translate of the reflected sampling measure,
then summing over intervals of length \(H^{-1}\), proves
\eqref{eq:sampling}. For \(\phi\in L^2([-H,H])\) the squared norm of
\(\int\phi(t) w_t^{\otimes j}\dd t\) equals
\(\int |\widehat\phi(v)|^2\pi_B^{*j}(\dd v)\).
Apply the sampling bound for \(\pi_B^{*j}\) and Plancherel, then take
the adjoint. This proves \eqref{eq:frame} with ordered tuples, including
coincident frequencies.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mellin}]
For \(1/4\le\sigma\le1/2\) the truncated Perron remainder satisfies
\begin{equation}\label{eq:perron}
 \begin{aligned}
 r_{H,\sigma}(v)&=e^{-\sigma v}\ind_{v\ge0}
  -\frac1{2\pi}\int_{-H}^H\frac{e^{itv}}{\sigma+it}\dd t,\\
 |r_{H,\sigma}(v)|&\ll\min\{1,(H|v|)^{-1}\}.
 \end{aligned}
\end{equation}
For \(|v|>H^{-1}\) use Fourier inversion and integrate the tail by
parts. In the remaining interval pair \(t\) with \(-t\), using
\(|\sin(tv)|\le |tv|\) and the integrability of
\(\sigma/(\sigma^2+t^2)\). This includes the jump at zero.

First modify the finite sum \(T_{k,x}\) by multiplying its coefficient
at \(r\) by \(\prod_{B<p\le B^d}(\nu_p(r)!)^{-1}\), where \(\nu_p(r)\)
is the multiplicity of \(p\). This is the coefficient arising from
\(Z_B^k/k!\). The change vanishes unless \(p^2\mid r\) for a band
prime \(p\), so orthogonality bounds its mean square by
\[
 \frac{\sqrt\ell}{x}
 \#\{r\le x:\exists p>B,\ p^2\mid r\}
 \le\sqrt\ell\sum_{p>B}p^{-2}\ll\sqrt\ell/B .
\]
Making this correction before Perron inversion avoids a factor \(L\)
in the repeated-prime error.

Now expand the absolutely convergent series on the finite prime set
and use \eqref{eq:perron} at \(\sigma=1/2\). By orthogonality the
remaining squared error in expectation, divided by \(\sqrt\ell\), is
bounded by the sum of \(r^{-1}|r_{H,1/2}(\log(x/r))|^2\) over the
relevant integers. For \(x/2\le r\le 2x\) this is at most
\[
 Cx^{-1}\sum_{r\asymp x}\min\{1,Cx^2/(H^2|r-x|^2)\}
 \ll H^{-1}+x^{-1}.
\]
The term at equality is interpreted as one in the sum. If this near
range contains a relevant integer then \(x>B/2\), since \(k\ge1\),
and the last error is \(O(B^{-1})\). Outside the near range use
\(H^{-2}\sum_{P(r)\le B^d}r^{-1}\ll L/H^2\).
Summing over the grid bounds both maxima in the lemma, using the
tower property for the conditional one. For \(h>D+2\) the resulting
bound decays exponentially in \(\ell\). Multiplication by any fixed
power of \(\ell\) preserves summability, so Markov's inequality and
Borel--Cantelli give the assertion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:interp}]
For a single interval, expand the fourth moment and take absolute
values after using orthogonality. The count is over
\(r_1r_2=r_3r_4\) in \((X,X+h_0]\).
Write \(r_1=gu,\ r_3=gv,\ r_2=kv,\ r_4=ku\), with \((u,v)=1\).
The cases \(u=v\) or \(g=k\) account for \(O(h_0^2)\) tuples.
Otherwise take \(u>v\) by symmetry. Since \(g\ne k\) we have
\(u\le h_0\), and \(u-v\le h_0u/X\).
For a fixed \(u\) there are at most \(h_0u/X\) choices for \(v\),
and then \(O(h_0/u)\) choices for each of \(g,k\). Hence the
off-diagonal contribution is at most
\[
 C\sum_{u\le h_0}\frac{h_0u}{X}
         \left(\frac{h_0}{u}\right)^2
 \ll (h_0^3/X)\log(2h_0).
\]

Decompose each prefix of the integer interval into dyadic blocks, at
most one per level. At level \(j\) there are at most \(2^j\) blocks
of length \(O(h_0 2^{-j})\), stopping at unit length. The \(L^4\)
norm of the largest block sum in modulus is bounded by the fourth
root of the sum of their fourth moments, hence by
\[
 C h_0^{1/2}2^{-j/4}
    +C(h_0^3 X^{-1}\log(2h_0))^{1/4}2^{-j/2}.
\]
Minkowski's inequality and the two geometric series prove
\eqref{eq:short}.

For \(A=A_m\) there are \(O(L_A^3)\) gaps, each of length
\(O(XL_A^{-2})\) at left endpoint \(X\). With
\(\log(2h_0)\ll L_A\), the total probability of an increment larger
than \(\eps\sqrt X\,m^{1/4}\) is \(O_\eps(m^{-1}L_A^{-1})\).
The denominator increases across a gap, so a left endpoint bound
plus the increment controls the normalized supremum. Summability
and a countable sequence of errors prove the claim. The longer
interval and smaller tolerances in the statement cost only fixed
powers of \(m\), which are absorbed by \(L_A^{-1}=e^{-m}\).
\end{proof}
\section{Parameter choices and summability}\label{app:parameters}

Tables~\ref{tab:order} and~\ref{tab:rates} record the choices and exceptions.
Here \(n=\lfloor\log_2 B\rfloor\)
is local, and \(m\) is the macroblock index.

\begin{table}[!htbp]
\caption{Order of choices. Each fixed constant may depend on earlier choices in its argument.}
\label{tab:order}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}P{39mm}Y@{}}
\toprule
Parameters & Choice and dependence\\
\midrule
Window and barrier &
Fix the window and accuracy, then a deterministic integer \(K=K_{\rm bar}\).
Work under the original law and restrict the resulting statements to \(\EE\).
Take the union over \(K\) only after the pathwise argument.\\
Prime cutoff and degree &
Fix \(\gamma\) before taking the scale limit. The bound
\(K_{\rm deg}=\lceil b/\gamma\rceil\) is independent of \(m\).
Use \(A=A_m^\lambda\) with fixed \(\lambda>0\) where required.\\
Partition and margins &
In the lower bound take \(0<\xi<1-c^2\), \(c<\theta<\sqrt{1-\xi}\)
and then \(\gamma\). Fix \(J_0,R_0,K_0\), then
choose \(\tau\), the finite mesh, the smaller window and the strict
variance margins. In the upper bound use a fixed mesh first and a
countable sequence of refinements afterwards.\\
Frequency cutoffs &
For grid size at most \(L^D\) take \(H=L^h\) with \(h>D+2\).
Use \(R\ge10\) for the auxiliary cutoff \(n^R\). The buffer starts at a
deterministic \(l_0\asymp n^{1/3}\).\\
Graph moments &
Choose \(\eps\) below a quarter of the relevant count margins.
In \eqref{eq:graphmoment} take \(2\beta<\eps/4\),
\(2\kappa A<\eps/4\) and \(M_1>A+1/\kappa\), using the exponent
\(A\) of that proof. Only \(\nu=\lfloor\kappa\ell/\log n\rfloor\)
grows.\\
Amplitude and buffer &
Choose \(M>K_{\rm deg}/2+3\), increasing it to exceed \(M_1+R+2\)
when the graph is used. Take \(b_*\ge\max(64,2M+8)\) large enough
for the prefix estimates in Section~\ref{sec:graph}.\\
Localization and limits &
Localize at fixed integer or rational budgets before integrating the
conditional estimates. Send \(m\to\infty\) first. Intersect the
resulting events over the countably many budgets, cutoffs and
partitions used in the proof.\\
Complete bands &
In Theorem~\ref{thm:band} use \(B=y_n\), \(H=L^{20}\), \(M=20\),
\(\eta=10^{-4}\) and \(b_*\ge64\) as specified there. There is no
degree cutoff. Take \(K_{\rm cut}\to\infty\) after the limsup
in \eqref{eq:earlysummation}.\\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\begin{table}[!htbp]
\caption{Selected summable exceptions. Bounds suppress constants and fixed powers of \(1+\log n\) in polynomial estimates. A fixed positive tolerance is denoted by \(u_0\).}
\label{tab:rates}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}P{16mm}P{27mm}Y P{25mm}P{26mm}P{9mm}@{}}
\toprule
Source & Quantity & Input bound & Threshold & Failure bound & Index\\
\midrule
\eqref{eq:centervar} & Centered mass & Second moment \(O(n^{-25/12})\) & \(n^{-1/8}\) & \(O(n^{-11/6})\) & \(m\)\\
Lem.~\ref{lem:center} & Frequency tail & Mean \(O(n^{1/2-R})\) & \(n^{-1/8}\) & \(O(n^{5/8-R})\) & \(m\)\\
\eqref{eq:clusterlimits} & \(\mu_B(C)D/n\) & Mean \(O(n^{-11/10})\) & \(u_0 n^{-1/20}\) & \(O_{u_0}(n^{-21/20})\) & \(m\)\\
\eqref{eq:late2} & Late mass outside cluster & \(\E e_2^2\ll n^{-36/35}\) & \(u_0 n^{-1/140}\) & \(O_{u_0}(n^{-71/70})\) & \(m\)\\
\eqref{eq:graph} & Maximum degree & Common row bound and tail removal & \(L^\eps\) & \(O(n^{-5/2})\) & \(m\)\\
Lem.~\ref{lem:count} & Too few gains & Conditional count on \(G\) & \(c_1|\mathcal H|L_A^{-r-\eps}\) & \(O_j(e^{-c_2\ell_A})\) & \(m\)\\
\eqref{eq:stopped-direction} & Stopped linear maximum & \(O(L_A m^3)\) grid points & \(c\sqrt m\), \(c>\sqrt{b_0}\) & \(O(e^{-c'm})\) & \(m\)\\
\eqref{eq:earlytail} & Moving cutoff & \(e^{J_m}\ge m^{3/2}\) & \(u_0\) &
\(O_{u_0}(e^{-m})\) & \(m\)\\
\eqref{eq:coarsecount} & Occupied cells & Mean \(O(m^3 e^{rm})\) & \(e^{(r_++\zeta)m}\) & \(O(m^3e^{-\zeta m})\) & \(m\)\\
Lem.~\ref{lem:shift} & Near pairs after shift & Localized variance \(O(n^{120.5-2b_*})\) & \(u_0\) &
\(O_{u_0}(n^{-7.5})\) for \(b_*\ge64\) & \(n\)\\
\eqref{eq:whole1}, \eqref{eq:whole2} & Complete band & Conditional tail on each selected set &
As in Lem.~\ref{lem:whole} & \(O(n^{-5})\) & \(n\)\\
\bottomrule
\end{tabularx}
\end{table}

Integrate the conditional count bound on \(G\) at each fixed \(j\),
using \(\ell_A=m+O(1)\). Here \(r_+=\max(r,0)\) and \(\zeta>0\) is fixed.
The pathwise errors \(n^{-2}\) in \eqref{eq:band} contribute at most
\(J_m(m-J_m)^{-2}=o(1)\) in \eqref{eq:earlysummation}.
\section{Truncation and moments of the critical mass}\label{app:moments}

Put \(\kappa=2/\sqrt\pi\), \(m_j=m_{y_j}\), \(C_j=C(y_j)\) and
\(M_*(u)=\E(\V\wedge u)\). We use \(X_j,z_j,\tau,\mathcal G_j\) from
Section~\ref{sec:barrier} and \(Z_j^K,D_j^K\) from
Proposition~\ref{prop:deriv}. All integrals in frequency have domain
\(\R\) unless another domain is displayed. Write
\(\E[A;E]=\E[A\ind_E]\).

There are two scales in the problem. A barrier of height \(K\)
gives a finite-depth derivative mass of mean close to \(K\), while the probability
of crossing the barrier is at most \(e^{-2K+o(K)}\). This suffices for
the upper bound. For the reverse inequality we must retain the mean
after truncation and passage to infinite depth. We will estimate the
loss on the complement of a small event, allowing that event to be
chosen at the \emph{last} depth of the argument.

\subsection{Estimates uniform in the height}

For integer \(K\ge0\), put \(W_K=\kappa D_\infty^K\).
The identification in Section~\ref{sec:safe} gives \(W_K=\V\)
almost surely on \(\EE\). The surviving set and its gap increase
with \(K\), so the \(W_K\) increase and are eventually equal to
\(\V\) almost surely. In particular, for \(u>0\),
\begin{equation}\label{eq:clipcomparison}
 \lim_{j\to\infty}\E(\kappa D_j^K\wedge u)
 =\E(W_K\wedge u)\le M_*(u)
 \le \E(W_K\wedge u)+u\,\Pp(\EE^c).
\end{equation}
The limit uses bounded convergence at fixed \(K,u\).
For the final inequality it suffices to charge the measurable
event \(\{W_K\ne\V\}\) up to a null set.

\begin{lem}\label{lem:uniformheight}
For every \(\delta>0\), uniformly in real \(K\ge0\) and \(j\ge1\),
\[
 K\le\E D_j^K\le (1+\delta)K+O_\delta(1),\qquad
 \E Z_j^K\ll (K+1)j^{-1/4}.
\]
\end{lem}
\begin{proof}
The lower bound follows from the initial mean \(\int\omega a_K\)
and the submartingale property. Fix \(t\), put \(a=a_K(t)\), and
write \(O=X_\tau(t)-a\) on \(\{\tau<\infty\}\). For \(b\ge0\),
the exponential moment bound for a layer gives
\[
 \E_{\Q_t}[(O-b)_+;\tau=i+1]
 \ll e^{-b}\E_{\Q_t}[e^{-z_i};\tau>i].
\]
Indeed the crossing increment must exceed \(z_i+b\) for the
positive part to contribute. By \eqref{eq:ballot} with \(D=2\),
summing over unit bins for \(z_i\) and then over \(i\ge0\) bounds
the sum on the right by \(O(e^{-b}(1+a)^3)\). The first three
depths cost \(O(e^{-b})\). The first crossing occurs at most once,
so \(\E_{\Q_t}[O;\tau\le j]\le b+O(e^{-b}(1+a)^3)\).
Take \(b=\delta K\), integrate against \(\omega\), and use the
overshoot identity in Proposition~\ref{prop:deriv}. Here
\(\int\omega=1\) and \(\int\omega\log^3(3+|t|)<\infty\).

To bound the surviving mass, gaps above \(j^{1/4}\) contribute
at most \(j^{-1/4}\E D_j^K\). For smaller nonnegative gaps discard
the survival condition. Under \(\Q_t\) the variance of \(X_j(t)\)
is comparable to \(j\) and the sum of the absolute third central
moments over the individual primes is bounded. Berry--Esseen thus
bounds the probability of any interval of length \(j^{1/4}\)
by \(O(j^{-1/4})\), uniformly in its location. Integrate in \(t\).
\end{proof}

\subsection{A test below the derivative mass}

Fix an integer \(l\ge2\). For \(j\ge l\) set
\[
 b_j=12\log j,\qquad
 A_j(t)=\{\tau(t)>j,\ z_i(t)\ge b_i\text{ for }l\le i\le j\},
 \qquad B_j(t)=\omega(t)m_j(t)\ind_{A_j(t)} .
\]
Define
\[
 F_v(x)=\kappa\int_0^{x/\sqrt v}e^{-s^2}\dd s,\qquad
 v_j=1+\log C_{j^3}-\log C_j,\qquad
 P_j=\sqrt{v_j}\int B_j(t)F_{v_j}(z_j(t)-b_j)\dd t .
\]
The dependence of \(P_j\) on \(K,l\) is understood.
By Mertens' estimate \(v_j\sim j^3\). For \(x\ge0\),
\begin{equation}\label{eq:heatgap}
 0\le \kappa x-\sqrt v F_v(x)\le \kappa x^3/(3v).
\end{equation}
This follows by integrating \(0\le1-e^{-s^2}\le s^2\).
In particular \(0\le P_j\le\kappa D_j^K\).
Also \(\sqrt v F_v(x)=\kappa\int_0^x e^{-s^2/v}\dd s\)
increases with \(v\) for \(x\ge0\).

At the initial depth \(l\), the extra restriction on a surviving
path is just \(z_l\ge b_l\). Whether or not this holds, the loss
in the linear term is at most \(\kappa b_l\) per unit of surviving
mass. For fixed \(d>0\) and \(K=dl\), the cubic error in
\eqref{eq:heatgap} has expectation \(O_d(1)\), since
\[
 \int\omega(t)\E_{\Q_t}[(a_K(t)-X_l(t))_+^3]\dd t
 \ll (1+K)^3+l^{3/2}
\]
by the centered increment bounds. Thus
\begin{equation}\label{eq:heatstart}
 \E P_l\ge\kappa K-O(\log l)-O_d(1).
\end{equation}
We also have the pointwise bounds
\begin{equation}\label{eq:heatweight}
 B_j(t)\ll e^{2K+j}j^{-24},\qquad \E B_j(t)\le\omega(t).
\end{equation}
Indeed \(m_j=C_j e^{2X_j}\), \(C_j\ll e^j\), and
\(\omega(t)(3+|t|)^2\) is bounded. It follows that for every
event \(S\) with \(\Pp(S)\le e^{-2K-2l}\),
\begin{equation}\label{eq:initialloss}
 \E[P_l;S]\ll l^{3/2}
 \left(e^{2K+2l}l^{-24}\Pp(S)+e^{-l}\right)\ll1.
\end{equation}
Here we used \(|F_v|\le1\), the first estimate in
\eqref{eq:heatweight} on \(|t|\le e^l\) and the second outside.

\subsection{Propagation after removing a rare event}

\begin{lem}\label{lem:heatloss}
For all sufficiently large \(l\), all \(K\ge0\), all \(n\ge l\)
and every measurable \(S\) with \(\Pp(S)\le e^{-2K}\),
\begin{equation}\label{eq:heatloss}
 \E[P_l;S^c]-\E[P_n;S^c]\ll (K+1)l^{-1/4}.
\end{equation}
The constant is absolute. No adaptedness of \(S\) is required.
\end{lem}

\begin{proof}
Fix \(j\ge l\). Put
\[
 v=v_j,\quad h=\log C_{j+1}-\log C_j,\quad u=v-h,\quad
 R(t)=m_{j+1}(t)/m_j(t),\quad \Delta(t)=X_{j+1}(t)-X_j(t).
\]
Thus \(h=O(1)\), \(1\le u\le v_{j+1}\). Write \(I=[-e^j,e^j]\),
\(x(t)=z_j(t)-b_{j+1}\), and define the signed integral
\[
 Y=\int_I B_j(t)R(t)F_u(x(t)-\Delta(t))\dd t .
\]
The mask in \(B_j\) stops before the new layer. This allows us
to vary the new phases without differentiating an indicator.

\emph{Conditional mean.}
Writing \(\E_j=\E[\,\cdot\mid\mathcal G_j]\), we claim
\begin{equation}\label{eq:heatmean}
 \E\left|\E_jY-\int B_j(t)F_v(x(t))\dd t\right|\ll j^{-12}.
\end{equation}
For fixed \(t\), \(R(t)\) tilts just the new layer to its
\(\Q_t\)-law. Replace its independent centered summands one by one
by independent centered Gaussians with the same variances.
The first three spatial derivatives of \(F_u\) are bounded uniformly
for \(u\ge1\). Taylor expansion through degree two therefore costs
\(O(\sum_{p>y_j}p^{-3/2})=O(y_j^{-1/2})\), uniformly in \(x(t)\).
If the total variance is \(s^2\), then \(2s^2=h+O(y_j^{-1/2})\)
by the single-prime variance estimate following \eqref{eq:drift}.
For a standard normal \(G\),
\(\E F_u(x-sG)=F_{u+2s^2}(x)\), since \(F_u\) is twice the
distribution function of \(N(0,u/2)\) minus one. The derivative
in \(u\) is uniformly bounded for \(u\ge1\). Integrating the errors
uses \(\E\int B_j\le1\). The missing tails cost \(O(e^{-j})\)
in mean, proving \eqref{eq:heatmean}.

\emph{Fluctuations.} We next show
\begin{equation}\label{eq:heatvar}
 \E(Y-\E_jY)^2\ll e^{2K}j^{-24}.
\end{equation}
Condition on the prefix. For independent uniform angles
\(\theta_p=\arg f(p)\), \(y_j<p\le y_{j+1}\), the variance is
bounded by the sum of the mean squares of the angular derivatives.
This follows by expanding in Fourier series on the finite product
of circles, since every nonconstant mode has squared frequency at
least one. Set
\[
 G(t)=B_j(t)R(t)\big(2F_u(x(t)-\Delta(t))-F'_u(x(t)-\Delta(t))\big).
\]
As \(\partial_{\theta_p}\log R=2\partial_{\theta_p}\Delta\),
\(\partial_{\theta_p}Y=\int_I G(t)\partial_{\theta_p}\Delta(t)\dd t\).
All differentiations are over a finite layer on a compact interval.
The first harmonic of \(\partial_{\theta_p}\Delta(t)\) is
\(-p^{-1/2}\sin(\theta_p-t\log p)\), and the remainder is
\(O(p^{-1})\) uniformly. Apply the dual of \eqref{eq:frame} with
\(B=y_j\), \(d=e\), \(c=0\), tensor order one and \(H=\log B\).
For each realization this gives
\[
 \sum_{y_j<p\le y_{j+1}}|\partial_{\theta_p}Y|^2
 \ll \left(e^{-j}+|I|\sum_{p>y_j}p^{-2}\right)\int_I |G(t)|^2\dd t
 \ll e^{-j}\int_I B_j(t)^2R(t)^2\dd t .
\]
For the remainder we used Cauchy--Schwarz. The same \(G\) occurs
for every prime, which is essential in the dual estimate.
Independence and the Poisson kernel give
\(\E_jR(t)^2=\prod_{y_j<p\le y_{j+1}}(1+1/p)/(1-1/p)\ll1\).
Now \(\E\int B_j^2\ll e^{2K+j}j^{-24}\) by \eqref{eq:heatweight},
proving \eqref{eq:heatvar}.

\emph{One step.} The centered difference has mean zero. Hence
\[
 \big|\E[Y-\E_jY;S^c]\big|
 =\big|\E[Y-\E_jY;S]\big|
 \le \Pp(S)^{1/2}\norm{Y-\E_jY}_2\ll j^{-12}.
\]
This is where the factor \(e^K\) in the standard deviation cancels.
When the new gap falls below \(b_{j+1}\) the integrand of \(Y\)
is nonpositive. Killing that path only increases the integral.
On the remaining paths use the monotonicity following
\eqref{eq:heatgap} and restore the nonnegative contributions outside
\(I\). More precisely, on the surviving set split \(\sqrt v\) as
\(\sqrt u+(\sqrt v-\sqrt u)\) and use \(F_u\le1\) in the second term. Thus
\[
 \sqrt v\,Y\le P_{j+1}+(\sqrt v-\sqrt u)Z_{j+1}^K .
\]
Here \(\sqrt v-\sqrt u=h/(\sqrt v+\sqrt u)\ll j^{-3/2}\), and \(\E Z_{j+1}^K\le1\).
Shifting \(b_j\) to \(b_{j+1}\) costs at most
\(\kappa(b_{j+1}-b_j) Z_j^K\) in \(P_j\).
Together with \eqref{eq:heatmean} these inequalities give
\[
 \E[P_j;S^c]-\E[P_{j+1};S^c]
 \ll \sqrt v\,j^{-12}+j^{-3/2}+j^{-1}\E Z_j^K .
\]
Sum and apply Lemma~\ref{lem:uniformheight}.
\end{proof}

\subsection{The exact constants}

\begin{proof}[Proof of Theorem~\ref{thm:moments}]
Fix a positive integer \(d\), and for integers \(l\to\infty\) put
\(K=dl\), \(r=2d+3\), \(U_l=e^{rl}\). At any depth \(n\ge l\)
take the exceptional event
\[
 S_n=\{\kappa D_n^K>U_l\}.
\]
By Lemma~\ref{lem:uniformheight} and Markov's inequality,
\(\Pp(S_n)\ll_d (l+1)e^{-rl}\le e^{-2K-2l}\)
for all sufficiently large \(l\), uniformly in \(n\). Keep this
\emph{same} \(S_n\) at every intermediate layer. Equations
\eqref{eq:heatstart}--\eqref{eq:initialloss} and
Lemma~\ref{lem:heatloss} give
\[
 \E(\kappa D_n^K\wedge U_l)
 \ge \E[P_n;S_n^c]
 \ge \kappa dl-O_d(\log l+1)-O((dl+1)l^{-1/4}).
\]
First let \(n\to\infty\) in \eqref{eq:clipcomparison}, with \(l\)
fixed. We obtain \(M_*(U_l)\ge\kappa dl-o_d(l)\).

For the upper bound use the higher barrier \(K'=(d+2)l\).
By \eqref{eq:clipcomparison}, Lemma~\ref{lem:uniformheight}
and \eqref{eq:barrier}, for each \(\delta>0\),
\[
 M_*(U_l)\le\kappa(1+\delta)(d+2)l+O_\delta(1)
              +O_d((1+l)^3e^{-l}).
\]
For \(U_l\le u<U_{l+1}\) use monotonicity of \(M_*\) and
\(\log U_{l+1}/\log U_l\to1\). Consequently
\[
 \frac{\kappa d}{2d+3}
 \le\liminf_{u\to\infty}\frac{M_*(u)}{\log u}
 \le\limsup_{u\to\infty}\frac{M_*(u)}{\log u}
 \le\frac{\kappa(1+\delta)(d+2)}{2d+3}.
\]
Let \(d\to\infty\) and then \(\delta\downarrow0\).
The factor \(1/2\) comes from the height needed to reach the
truncation scale. This proves \eqref{eq:truncated}.

For \(0<q<1\) let \(s=1-q\). For \(x\ge0\) put
\[
 J_s(x)=\int_0^\infty e^{-y}\big(x\wedge e^{y/s}\big)\dd y.
\]
If \(x\le1\), then \(J_s(x)=x\). If \(x>1\), splitting at
\(s\log x\) gives \(qJ_s(x)=x^q-s\). In both cases
\[
 qJ_s(x)\le x^q\le qJ_s(x)+1 .
\]
By \eqref{eq:truncated} and \(M_*(u)\le u\),
\(M_*(e^t)\ll1+t\) for \(t\ge0\). Thus
\[
 s\,\E J_s(\V)=\int_0^\infty e^{-y}s M_*(e^{y/s})\dd y
 \longrightarrow \frac{1}{\sqrt\pi}\int_0^\infty ye^{-y}\dd y
 =\frac1{\sqrt\pi}.
\]
Indeed the integrands are bounded by a constant times
\((1+y)e^{-y}\), and for \(y>0\) the argument \(y/s\) tends
to infinity. This proves both integrability for \(0<q<1\) and
the first limit in \eqref{eq:nearcritical}.
Since \(M_*(u)\to\infty\), the first moment is infinite.
For \(q\ge1\), \(\V\le1+\V^q\) gives the same conclusion.
Finally \(\mathcal L(f)^p=\V^{p/2}\) almost surely by
Theorem~\ref{thm:main}. Substitution of \(p=2q\) gives the
second limit and the exact positive moment range for \(\mathcal L(f)\).
\end{proof}
\section*{Statements and Declarations}
\pdfbookmark[1]{Statements and Declarations}{declarations}
\declarationBlock
\paragraph{Data availability.} No datasets were generated or analyzed in this theoretical study.
\paragraph{Code availability.} A review archive is available from the author. It contains the Lean sources, dependency manifest, verification scripts and logs for Theorems~\ref{thm:main}, \ref{thm:high} and~\ref{thm:moments} and Corollary~\ref{thm:power}.
\pdfbookmark[1]{References}{references}

\end{document}